\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=153mm,textheight=233mm,centering,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,mathrsfs,mathtools,enumitem}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{24,61,82}
\usepackage[colorlinks=true,allcolors=linkink,bookmarksnumbered=true,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Positive metric entropy near analytic surface maps with an elliptic periodic point},
  pdfauthor={Lu Yuhan},
  pdfsubject={Analytic symplectic approximation on closed surfaces},
  pdfkeywords={metric entropy, elliptic periodic points, homoclinic tangencies, Lyapunov exponents},
  pdfdisplaydoctitle=true
}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title[Positive metric entropy near analytic surface maps]{Positive metric entropy near analytic surface maps\\
  with an elliptic periodic point}
\author{Lu Yuhan}
\email{2629216114@qq.com}
\date{}

\makeatletter
\renewcommand{\@setauthors}{%
  \par\medskip
  \begingroup\centering
    \normalfont\normalsize\authors\par
    \nobreak\smallskip
    \small\href{mailto:2629216114@qq.com}{\textnormal{2629216114@qq.com}}\par
  \endgroup}
\let\addresses\@empty
\makeatother

\begin{document}
\begin{abstract}
Let \(F_*\) be a real analytic symplectomorphism of a closed surface
with an elliptic periodic point. We construct real analytic
symplectomorphisms \(F_j\) with positive metric entropy for normalised
area. The maps \(F_j\) and their inverses converge to \(F_*\) and
\(F_*^{-1}\), respectively, on one complex neighbourhood of the
surface. We first use universality near the elliptic orbit
to obtain a horseshoe and a fold at fixed accuracy. By unfolding
many homoclinic tangencies of one saddle in the same analytic family,
we then approximate a smooth area-preserving model to any prescribed
inverse power of the return time. The model supplies expansion on a
set of positive area for a long finite time. To retain expansion in
the limit, we estimate the area of large losses when two consecutive
orbit segments are joined. A single Gaussian perturbation of the
surface map controls the sum of these losses over all dyadic scales.
\end{abstract}
\maketitle
\markboth{Lu Yuhan}{Positive metric entropy near analytic surface maps}

\section{Introduction}\label{sec:intro}

Let \((M,\Omega)\) be a closed real analytic symplectic surface. Write
\(m=\int_M\Omega\) and \(\mu=\Omega/m\). We ask whether positive
metric entropy for this fixed probability measure can be obtained
by an arbitrarily small analytic perturbation of a given map. A
single elliptic periodic orbit suffices.

\begin{theorem}\label{thm:main}
Let \(F_*\) be a real analytic symplectomorphism of \((M,\Omega)\).
Suppose that \(z_0\) is a point of least period \(d\) and that
\(DF_*^d(z_0)\) has non-real eigenvalues of modulus one. There are
a complex neighbourhood \(U\) of \(M\) and real analytic
symplectomorphisms \(F_j\) of \((M,\Omega)\) such that
\begin{equation}\label{eq:main}
 h_\mu(F_j)>0,\qquad
 \|F_j-F_*\|_{U}+\|F_j^{-1}-F_*^{-1}\|_{U}\longrightarrow 0.
\end{equation}
Here all maps and inverses extend holomorphically to \(U\), and
the norms are uniform norms.
\end{theorem}

We use a fixed complexification near \(M\). Uniform convergence on
a relatively compact neighbourhood can be measured in finitely many
buffered charts, or after complexifying a fixed real analytic
embedding. The neighbourhood in Theorem~\ref{thm:main} may depend
on \(F_*\). The statement allows resonant elliptic points and does
not require a nonzero first twist coefficient. For instance, it
applies to an irrational rigid rotation of the two-sphere, by
considering either pole.

\subsection{The approximation problem}
Katok \cite{Kat79} constructed smooth Bernoulli diffeomorphisms
on surfaces. Herman's question about positive entropy near the
identity on the disc \cite[Conjecture~4.2]{Her98} asks for control
of the map as well as the invariant measure. In the smooth category,
Berger and Turaev \cite[Theorem~A]{BT19} obtained positive metric
entropy by an arbitrarily small perturbation of any conservative
surface diffeomorphism with a nonhyperbolic periodic point.
Berger \cite[Theorem~A]{Ber23} constructed analytic
symplectomorphisms with both positive metric entropy and elliptic
islands on every closed analytic symplectic surface.
Theorem~\ref{thm:main} addresses the approximation of a prescribed
map in \cite[Conjecture~1.2]{Ber23}.

The related disc problem \cite[Conjecture~1.1]{Ber23} is the subject
of \cite{Disk}. We use two ideas from that setting, a finite-time
expansion estimate in a moving frame and an estimate for large
losses on an entire orbit segment. We give the surface arguments
here. The local return construction is different. The elliptic
point gives access, by the universality theorem of Gelfreich and
Turaev \cite{GT10}, to a prescribed local geometry. A difficulty
is that the time needed for an approximation enters the accuracy
required of that very approximation.

\subsection{How accurate must a return be?}
For a symplectomorphism \(F\) write
\[
 X_Q(z)=\log\|DF^Q(z)\|,\qquad
 D_Q(z)=X_Q(z)+X_Q(F^Qz)-X_{2Q}(z).
\]
We use a metric of area form \(\Omega\). Both \(X_Q\) and \(D_Q\)
are nonnegative. If \(E\) is Borel, \(F^p E=E\) and \(p\) divides \(Q\), changing
variables on the second half gives
\begin{equation}\label{eq:balance}
 H_Q(E)-H_{2Q}(E)=\frac1{2Q}\int_E D_Q\,\Omega,
 \qquad H_Q(E)=\frac1Q\int_E X_Q\,\Omega .
\end{equation}
Let \(J\) denote the absolute area ratio of the chart for a
\(p\)-step return. Our construction gives a disc \(E\) of area
comparable to \(J\) on which \(H_T(E)\ge cJ/p\) at a large multiple
\(T\) of \(p\). On doubling \(T\) successively, the terms in
\eqref{eq:balance} with \(D_Q<Q^{0.99}\) cost in total at most
\(CJ T^{-0.01}\). Thus \(T\) of order \(p^{100}\), with a large
constant, suffices for this part. This amounts to \(p^{99}\)
returns.

For the remaining terms we perturb the map once, using an analytic
Gaussian field. Theorem~\ref{thm:window} bounds the expected
normalised loss on the whole surface at time \(Q\) by
\(C\exp(-cQ^{0.91})\) on the event \(D_Q\ge Q^{0.99}\).
The same field determines all the iterates. We can sum over times
before choosing a map and choose the enclosing invariant curve for
that map afterwards. In Section~\ref{sec:island} we prove that a
return sufficiently close to one fixed smooth planar map supplies
the required \(H_T(E)\). When the logarithmic costs of the chart
and its inverse are \(O(p)\), an error \(o(p^{-99})\) in \(C^6\)
suffices. In particular the disc can have area exponentially small
in \(p\).

\subsection{From a fixed fold to a variable return time}
We use \cite[Theorem~1]{GT10} once, at fixed accuracy, to choose
a nearby analytic map \(f\), a sampling time \(r\) and a chart
in which \(f^r\) has two nearly affine branches and a fold.
We hold this choice fixed as the accuracy of the final return
increases. For any fixed smooth compactly supported area-preserving
plane diffeomorphism and any \(A_0>0\), Theorem~\ref{thm:return}
constructs nearby single-step maps with returns of time \(p\)
and \(C^6\) error \(O(p^{-A_0})\), together with the required
bounds on the charts. Three constructions enter the proof.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.1em]
\item Section~\ref{sec:word} approximates the target by a composition
of maps \((x,y)\mapsto(y,-x+\psi(y))\) with \(\deg\psi\le2\).
It also controls perturbations at the intermediate positions of
the composition.
\item Section~\ref{sec:q2} produces many separated quadratic
homoclinic tangencies of one saddle. Their critical values are
coordinates in a single family of analytic perturbations of \(f\).
Section~\ref{sec:q3} pairs them to obtain cubic contacts. This
uses the geometry of the increase of contact order in
\cite{GTS07}. We keep track of the time and of the inverse
parameter estimates as the number of contacts increases.
\item Section~\ref{sec:scaling} matches a cyclic sequence of
rescalings to the polynomial factors. A long passage near the
saddle absorbs the losses in changing parameters and coordinates.
The time \(p\) includes all intermediate iterates of the surface
map.
\end{enumerate}

Section~\ref{sec:finish} applies the finite-return criterion and
chooses a sequence on one complex neighbourhood. The only use of
the original elliptic orbit is in obtaining the fixed geometry.
The proof gives no uniform bound for the initial sampling time as
the prescribed neighbourhood of \(F_*\) shrinks.

We use \(\iota_{X_H}\Omega=dH\) for Hamiltonian vector fields
and write \(\phi_H^t\) for their flows. Constants in estimates may
change from line to line. Their dependence on a previously fixed
map or local construction will be specified when relevant.
\section{Cancellation over a full orbit window}\label{sec:window}

A large derivative on each of two successive orbit segments need not
give a large derivative on their union. We estimate the area on which
a substantial part of the logarithmic expansion is lost in this way.
We draw one generating function on the surface and use it at every
iterate. The freedom to change its second derivative while keeping an
entire orbit fixed will be essential.

\subsection{A generating function near the diagonal}\label{w:diagonal}

Fix a closed real analytic symplectic surface $(M,\Omega)$. Choose a
real analytic embedding $e\colon M\to\mathbb R^D$ by Grauert's embedding
theorem \cite[p.~443]{KrieglMichor}. Multiplying the induced metric by
the ratio of $\Omega$ to its area form gives an analytic metric $g$
with area form $\Omega$. Write $d$ for its distance truncated at $1$,
with distance $1$ between components. Write $d\Omega$ for the area
measure induced by the form $\Omega$. For a Borel set $B\subset M$ put
\[
 |B|=\int_B d\Omega,\qquad m=|M|,\qquad
 \mu=\Omega/m .
\]
Write $d\Omega^p$ for the product of $p$ copies of $d\Omega$.
Integration of a positive local area density in one coordinate gives
analytic Darboux charts. We fix a finite cover by such charts, each
with room to enlarge its domain. We also fix $\sigma>0$ so small that
$|\sigma e_j|<\pi/4$ on $M$ for $1\le j\le D$.

On $T^*M$ take $\omega_0=\sum_i du_i\wedge dp_i$. Define
$B_u\colon T_u^*M\to T_uM$ by $\Omega(\zeta,B_up)=p(\zeta)$, and set
\[
 \Psi_0(u,p)=
 \bigl(\exp_u(-B_up/2),\exp_u(B_up/2)\bigr)
\]
using the exponential map of $g$. At $(u,0)$ its differential sends
$(v,h)$ to $(v-B_uh/2,v+B_uh/2)$. Thus
$\Psi_0^*(-\Omega\oplus\Omega)$ and $\omega_0$ agree as bilinear
forms on the whole tangent space along the zero section. The inverse
function theorem and compactness give a tubular neighbourhood on
which $\Psi_0$ is one-to-one. Indeed, two sequences converging to the
zero section with equal images would have a subsequence converging
to the same point of that section, where the map is locally injective.

Let $\Theta=\Psi_0^*(-\Omega\oplus\Omega)-\omega_0$,
$H_t(u,p)=(u,tp)$ and $\mathcal E=\sum_i p_i\partial_{p_i}$. The
fibre contraction gives
\[
 \eta=\int_0^1 t^{-1} H_t^*(\iota_{\mathcal E}\Theta)\,dt,\qquad
 d\eta=\Theta,\qquad \eta=O(|p|^2).
\]
The identity follows by differentiating $H_t^*\Theta$ and using
$d\Theta=0$ and $H_0^*\Theta=0$. Termwise integration of the
convergent power series on a smaller tube gives analyticity. On a
common tube the forms $\omega_0+t\Theta$ are nondegenerate for
$0\le t\le1$. The flow $\phi_t$ of
$\iota_{V_t}(\omega_0+t\Theta)=-\eta$ exists there after a further
shrink and fixes the zero section to first order. Differentiating
$\phi_t^*(\omega_0+t\Theta)$ gives zero. We have constructed a fixed
map
\begin{equation}\label{w:psi}
 \Psi=\Psi_0\circ\phi_1=(\mathsf X,\mathsf Y),\qquad
 \Psi^*(-\Omega\oplus\Omega)=\omega_0 .
\end{equation}

For a small real analytic function $W$ on $M$ put
\begin{equation}\label{w:SW}
 \mathsf X_W(u)=\mathsf X(u,dW(u)),\qquad
 \mathsf Y_W(u)=\mathsf Y(u,dW(u)),\qquad
 S_W=\mathsf Y_W\circ\mathsf X_W^{-1}.
\end{equation}
Both projections of the graph are $C^1$ close to the identity.
In small convex charts the derivative estimate separates nearby
points, and the displacement estimate separates all remaining pairs.
The images are open and closed and meet every component. Hence both
projections are diffeomorphisms. On a fixed complex neighbourhood
a sufficiently small holomorphic $C^2$ bound on $W$ gives the same
control of the projections in complex coordinates. Solving for the
inverse by contraction on buffered coordinate balls gives uniform
holomorphic extensions of the inverses on a smaller fixed
neighbourhood. We take the bound small enough that every pair
$(x,S_Wx)$ lies in a fixed smaller neighbourhood of the diagonal
inside the image of $\Psi$. Restricting \eqref{w:psi} to the
graph of $dW$ gives $S_W^*\Omega=\Omega$. Since $\phi_1$ fixes the
zero section to first order, the two projections of the graph of
$t\,dW$ have initial velocities $-B_u dW/2$ and $B_u dW/2$.
Hence $\left.\partial_t S_{tW}\right|_{t=0}=B_u dW$. With the
convention $\iota_{X_H}\Omega=dH$, it is $S_{-tH}$ that has initial
velocity $X_H$.

\subsection{The random field and the estimate}\label{w:setting}

Let $Q$ be a positive integer. Choose an analytic symplectic
diffeomorphism $P_0$, an analytic function $W_0$, an amplitude
$\lambda>0$ and positive spectral coefficients $\gamma_k$ before
sampling. They may depend on $Q$. We assume that $P_0$ and $P_0^{-1}$
have uniform holomorphic extensions in the fixed atlas. More precisely,
at each point we can use buffered source and target charts in which
the map extends from a complex ball of fixed positive radius about
the source point into the enlarged target chart with a uniform bound.
We require this in both directions. A sufficiently small neighbourhood
of a fixed map on a common complex domain has these bounds.

Use the real Fourier system $\varphi_k$ on $\mathbb R^D$ consisting
of the constant $1$ and a sine and a cosine for each pair of
frequencies $\pm\sigma k$, $0\ne k\in\mathbb Z^D$. The index includes
the type of the mode, and $|k|_1$ refers to the underlying integer
frequency. With independent standard real normal variables $\xi_k$ set
\begin{equation}\label{w:field}
 \Phi(v)=\lambda\sum_k\gamma_k\xi_k\varphi_k(v),\qquad
 W=W_0+\Phi\circ e,\qquad F=S_W\circ P_0 .
\end{equation}
We impose the bounds
\begin{equation}\label{w:spectrum}
 \max_{|k|_1\le u}\log^+(1/\gamma_k)
 \le C(1+u)\log(2+u)\quad(u\ge0),\qquad
 \log^+(1/\lambda)\le C Q^{0.90}.
\end{equation}
We assume separately that the series and its required derivatives
converge almost surely locally uniformly on the real neighbourhoods
in use and define a measurable analytic field. The first inequality
in \eqref{w:spectrum} alone allows even $\gamma_k=1$.

Let $\mathcal A$ be a Borel symmetric convex norm ball of perturbations
$\Phi$ with $\mathbb P(\Phi\in\mathcal A)\ge1/2$. Assume that
\begin{equation}\label{w:unit}
 \left\{\lambda\sum_k\gamma_k h_k\varphi_k:
                   \sum_k |h_k|^2\le1\right\}\subset\mathcal A .
\end{equation}
For every $\Phi\in2\mathcal A$, require that $W_0+\Phi\circ e$ be
holomorphic on a common complex neighbourhood with the uniform small
$C^2$ bound used in \eqref{w:SW}. Only the perturbation ball is
doubled. From an accepted field, every finite change of the standard
normal coordinates of Euclidean length at most one stays in
$2\mathcal A$ along the entire segment. Its contribution to $W$ has
$C^2$ norm at most a constant times that length, by \eqref{w:unit}
and subtraction of the zero perturbation. No square summability of
the random sequence $(\xi_k)$ is required. Denote conditional
expectation given $\Phi\in\mathcal A$ by $\mathbb E_{\mathcal A}$.

For $z_i=F^iz$ and $0\le i\le t\le j$ define
\begin{equation}\label{w:loss}
 \begin{aligned}
 X(i,j)&=\log\|DF^{j-i}(z_i)\|_g,\\
 D(i,t,j)&=X(i,t)+X(t,j)-X(i,j),\\
 D_Q&=D(0,Q,2Q),\qquad
 \mathcal D_Q=\{z\in M:D_Q(z)\ge Q^{0.99}\}.
 \end{aligned}
\end{equation}
Thus $D_Q$ measures the loss when the two arms of length $Q$ are
joined. Write $\mathbf 1_B$ for the indicator of a set $B$.

\begin{theorem}[Full orbit windows]\label{thm:window}
On the fixed surface of Section~\ref{w:diagonal}, let $P_0^{\pm1}$
have the uniform complex bounds of Section~\ref{w:setting}.
Choose $P_0,W_0,\lambda$ and the spectrum before drawing the
convergent measurable field \eqref{w:field}, subject to
\eqref{w:spectrum}. Let $\mathcal A$ be a Borel symmetric convex
norm ball of probability at least $1/2$ satisfying \eqref{w:unit},
with the stated uniform small holomorphic $C^2$ bound on $W$ for
$\Phi\in2\mathcal A$. Use the same draw at every iterate.
For $\mathcal D_Q=\{D_Q\ge Q^{0.99}\}$ as in \eqref{w:loss}, there
are uniform $c,C>0$ such that, for all sufficiently large $Q$,
\begin{equation}\label{w:estimate}
 \mathbb E_{\mathcal A}|\mathcal D_Q|
 +\mathbb E_{\mathcal A}\frac{1}{2Q}
       \int_M D_Q\mathbf 1_{\mathcal D_Q}\,d\Omega
 \le C\exp(-cQ^{0.91}).
\end{equation}
If the same background, spectrum, amplitude, field and acceptance
law satisfy these hypotheses for $Q=2^jT$, $j\ge0$, then for all
sufficiently large integers $T$,
\begin{equation}\label{w:dyadic}
 \mathbb E_{\mathcal A}\sum_{j\ge0}
 \left( |\mathcal D_{2^jT}|+
   \frac{1}{2^{j+1}T}\int_{\mathcal D_{2^jT}} D_{2^jT}\,d\Omega
 \right)\le C\exp(-c'T^{0.91})
\end{equation}
for a uniform $c'>0$.
\end{theorem}

All constants can depend on the fixed geometry, chart margins and
uniform bounds in the hypotheses. Independent exterior parameters
can be fixed first if the bounds are uniform in them.

For a concrete law choose a complex strip $\mathcal S$ containing
the image under $e$ of a fixed complex neighbourhood of $M$, and take
\begin{equation}\label{w:law}
 W_0=0,\qquad \gamma_k=\exp(-b|k|_1),\qquad
 \mathcal A=\{\Phi:\|\Phi\|_{C^2(\mathcal S)}\le C_\Phi\lambda\}.
\end{equation}
Take $b$ larger than the exponential growth rate of the modes on the
strip. The shell $|k|_1=n$ contains $O_D((1+n)^{D-1})$ modes. Summing
their absolute bounds through two derivatives gives an expected
sum at most $C\lambda$, and the same bound holds for every field in
\eqref{w:unit} since $|h_k|\le1$. Thus a fixed large $C_\Phi$ gives
both \eqref{w:unit} and the probability bound by Markov's inequality.
For small $\lambda$ the doubled ball has the required holomorphic
bound. With a fixed such $\lambda$, a single sample serves for every
sufficiently large scale.

We prove Theorem~\ref{thm:window} in the rest of this section.
The proof first estimates two events at prescribed times by integrating
over fields that produce prescribed orbit points. A polynomial
interpolation argument then identifies the times at which these
estimates are effective. If a large loss persists, a whole interval
of expansion must consist of visits to large clusters or to small
neighbourhoods of algebraic curves. We cover those intervals for
each fixed map and integrate the derivative inside each covering tube.

\subsection{Linear equations for a prescribed orbit}\label{w:orbit}

For the rest of the proof retain all real modes of order
$|k|_1\le8Q^2$ in a finite sum $\mathcal L a$, including the weights
$\lambda\gamma_k$. The vector $a\in\mathbb R^{d_Q}$ consists of
standard normal coordinates. Fix a convergent realisation of the
independent tail before imposing acceptance. We use this finite sum
only for windows with
\begin{equation}\label{w:length}
                       1\le p\le 2Q .
\end{equation}
Fix a starting point $z_0$ and a candidate sequence of outputs
$Y=(z_1,\ldots,z_p)$. For each $l$ require that $(P_0z_{l-1},z_l)$
belong to the fixed diagonal neighbourhood and put
\[
 (u_l,p_l)=\Psi^{-1}(P_0z_{l-1},z_l),\qquad
 R_l=p_l-dW(u_l).
\]
Use the first inner Darboux chart containing $u_l$ and its cotangent
coordinates for this equation. Choose the physical charts at the two
points of the pair by a fixed rule as well. The choices at each step
depend only on that pair, so deletion of the last step leaves all
earlier choices unchanged. Call a candidate admissible if the pairs
lie in the prescribed neighbourhood and the base points $u_l$ are
distinct.

For fixed $Y$ the residual vector is affine in $a$,
\begin{equation}\label{w:residual}
 R=(R_1,\ldots,R_p)=G_Ya+c_Y .
\end{equation}
On the doubled ball its vanishing is equivalent to $Y$ being the
actual orbit from $z_0$, by invertibility of $\mathsf X_W$. In
particular a change of field keeping all $dW(u_l)$ fixed preserves the
whole sequence of points. At a solution write
\begin{equation}\label{w:AB}
 \begin{aligned}
 A_l&=\mathsf X_u+\mathsf X_p D^2W(u_l),&
 B_l&=\mathsf Y_u+\mathsf Y_p D^2W(u_l),\\
 M_l&=B_l A_l^{-1}=DS_W(P_0 z_{l-1}),&
 H_Y(a)&=\prod_{l=1}^p|\det A_l|.
 \end{aligned}
\end{equation}
The partial derivatives of $\Psi$ are taken at $(u_l,p_l)$. All
$A_l,B_l$ and their inverses are uniformly bounded on the doubled
ball. By \eqref{w:psi}, $|\det D\Psi|=1$ in the chosen coordinates.
The change from $(u,p)$ to $(\mathsf X,p-dW)$ has matrix
\[
 \begin{pmatrix}
 \mathsf X_u&\mathsf X_p\\
 -D^2W&I
 \end{pmatrix}
\]
with determinant $\det A_l$. In the coordinates
$(\mathsf X,\mathsf Y)$ the first output is the first coordinate.
Consequently, with $P_0z_{l-1}$ fixed, the absolute determinant of
$\partial_{z_l}R_l$ is $|\det A_l|$. The derivative with respect to
all outputs at fixed $a$ is block lower triangular, so
\begin{equation}\label{w:jac}
                |\det(\partial_Y R)_a|=H_Y(a).
\end{equation}
In particular this determinant includes the motion of the base points
as $Y$ varies.

\subsubsection*{Prescribing derivatives at distinct base points}
In the chosen base chart let $E_s=De(u_s)$ and
$L_s=(E_s^\top E_s)^{-1}E_s^\top$. Define the ambient trigonometric
polynomials
\[
 \begin{aligned}
 T_s(v)&=L_s\sin\bigl(\sigma(v-e(u_s))\bigr)/\sigma,\\
 b_s(v)&=\sum_{\nu=1}^D
      \bigl(1-\cos(\sigma(v_\nu-e_\nu(u_s)))\bigr).
 \end{aligned}
\]
The sine is componentwise. The function $T_s\circ e$ vanishes at
$u_s$ with derivative $I$. The choice of phases and injectivity of
$e$ give $b_l(e(u_s))>0$ for $l\ne s$. Consider
\begin{equation}\label{w:jets}
 (T_s)_i\prod_{l\ne s}\frac{b_l}{b_l(e(u_s))},
 \qquad
 \frac{T_s^\top T_s}{2}
       \prod_{l\ne s}\left(\frac{b_l}{b_l(e(u_s))}\right)^2 .
\end{equation}
After restriction by $e$, the first has the $i$th coordinate
differential at $u_s$ and zero differential elsewhere on the list.
The second has zero differential throughout the list, Hessian $I$
at $u_s$ and zero Hessian at all other points. This follows from the
quadratic vanishing of each $b_l$ at $e(u_l)$. The square in the
second polynomial uses the bilinear extension. The two orders are at
most $p$ and $2p$, respectively, both within the finite sum by
\eqref{w:length}. All spectral weights are positive. The first
polynomials therefore give $\operatorname{rank}G_Y=2p$ for every
admissible $Y$, whether or not it is realised in the doubled ball.
The minus sign of the differential in \eqref{w:residual} does not
affect the rank.

Two quantitative facts about these polynomials will be useful.
On an actual orbit $\mathsf Y_W$ is uniformly bi-Lipschitz and
$z_s=\mathsf Y_W(u_s)$. The embedding has a uniform lower Lipschitz
bound near the diagonal by its injective differential, and off the
diagonal by compactness. Thus
\begin{equation}\label{w:distance}
                  b_l(e(u_s))\ge c\,d(z_l,z_s)^2 .
\end{equation}
If a real trigonometric polynomial $P$ of order $m\le8Q^2$ has sum
of absolute complex Fourier coefficients $\|P\|_1$, then
\begin{equation}\label{w:norm}
 \min_{\mathcal L h=P}|h|
 \le C\lambda^{-1}\max_{|k|_1\le m}\gamma_k^{-1}\,\|P\|_1 .
\end{equation}
Indeed the passage to real coefficients costs a constant in the
sum norm, which bounds the Euclidean norm. The Fourier sum norm is
submultiplicative.

\subsubsection*{Disintegration with the orbit weight}
Let $\mathsf G_V$ denote standard Gaussian measure on a Euclidean
space $V$ and $\phi_V$ its Lebesgue density. Omit $V$ for
$\mathbb R^{d_Q}$. For admissible outputs define
\[
 \begin{aligned}
 K_Y&=\ker G_Y,\qquad
 a_Y=-G_Y^\top(G_YG_Y^\top)^{-1}c_Y,\\
 \pi_Y&=\frac{(2\pi)^{-p}\exp(-|a_Y|^2/2)}
                      {\sqrt{\det(G_YG_Y^\top)}}.
 \end{aligned}
\]
The affine space of solutions is $a_Y+K_Y$ with $a_Y\perp K_Y$.
For the empty sequence take $K_Y=\mathbb R^{d_Q}$, $a_Y=0$ and
$\pi_Y=H_Y=1$.

\begin{lemma}\label{w:disintegration}
Fix the tail and the starting point. For a nonnegative Borel function
$b(Y,a)$ supported on admissible candidates and fields in the doubled
ball, the actual output sequence $Y(a)$ satisfies
\begin{equation}\label{w:density}
 \begin{aligned}
 &\int b(Y(a),a)\,d\mathsf G(a)\\
 &\quad=\int_{M^p}\pi_Y\int_{K_Y}
    b(Y,a_Y+w)H_Y(a_Y+w)\,d\mathsf G_{K_Y}(w)\,d\Omega^p(Y).
 \end{aligned}
\end{equation}
The integrands are extended by zero outside the indicated domains.
\end{lemma}

\begin{proof}
On each coordinate piece choose the first nonsingular $2p$-column
minor and write $G_Y=(V,Z)$ and $a=(s,t)$ accordingly. With $t$
fixed we solve
\[
 s=-V^{-1}(c_Y+Zt),\qquad
 D_Ys=-V^{-1}(\partial_Y R)_a .
\]
By \eqref{w:jac} the absolute Jacobian from $Y$ to $s$ is
$H_Y(a)/|\det V|$. With $Y$ fixed, parametrising the affine solution
space by $t$ has volume factor
\[
 \sqrt{\det\bigl(I+Z^\top(VV^\top)^{-1}Z\bigr)}
       =\frac{\sqrt{\det(G_YG_Y^\top)}}{|\det V|}.
\]
Dividing the two factors and using $|a_Y+w|^2=|a_Y|^2+|w|^2$ gives
\eqref{w:density}. The codimension is $2p$, giving $(2\pi)^{-p}$.
Each output carries its Darboux area $d\Omega$. Replacing it by
$d\mu$ would require the additional factor $m^p$.

For the coordinate and minor choices, restrict the local open inverse
charts to a countable disjoint Borel partition, assigning boundary
points by the same rule. On the doubled ball a field and a starting
point determine just one sequence. Hence the change of variables has
multiplicity one. Orthogonal bases of the kernels may be chosen
measurably by projecting the coordinate vectors in order and applying
Gram--Schmidt to the successive independent projections.
\end{proof}

The acceptance indicator can be included in $b$ while the finite
coordinates still have their original Gaussian law. To remove the
distinctness restriction, suppose a point repeats in the window.
Invertibility of $F$ gives a positive return to $z_0$. Up to and
including its first such return at time $p'\le p$, the outputs
$z_1,\ldots,z_{p'}$ are distinct, so the corresponding $u_l$ are
distinct by invertibility of $\mathsf Y_W$. Apply \eqref{w:density}
to that prefix. The last coordinate is restricted to the singleton
$\{z_0\}$, of zero area. Taking a finite union over $p'$ and
integrating over tails and starting points discards all repeats
at zero cost. This argument never applies the density formula to a
sequence with a rank defect.

\subsection{Two estimates at prescribed times}\label{w:probability}

All interpolation costs below use the Euclidean norm of the same
finite vector $h$ and refer to the derivatives of
$(\mathcal L h)\circ e$ in the fixed base charts. For $0\le i<j\le2Q$
let $\mathcal J_{ij}$ be the larger of the two least norms needed to
produce a coordinate differential at $u_j$, with differential zero
at $u_l$ for $i<l<j$. There is no constraint at $i$ or outside this
subwindow. For $1\le t\le2Q$ let $\mathcal C_t$ be the least norm
needed to produce zero differential at all $2Q$ outputs, Hessian $I$
at $u_t$ and zero Hessian at every other output. The vanishing of the
differential makes the Hessian variation a quadratic form under changes
of chart. Formula \eqref{w:jets} gives finite costs at distinct points.
The minimising vectors are measurable, for instance by using the
pseudoinverse on each rank stratum.

\begin{lemma}\label{w:two}
For fixed indices as above, $s\ge0$ and $J,r>0$,
\begin{align}
 \mathbb E_{\mathcal A}
 \big|\{D(0,t,2Q)\ge s,\ \mathcal C_t\le J\}\big|
      &\le CJe^{-s},\label{w:angle-bound}\\
 \mathbb E_{\mathcal A}
 \big|\{d(z_i,z_j)\le r,\ \mathcal J_{ij}\le J\}\big|
      &\le C(j-i)^2 J^2r^2 .\label{w:return-bound}
\end{align}
\end{lemma}

\begin{proof}
\emph{Rotation at a fixed output.}
Use \eqref{w:density} with $p=2Q$. Fix the tail, $z_0$ and $Y$.
The least vector $h_t$ defining $\mathcal C_t$ is a nonzero element
of $K_Y$ determined by these data. Split the Gaussian on $K_Y$ along
the unit vector $h_t/\mathcal C_t$ and fix the orthogonal coordinates.
Write $\xi$ for the remaining standard normal coordinate. On this line
the doubled ball cuts out an interval. The outputs are constant on
the interval and every Hessian is fixed except the one at $t$, whose
increment is $hI$ for $h=\Delta\xi/\mathcal C_t$.

The maps
\[
 A_0=DP_0(z_{t-1})DF^{t-1}(z_0),\qquad
 N=DF^{2Q-t}(z_t)
\]
are constant there. Choose a unit maximal right singular vector $v_0$
of $A_0$, fixing ties once, and put $x=A_0v_0$. At the current point
of the line abbreviate $A=A_t$, $B=B_t$, $H=D^2W(u_t)$ and let
$v=A^{-1}x$, $w=Bv$. The fixed differential $D\Psi(u_t,p_t)$ sends
\[
 (v,Hv),\qquad (\partial_h v,H\partial_h v+v)
\]
to $(x,w)$ and $(0,\partial_h w)$, respectively. Applying
\eqref{w:psi} to this pair and using symmetry of $H$ gives
\begin{equation}\label{w:rotation}
             \Omega_{z_t}(w,\partial_h w)=v^\top v .
\end{equation}
The right hand side is the Euclidean square in the chosen base
coordinates. In an oriented $g$-orthonormal frame the angular velocity
is $v^\top v/\|w\|_g^2$, bounded above and below by positive constants
by the bounds for $B$ and $B^{-1}$. The allowed $h$-interval has
bounded length by the absolute Hessian bound. Thus the number of
turns of the line through $w$ in projective space is uniformly bounded.

We have $\|w\|_g\ge c\|M_t A_0\|_g$ by the bounds for $M_t^{\pm1}$.
Let $s_N$ be a least right singular line of $N$, choosing a fixed line
in case of equality. On the event $D(0,t,2Q)\ge s$,
\[
 |\sin\angle(w,s_N)|
 \le \frac{\|Nw\|_g}{\|N\|_g\|w\|_g}
 \le C\frac{\|NM_t A_0\|_g}{\|N\|_g\|M_t A_0\|_g}
 \le Ce^{-s}.
\]
The angular speed and turn bounds give total allowed $\xi$-length
at most $CJe^{-s}$ when $\mathcal C_t\le J$. For bounded $s$ one may
use the entire $h$-interval.

Only $|\det A_t|$ in $H_Y$ varies along the line, and its ratio at
any two points of the interval is bounded. Let $\phi$ be the standard
one-dimensional normal density. From any accepted $\xi$ take the
unit segment in the direction of zero, continuing through zero if
necessary. It lies in the doubled ball by \eqref{w:unit}, and on it
$(\xi')^2-\xi^2\le1$. Consequently, with the other coordinates fixed,
\[
 \sup_{\xi\ \mathrm{accepted}}\phi(\xi)H_Y(\xi)
 \le C\int_{-\infty}^{\infty}\mathbf 1_{2\mathcal A}(\xi')
                      \phi(\xi')H_Y(\xi')\,d\xi' .
\]
Here and below a field indicator evaluated at coordinates denotes the
indicator of the resulting perturbation, and an empty admissible set
contributes zero. Multiply by the length bound and integrate back
over the orthogonal coordinates and $\pi_Y\,d\Omega^{2Q}(Y)$.
The right side is controlled by reversing \eqref{w:density} with
the full orbit weight on the doubled ball. Integrating over tails
and $z_0$ and dividing once by $\mathbb P(\mathcal A)\ge1/2$ proves
\eqref{w:angle-bound}.

\emph{The last output of a subwindow.}
For each map first move the starting point to $z_i$ by area
invariance. We now fix this new starting point inside the integral.
This is possible because $\mathcal J_{ij}$ uses only the next
$p=j-i$ steps. Apply \eqref{w:density} to these steps. Denote the
data for the first $p-1$ by $G_-,c_-,K_-,a_-,H_-,\pi_-$, and the
last two rows by $G_*,c_*$. Put
\[
 B_*=G_*|_{K_-},\qquad V_*=\operatorname{ran} B_*^\top,\qquad
 U_*=\ker B_*,\qquad K_-=V_*\oplus U_* .
\]
Full row rank gives $\dim V_*=2$. The least solution is $a_-+v_*$
where
\[
 v_*=-B_*^\top(B_*B_*^\top)^{-1}(c_*+G_*a_-)\in V_* .
\]
The Schur complement of $G_-G_-^\top$ in $G_YG_Y^\top$ is
$G_*\operatorname{pr}_{K_-}G_*^\top=B_*B_*^\top$. Orthogonality gives
\[
       \pi_Y=\pi_-\frac{\phi_{V_*}(v_*)}{\sqrt{\det(B_*B_*^\top)}} .
\]
The reciprocal square root here is the area of the parallelogram
spanned by the columns of $B_*^\top(B_*B_*^\top)^{-1}$. These columns,
up to sign, are the two least variations defining $\mathcal J_{ij}$.
Thus this factor is at most $J^2$ on the event under consideration.
We also have $H_Y(a)\le C H_-(a)$ at a solution, since the last
determinant is bounded.

For any accepted $a=a_-+v_*+u$, $u\in U_*$, consider the half-disc
\[
                 h\in V_*,\qquad |h|\le 1/p,\qquad h\cdot v_*\le0 .
\]
We have $\phi_{V_*}(v_*+h)\ge e^{-1/2}\phi_{V_*}(v_*)$ since
$2v_*\cdot h+|h|^2\le1$. This translation stays in the doubled
ball and preserves the earlier outputs. It can move the last one.
The variation of each earlier Hessian is at most $C|h|$ by
\eqref{w:unit}. Each earlier $A_l$ depends affinely on its Hessian
at the fixed pair and has uniformly bounded inverse along the segment.
Integrating
$\partial\log|\det A_l|=\operatorname{tr}(A_l^{-1}\partial A_l)$
therefore gives
\[
             |\log H_-(a+h)-\log H_-(a)|\le Cp|h|\le C .
\]
The radius $1/p$ keeps this comparison uniform in the length of
the prefix. The half-disc has area at least $\pi/(2p^2)$. For each
$u$ integrate over it, change variable to $v_*+h$, enlarge the
integral to $V_*$, and then integrate over $U_*$. Orthogonality yields
\begin{equation}\label{w:average}
 \begin{aligned}
 &\phi_{V_*}(v_*)\int_{U_*}\mathbf 1_{\mathcal A}(a)
                         H_-(a)\,d\mathsf G_{U_*}(u)\\
 &\qquad\le Cp^2\int_{K_-}\mathbf 1_{2\mathcal A}(a_-+w)
                         H_-(a_-+w)\,d\mathsf G_{K_-}(w).
 \end{aligned}
\end{equation}
The orthogonal splitting can depend on the last output. After
integration the right side of \eqref{w:average} involves only the
prefix, including its chart choices. We can now integrate the last
point with respect to $d\Omega$ in the ball $d(z_i,z_j)\le r$, at
cost at most $Cr^2$. Reverse \eqref{w:density} for the prefix with
the factor $\pi_-\,d\Omega^{p-1}$ and the retained weight $H_-$.
After integrating over tails and starting points and dividing once
by the acceptance probability we obtain \eqref{w:return-bound}.
The empty prefix convention covers $p=1$.
\end{proof}

\subsection{Interpolation by groups of outputs}\label{w:group}

The products in \eqref{w:jets} have a degree bound linear in the
window length. To reduce the degree we use the surface dimension.
For each $u$ there are two components of
$\sin(\sigma e(u))$ whose differentials are independent there.
Choose finitely many projections
\[
 x_a(u)=\bigl(\sin(\sigma e_{a_1}(u)),\sin(\sigma e_{a_2}(u))\bigr)
\]
and inverse branches $\chi_a$ on neighbourhoods of closed concentric
squares
\[
       B_a^0\Subset B_a\Subset B_a^+\subset(-1,1)^2 .
\]
The images under $\chi_a$ of the interiors of $B_a^0$ cover $M$.
The label $a$ includes the branch. Each forward projection $x_a$ is
defined on all of $M$, including points outside that branch. We
order these charts and write $a(t)$ for the first inner chart
containing $u_t$ in its image.

Throughout this section use the local parameters
\begin{equation}\label{w:scales}
 \begin{gathered}
 d_*=Q^{0.99},\qquad n=\lceil Q^{0.15}\rceil,\qquad
 w=Q^{0.05},\qquad v_*=Q^{0.22},\\
 f=Q^{-0.32},\qquad b_*=\lceil Q^{0.02}\rceil,\qquad A=Q^{0.91}.
 \end{gathered}
\end{equation}
Partition the $2Q$ outputs in time order into $G$ groups of
$\lfloor n^2/4\rfloor$ points, with the last group possibly shorter.
Then $G=O(Q^{0.70})$. For every group $g'$ and chart $a$ choose a
real polynomial $P_{g',a}$ in two variables of degree at most $n$,
with sum of absolute monomial coefficients one, vanishing on all
$x_a(u_l)$ for $l$ in the group. We include even the points outside
the inverse branch. Such a polynomial exists since
$\binom{n+2}{2}>\lfloor n^2/4\rfloor$. For a measurable choice,
project the standard coefficient vectors onto the kernel of the
evaluation matrix on each rank stratum and normalise the first
nonzero projection.

Call a group bad at $t$ if
\begin{equation}\label{w:bad}
     |P_{g',a(t)}(x_{a(t)}(u_t))|<\exp(-nw).
\end{equation}
All other groups are good at $t$. Independently, join two output
indices $l,j$ by an edge if $d(z_l,z_j)\le\exp(-v_*)$. Let
$\mathcal P_t$ be the connected component of $t$ in this graph.
Call $t$ eligible for interpolation if $|\mathcal P_t|<b_*$ and at
most $fG$ groups are bad at $t$. In this use $|\mathcal P_t|$ is
cardinality. For output indices $l\ne j$ put
$\ell_{lj}=\log^+(1/d(z_l,z_j))$.

\begin{lemma}\label{w:costs}
If $t$ is eligible and $\mathcal P=\mathcal P_t$, then for $i<j$
in $\mathcal P$,
\begin{align}
 \log^+\mathcal J_{ij}
 &\le A/8+2\!\!\sum_{\substack{l\in\mathcal P\\i<l<j}}\ell_{lj},
       \label{w:Jcost}\\
 \log^+\mathcal C_t
 &\le A/8+4\!\!\sum_{l\in\mathcal P\setminus\{t\}}\ell_{lt}.
       \label{w:Ccost}
\end{align}
\end{lemma}

\begin{proof}
The component has physical diameter at most $2Q\exp(-v_*)$. On
$[-1,1]^2$ the normalised polynomial has gradient bounded by $Cn$.
Since $x_{a(t)}\circ\mathsf Y_W^{-1}$ is uniformly Lipschitz and
$nw=o(v_*)$, every good polynomial evaluated with this same
projection at any $u_j$, $j\in\mathcal P$, has absolute value at
least $\exp(-nw)/2$. Each member of $\mathcal P$ therefore belongs
to a bad group.

Write $\widehat P_{g'}$ for $P_{g',a(t)}$ evaluated at the two
corresponding ambient sine functions. Its Fourier sum norm is at
most one by submultiplicativity, since each sine has norm one.
For an index $s\in\mathcal P$ put
\[
 U_{g',s}=\widehat P_{g'}/\widehat P_{g'}(e(u_s))
       \quad(g'\text{ good}),\qquad
 R_{l,s}=b_l/b_l(e(u_s))\quad(l\ne s),
\]
where $g'$ denotes a group and $l$ a single output.
Denote the set of indices in bad groups by $\mathcal B$. For the
two gradient constraints at $j$ and the Hessian constraint at $t$
use, respectively,
\[
 \begin{aligned}
 &(T_j)_\nu\prod_{g'\ {\rm good}} U_{g',j}^{\,3}
              \prod_{\substack{l\in\mathcal B\\i<l<j}}R_{l,j}
              \qquad(\nu=1,2),\\
 &\frac{T_t^\top T_t}{2}\prod_{g'\ {\rm good}} U_{g',t}^{\,4}
              \prod_{l\in\mathcal B\setminus\{t\}} R_{l,t}^{\,2}.
 \end{aligned}
\]
The leading factor in each expression uses its own target chart.
All factors following it equal one at the target. The powers give
zero gradient at every required intermediate point in the first
case and zero derivatives through order two at all other outputs
in the second.

There are at most $fG\lfloor n^2/4\rfloor=O(Q^{0.68})$ bad indices.
The orders of the two expressions are
$O(Gn+Q^{0.68})=O(Q^{0.85})$, within the finite sum. The factors
$T_s$ and $b_l$ have uniformly bounded Fourier sum norms. By
\eqref{w:distance}, a factor $R_{l,s}$ costs at most $C+2\ell_{ls}$
in the logarithm of the norm. If $l\notin\mathcal P$, its distance
from each member of $\mathcal P$ is greater than $\exp(-v_*)$.
Collecting all costs other than the logarithms of distances inside
$\mathcal P$ gives, by \eqref{w:norm} and \eqref{w:spectrum},
\[
 \begin{aligned}
 &C\bigl(1+\log^+(1/\lambda)+Gnw+Q^{0.68}(1+v_*)\\
 &\hspace{39mm}{}+b_*+Q^{0.85}\log(2Q)\bigr)
       \le C'Q^{0.90}\le A/8 .
 \end{aligned}
\]
Here $0.70+0.15+0.05=0.90$, $0.68+0.22=0.90$ and
$0.85<0.90<0.91$. The fixed powers of the good factors affect only
the constant. Each remaining factor contributes $2\ell_{lj}$ in
the first expression and $4\ell_{lt}$ in the second. This proves
\eqref{w:Jcost} and \eqref{w:Ccost}.
\end{proof}

The polynomials in this proof use all the outputs. They bound a
minimum $\mathcal J_{ij}$ whose defining constraints use only the
subwindow. We will apply \eqref{w:return-bound} to that minimum at
fixed indices, without conditioning on a choice of component.

\subsection{An interval of large loss}\label{w:interval}

Take $L=Q^{C_1}$ with $C_1>0$ fixed large enough to dominate the
uniform geometric and one-step bounds below for large $Q$. In
particular $\|DF^{\pm1}\|_g\le L$. Divide the ineligible indices
into two types. An index of type I has $|\mathcal P_t|\ge b_*$.
An index of type II has $|\mathcal P_t|<b_*$ and more than $fG$
bad groups.

\begin{lemma}\label{w:large-interval}
Outside an event of expected area at most $C\exp(-cQ^{0.91})$,
each $z\in\mathcal D_Q$ admits $1\le a<k=Q$ such that
\begin{equation}\label{w:stretch}
 X(a,k)\ge d_*/4,\qquad D(0,t,2Q)\ge d_*/3\quad(a\le t\le k),
\end{equation}
and each index in $[a,k]$ is of type I or type II.
\end{lemma}

\begin{proof}
Order the members of a component of an eligible index by time.
Suppose two of them $i<j$ have rank difference $l$ and satisfy
$d(z_i,z_j)\le\exp(-Al^3)$. Take the least such $l$. If $l>1$,
the $s$th closest to $z_j$ among the $l-1$ intervening members is
at distance at least
\[
       \tfrac14\exp\bigl(-A(l/(s+1))^3\bigr),\qquad 1\le s<l.
\]
Otherwise these $s$ members and the two endpoints would all be at
pairwise distances less than $\exp(-A(l/(s+1))^3)$, by the triangle
inequality and the bound on the endpoints. Two of their ranks differ
by at most $l/(s+1)$, contradicting minimality. By \eqref{w:Jcost},
\[
 \log^+\mathcal J_{ij}
 \le A/8+O(l)+2Al^3\sum_{s=2}^{\infty}s^{-3}
 \le 3Al^3/4 ,
\]
since $2\sum_{s=2}^{\infty}s^{-3}
\le2(1/8+\int_2^\infty x^{-3}\,dx)=1/2$. For $l=1$ there is no
intervening term. For each fixed triple $i,j,l$ apply
\eqref{w:return-bound} with $J=\exp(3Al^3/4)$ and $r=\exp(-Al^3)$.
The bound is $C(j-i)^2\exp(-Al^3/2)$. The union over at most
$(2Q)^3$ triples has expected area $O(\exp(-cQ^{0.91}))$.

Off that union, the $s$th nearest other member to an eligible $t$
in its component has distance at least
\[
              \tfrac12\exp\bigl(-A((b_*-1)/s)^3\bigr).
\]
Indeed among $s+1$ such ranks, including $t$, two differ by at most
$(b_*-1)/s$. If the bound failed, taking a pair of least violating
rank difference would give one of the excluded triples. Summation of
\eqref{w:Ccost} now gives
\begin{equation}\label{w:feasible}
   \log^+\mathcal C_t\le C A b_*^3=O(Q^{0.97}).
\end{equation}

The norm of an area-preserving linear map between oriented metric
planes equals that of its inverse, since its singular values are
reciprocal. Submultiplicativity in both directions gives
\[
           0\le D(i,t,j)\le2\min\{X(i,t),X(t,j)\}.
\]
For $z\in\mathcal D_Q$ we have $X(0,k)\ge d_*/2$. Starting at
$k=Q$, move the left endpoint backwards one step at a time until
$X(a,k)\ge d_*/4$ for the first time. Consecutive values differ by
at most $\log L$, so $a\ge1$ and $X(t,k)\le d_*/4+\log L$ for
$a\le t\le k$. Using
\[
 X(0,t)\ge X(0,k)-X(t,k),\qquad
 X(t,2Q)\ge X(k,2Q)-X(t,k)
\]
yields $D(0,t,2Q)\ge d_*-2X(t,k)\ge d_*/2-2\log L\ge d_*/3$.
Finally apply \eqref{w:angle-bound} at each fixed $t$ with
$J=\exp(CQ^{0.97})$ from \eqref{w:feasible} and $s=d_*/3$.
The additional expected area is at most
$CQ\exp(CQ^{0.97}-Q^{0.99}/3)$. Off these two unions and the null
set of repeated points no eligible index can remain in $[a,k]$.
\end{proof}

\subsection{A family of curves for visits of type II}\label{w:curves}

We now fix an accepted map $F$. At the base points use the dynamics
\[
                \mathcal F=\mathsf Y_W^{-1}\circ F\circ\mathsf Y_W,
                  \qquad u_{l+1}=\mathcal F u_l .
\]
Both $\mathcal F$ and its inverse have a uniform Lipschitz bound
$\Lambda\ge1$ and uniform holomorphic extensions in buffered charts.
Let $C_0\ge1$ bound the Lipschitz constants of all forward
projections $x_a$ on $M$ and of the inverse branches $\chi_a$ on
$B_a^+$. Set
\begin{equation}\label{w:tracking-scales}
 \delta=\exp(-w/10),\qquad R_*=Q^{0.02},\qquad
 \epsilon_*=\exp(-R_*),\qquad
 h=\left\lfloor\frac{w}{1000\log(2L)}\right\rfloor .
\end{equation}
We take $L\ge32C_0^2\Lambda$. We will describe a block of at most
$h$ consecutive type II visits to accuracy $O(\epsilon_*)$ using one
common list of curves and one further label per block. The number
of possible labels for a given list will be polynomial in
$Q/\epsilon_*$, with a degree independent of the block length.

\subsubsection*{A short list for the whole orbit}
For one orbit choose
$s=\lceil4f^{-1}\log(2Q)\rceil$ groups independently and uniformly
with replacement. A fixed type II index misses all its bad groups
with probability at most $\exp(-sf)$. The union of the failure
events over the $2Q$ indices has probability less than one. Thus
there is a list meeting a bad group at every type II visit. Round
the monomial coefficients of the polynomials for these groups in
\emph{all} charts to a mesh $\exp(-2nw)/(n+1)^2$. Each rounded
polynomial $\widetilde P$ has sum of absolute coefficients in
$[1/2,2]$. Since the number of charts is fixed, the logarithm of
the number of possible rounded lists is bounded by
\begin{equation}\label{w:list}
        Cs n^2(nw+\log(2n))+Cs\log(2Q)=O(Q^{0.82}\log Q).
\end{equation}
The last term allows for recording the group labels. Sampling here
proves existence of a list for each orbit. For the fixed map we use
one common construction for all orbits with a given rounded list.

In each middle square $B_a$ let $\Gamma_a$ be the union, for that
list, of the two level sets of each rounded polynomial,
\[
                      \widetilde P=\pm\exp(-nw/2).
\]
At every type II visit, in its chosen inner chart some rounded
polynomial has absolute value at most $2\exp(-nw)$. There is a level
point in the square of half-side $r_*=\exp(-w/8)$ about that point.
Indeed this square is contained in $B_a$ for large $Q$. If
$|\widetilde P|\le\exp(-nw/2)$ throughout it, interpolation on
$n+1$ equally spaced nodes in each direction would bound the sum of
absolute coefficients by
\[
            (n+1)^2(Cn/r_*)^{2n}\exp(-nw/2)<1/2 .
\]
Each univariate Lagrange denominator is at least $(2r_*/n)^n$
in absolute value and each numerator has coefficient sum at most
$C^n$. The displayed inequality follows from
$2n\log(1/r_*)=nw/4$ and $n\log n=o(nw)$. This contradicts the
normalisation, so continuity gives the level point. Its image under
$\chi_a$ lies within $\delta$ of $u_t$.

Keep distinct chart copies in the disjoint union
\[
       \mathcal G=\bigsqcup_a \{a\}\times\Gamma_a,\qquad
       \pi(a,x)=\chi_a(x) .
\]
For $y,y'\in\mathcal G$ we measure errors by $d(\pi y,\pi y')$,
which can vanish for points in different copies. Connectivity and
counts will always refer to the labelled union.

\subsubsection*{Determining the inverse branch in one step}
Let
\[
 d_0=\min_a\operatorname{dist}_d\bigl(
       \chi_a(B_a),\,M\setminus\chi_a(\operatorname{int}B_a^+)\bigr)>0 .
\]
Subdivide each $B_a$ into a fixed fine grid of closed squares $C$,
assigning shared edges to the first incident square. Choose the grid
so that $\mathcal F\chi_a(C)$ has diameter less than $d_0/8$ and
$x_b\mathcal F\chi_a$ extends holomorphically from the centre to a
polydisc of ten times the half-side with a uniform bound for every
$b$. For a source cell $C$ enable a target branch $b$ precisely when
the image of the cell centre under $\mathcal F\chi_a$ is within
$d_0/3$ of $\chi_b(B_b)$. Since $1/3+1/8<1$, the entire image of
the cell then belongs to $\chi_b(\operatorname{int}B_b^+)$. Conversely
a point of the cell mapping within $d_0/8$ of $\chi_b(B_b)$ guarantees
that $b$ is enabled. This test uses the physical image in $M$,
where two points with the same projected coordinates can belong to
different branches.

For every enabled triple $(a,C,b)$ let $p_{a,C,b}$ be the Taylor
polynomial of $x_b\mathcal F\chi_a$ at the cell centre of degree
$m_0=O(w+\log Q)$, chosen with error at most $\delta$ on the cell.
The remainder is bounded by $C\sum_{j>m_0}(j+1)10^{-j}$ by the
complex margin. Only the true image must belong to the chosen outer
branch. We will compare the polynomial value with points of the
middle square in coordinate space.

\subsubsection*{An initial subdivision into arcs and points}
For each $b$, factor the level equations over $\mathbb R$, ignoring
nonzero constants and keeping distinct irreducible factors. The
coefficient lower bound rules out an equation identically zero.
The sum of degrees is at most $2sn$ in each chart. We describe a
decomposition into marked points and disjoint open arcs,
with at most $(Q/\epsilon_*)^C$ pieces in all. Marks include endpoints
and intersections as well as isolated real points of the curves.

Consider first a nonlinear irreducible factor $P(x,y)$ with a real
zero. It depends on $y$, since a univariate real irreducible with a
real zero is linear. Cut this factor by vertical lines through the
zeros of its leading coefficient in $y$ and through the abscissae
of all its intersections with
\[
 P_y=0,\qquad P_x+P_y=0,\qquad P_x-P_y=0,
\]
the other factors, the square boundary, the source grid edges and
a finer grid of spacing at most $\epsilon_*$ in both directions
with $O(1/\epsilon_*)$ lines. For each cutting line mark only its
intersections with the factor being cut. Their number is finite,
since $P(x_0,\cdot)\equiv0$ would imply $x-x_0\mid P$. None of the
three directional derivatives can vanish identically, for then $P$
would depend on a single linear coordinate and would be linear.
Their smaller degrees make them coprime to $P$.

Here is a bound for all these cuts and for later polynomial tests.
If $q$ depends on $y$ and $P\nmid q$, irreducibility and Gauss's
lemma give a nonzero resultant in $y$. Its Sylvester determinant
has degree in $x$ at most $2\deg P\deg q$. Each root gives at most
$\deg P$ points of $P=0$ on its vertical line. A nonzero univariate
test in $x$ gives at most $\deg q$ abscissae directly. These bounds,
including the further intersections on the cutting lines, are
polynomial in the degrees and the number of tests. For each linear
factor, including a vertical line, cut in its own linear parameter
at intersections with the boundary, other factors and transverse
grid edges of both grids. Include grid vertices and the finite
endpoints of coincident edges, assigning each coincident source
edge by the first-cell rule. Cutting each factor separately avoids
marking an entire vertical component when another factor is cut.

Between consecutive vertical cuts the leading coefficient of a
nonlinear factor is nonzero and its real roots are simple. The
roots continue in their order, and boundary crossings have already
been marked. This gives analytic graphs inside the square and
places every singular or isolated point among the marks. Where the
absolute slope is greater than one, its sign is fixed on the piece
by the cuts at $P_x=\pm P_y$. Exchange the two axes there. Choosing
the axes likewise for straight lines, every open arc has the form
\begin{equation}\label{w:arc}
             (t,\psi(t)),\qquad \alpha<t<\beta,\qquad
             |\psi'(t)|\le1 ,
\end{equation}
in its own ordered coordinates. The defining factor has nonzero
derivative in the second coordinate along the arc. The endpoint
limits exist and are marked. Split any other arc passing through a
mark there as well. Each mark adds at most the previous number of
arcs in cuts, still a polynomial bound. Every arc lies in a single
source cell with the prescribed edge convention. The fine grid
bounds its diameter by $O(\epsilon_*)$, also on a grid edge. After
removing the marks, each arc is relatively open and closed in the
labelled union, since closures of distinct arcs can meet only at
marks. If a polynomial test restricted to an arc is not identically
zero, its defining factor cannot divide that test. The same
resultant bound therefore applies to its zeros, with direct
substitution on a line.

\subsubsection*{A finite set of choices near a curve}
For a polynomial image $z$ in the coordinates of an enabled chart,
take as candidates all its initial marks and, for each initial arc
\eqref{w:arc} with $\alpha<z_\parallel<\beta$, the point
$(z_\parallel,\psi(z_\parallel))$ in that arc's coordinates. When the
target curve is nonempty a nearest candidate is at most $\sqrt2$
times as far from $z$ as a nearest point of the curve. To see this,
suppose a nearest point is $(t,\psi(t))$ on an open arc. Clamp
$z_\parallel$ to $[\alpha,\beta]$ to obtain $s'$, using the endpoint
mark if necessary. Since $s'$ lies between $z_\parallel$ and $t$,
\[
 \begin{aligned}
 |z-(s',\psi(s'))|
 &\le |z_\parallel-s'|+|z_\perp-\psi(t)|+|s'-t|\\
 &\le \sqrt2\,|z-(t,\psi(t))|.
 \end{aligned}
\]
A nearest point which is a mark is already a candidate.

\subsection{Following a block with one label}\label{w:tracking}

\begin{lemma}\label{w:blocks}
Fix the map, a rounded list and $1\le r\le h$. Consider orbit blocks
of $r$ consecutive outputs for which the associated base points are
all within $\delta$ of $\pi\mathcal G$. These blocks can be covered
by at most $(Q/\epsilon_*)^C$ classes, with physical diameter
$O(\epsilon_*)$ at every time in each class. The constant in the
exponent is independent of $r$.
\end{lemma}

\begin{proof}
\emph{Partial maps on the labelled curves.}
Use a local clock starting at zero for each block. Put
\[
 E_j=L^j\delta,\qquad \rho_j=(2C_0\Lambda+2)E_j,\qquad
 \tau_j=5\rho_j/2,\qquad \kappa=\delta^{3/5}.
\]
For $0\le j<h$, define a partial map $\mathsf P_j$ on $\mathcal G$
as follows. From the assigned source cell evaluate the polynomial
image in each enabled chart. In a fixed ordering of all the candidates
just described choose the first whose distance from its corresponding
polynomial image is at most $\tau_j$. Leave the map undefined if
none qualifies. Only the initial marks and initial arcs enter this
rule. All later subdivisions will be made on the source and will
leave these candidate lists unchanged.

Suppose $d(\pi y,u_l)\le E_j$ and $u_{l+1}$ lies within $\delta$ of
$\chi_b(\Gamma_b)$ for some $b$. Then $\mathcal F\pi y$ is within
$\Lambda E_j+\delta<d_0/8$ of that set, so $b$ is enabled. Its
polynomial image is within $C_0(\Lambda E_j+\delta)+\delta\le\rho_j$
of $\Gamma_b$. The candidate estimate and $\sqrt2<5/2$ guarantee
a choice. For any selected candidate the true image is in the
corresponding outer branch. The inverse Lipschitz bound gives
\begin{equation}\label{w:local-error}
            d(\pi\mathsf P_j y,\mathcal F\pi y)
               \le C_0(3\rho_j+\delta).
\end{equation}
This inequality holds whenever $\mathsf P_j y$ is defined, even
without a nearby true orbit. Since
\[
 C_0(3\rho_j+\delta)+\Lambda E_j
    \le (6C_0^2\Lambda+7C_0+\Lambda)E_j\le E_{j+1},
\]
induction from an initial point within $\delta$ tracks the entire
block. Moreover
\[
 E_h\le\exp(-0.099w)=o(\kappa),\qquad
                    \kappa=\exp(-0.06w).
\]
In particular \eqref{w:local-error} is at most $E_h$ for any
defined step, including steps in a sequence that later stops.

\emph{One subdivision for all single steps.}
On a fixed initial source arc let $p$ be the polynomial image in
one enabled target chart. For a target mark $a'$ test the sign of
$|p-a'|^2-\tau_j^2$. If this vanishes identically the mark always
qualifies. For a target arc \eqref{w:arc} first test
$p_\parallel-\alpha$ and $p_\parallel-\beta$. A value identically
equal to an endpoint excludes the open arc, leaving the endpoints
as marks. For the irreducible equation $q$ of the target arc, in its
ordered coordinates, also test
\begin{equation}\label{w:tests}
        q(p_\parallel,p_\perp+\tau_j),\qquad
        q(p_\parallel,p_\perp-\tau_j).
\end{equation}
Cut the source arc at all zeros of the tests whose restrictions to
it are not identically zero.

On each remaining connected piece the condition
$\alpha<p_\parallel<\beta$ is constant. Where it holds, qualification
means $|p_\perp-\psi(p_\parallel)|\le\tau_j$. For a nonidentically
zero test in \eqref{w:tests}, equality on that side is excluded in
the open piece. If the test vanishes identically, consider the set
on which the specified root satisfies
\[
                    p_\perp\pm\tau_j=\psi(p_\parallel).
\]
This set is relatively closed by continuity. At an equality point
the derivative $\partial_2q$ with respect to the second coordinate
is nonzero.
Local uniqueness of a root by the implicit function theorem gives
equality in a neighbourhood, so the set is relatively open as well.
Thus the specified root agrees everywhere on the piece or nowhere.
In the latter case the sign of the difference is fixed by continuity.
This treats each side of the inequality even when another root of
the equation makes the test identically zero. The label of the first
qualifying candidate is constant, or no candidate qualifies.

Let $E$ be the initial marks together with all source cuts for all
$j<h$. If the initial number of arcs and marks is $A_0$, we used
at most $Ch(1+A_0)^2$ tests. Their degrees are at most $2m_0$ for
a point, $m_0$ for the endpoints and $(\deg q)m_0$ for
\eqref{w:tests}, hence at most $\max\{2,n\}m_0$. By the resultant
bound of Section~\ref{w:curves}, $|E|$ and the number $A_1$ of
remaining arcs are both at most $(Q/\epsilon_*)^C$. On each such
refined arc every $\mathsf P_j$ is either undefined throughout or
continuous into one labelled target copy. At the new marks we still
apply the original candidate rule. An arc may map to a single mark.

\emph{One interval for each time and target mark.}
For two auxiliary sequences defined up to time $i+1$, write
$\Delta_i$ for their physical distance at time $i$ after projection
by $\pi$. The two Lipschitz bounds for $\mathcal F$ and
\eqref{w:local-error} imply
\begin{equation}\label{w:both}
 \Delta_i\le L(\Delta_{i+1}+4\kappa),\qquad
 \Delta_{i+1}\le L\Delta_i+4\kappa .
\end{equation}
Fix a refined initial arc $I$, a time $1\le j<r$ and a labelled mark
$e'\in E$. Collect the starting parameters in $I$ whose auxiliary
sequence is defined up to $j$ and reaches $e'$ then, including
sequences that stop later. This set need not be connected. Two such
sequences have $\Delta_j=0$, so the first inequality of
\eqref{w:both} gives $\Delta_0\le CL^j\kappa$. The parameter of
$I$ is one component of a globally Lipschitz forward projection.
Thus the parameter set has diameter at most $CL^j\kappa$.

If the set is nonempty remove its closed spanning interval intersected
with $I$, even for a singleton. By \eqref{w:arc} and the inverse
Lipschitz bound, all starting points in the interval have physical
diameter at most $CL^j\kappa$. For those that complete the block,
the forward inequality of \eqref{w:both} bounds the diameter at every
time by
\[
 C(2L)^{2h}\kappa\le C\exp\bigl((0.002-0.06)w\bigr)=o(\epsilon_*).
\]
This argument allows the two sequences to use different charts or
candidates. Assign overlapping intervals in a fixed order.

On any remaining connected component containing a starting point
that completes the block, the first step, if needed, is defined and
continuous throughout the component. Its image cannot meet $E$,
since every prefix reaching a mark was included in the deletion
rule. The image is connected in the labelled disjoint union, so
it lies in a single refined arc. The completing sequence ensures
that the next required map is defined on that whole arc. Induction
keeps the component in a single refined arc at each time. Its
diameter there is $O(\epsilon_*)$. Components with no completing
sequence can be ignored. A starting mark contributes at most one
complete sequence. Counting the removed intervals, the complementary
pieces and the initial marks gives at most
\begin{equation}\label{w:classes}
              |E|+A_1(1+2r|E|)\le (Q/\epsilon_*)^C
\end{equation}
classes. In particular the count has only a linear factor in the
number of steps at this stage. Every true block under consideration
admits a tracking sequence, with errors at most $E_h=o(\epsilon_*)$.
Applying $\mathsf Y_W$ to compare the physical outputs proves the
lemma.
\end{proof}

\subsection{Covering the expanding interval}\label{w:cover}

The curves account for blocks consisting entirely of type II visits.
A block meeting a component of size at least $b_*$ can instead be
described from a short list of other intervals in the same orbit.
We continue to work with a fixed map.

\begin{lemma}\label{w:records}
The intervals $[a,k]$ in Lemma~\ref{w:large-interval} can be covered
by $\mathcal N$ classes with
\begin{equation}\label{w:count}
                   \log\mathcal N=O(Q^{0.98}(\log Q)^2).
\end{equation}
Each class has the same endpoints $a,k$ and diameter
$O(\epsilon_*)$ in the physical surface at every time in $[a,k]$.
\end{lemma}

\begin{proof}
Split the $2Q$ outputs into $N_h=\lceil 2Q/h\rceil$ consecutive
intervals of $h$ indices, allowing a short final interval. Separately
split $[a,k]$ into blocks of $h$ indices with the same convention.
In each block containing a type I visit choose one such time $t$.
We claim that in at least $b_*$ different intervals of the first
partition there is an index $l$ with
\begin{equation}\label{w:copy}
                    d(z_l,z_t)\le\exp(-v_*/2).
\end{equation}

If the component $\mathcal P_t$ meets $b_*$ intervals, the claim
follows from its diameter $2Q\exp(-v_*)$. Otherwise some $i,i+p$
in this component lie in the same interval, $1\le p<h$. Comparing
$F^pz_t$ with $F^pz_i=z_{i+p}$ gives
\[
           d(z_{t+p},z_t)\le (1+L^p)2Q\exp(-v_*).
\]
Let $m_p=p\lceil h/p\rceil\in[h,2h)$. Advance the pair at $t,t+p$
and sum the resulting distances at increments of $p$. There are
at most $2b_*h$ increments, each starting at most $2b_*h$ steps
after $t$. Thus
\[
 \begin{aligned}
 \max_{0\le j<b_*}d(z_{t+jm_p},z_t)
 &\le 4Qb_*h L^{2b_*h}(1+L^h)\exp(-v_*)\\
 &\le \exp(-v_*/2),
 \end{aligned}
\]
because $b_*h\log(2L)=O(Q^{0.07})=o(v_*)$. The times lie in
different intervals of the full window and are available since
$t\le Q$ and $2b_*h=o(Q)$. The argument uses $i+p$ only in the
initial comparison, so it works even if that index is near $2Q$.

For every selected $t$ there are now at least $b_*$ suitable
intervals among $N_h$. Sampling uniformly with replacement gives
one list of at most
\[
                  \left\lceil 4(N_h/b_*)\log(2Q)\right\rceil
\]
intervals meeting the requirement for every selected $t$. Indeed
the probability of missing any one requirement is at most $(2Q)^{-4}$
and there are at most $2Q$ of them. Record the labels of these
intervals and the grid cells of their first physical points in
$e(M)$ at mesh $\exp(-w)$. Each cell requires $O(w+1)$ in the
logarithm of the count by compactness in fixed dimension. For each
block of the second partition containing a type I visit, record the
offset of $t$ inside that block and the absolute time $l$ of a
corresponding visit \eqref{w:copy} in a listed interval.

For two orbits with the same record, advance from the first point
of that listed interval to $l$, compare at $t$ by \eqref{w:copy},
and propagate in both directions from $t$ inside its block. The
lower Lipschitz bound for the embedding and the bounds for
$F^{\pm1}$ give distance at most
\[
         CL^{2h}\bigl(\exp(-w)+\exp(-v_*/2)\bigr)=o(\epsilon_*)
\]
at each time there. In the remaining blocks all visits are of
type II. Use a single rounded list from Section~\ref{w:curves}
for the full orbit and one class of Lemma~\ref{w:blocks} per
remaining block. Include $a$, the block lengths and types and all
the specified labels. By \eqref{w:list} and \eqref{w:classes},
\[
 \begin{aligned}
 \log\mathcal N\le C\bigl[&
  Q^{0.82}\log Q+
  (1+Q/(b_*h))(w+\log Q)\log Q\\
 &{}+(1+Q/h)(Q^{0.02}+\log Q)\bigr].
 \end{aligned}
\]
Indeed the interval labels and grids are shared across all blocks
of the first kind. Since $h\asymp Q^{0.05}/\log Q$, their term is
$O(Q^{0.98}(\log Q)^2)$. The separate block labels contribute
$O(Q^{0.97}\log Q+Q^{0.95}(\log Q)^2)$. This proves \eqref{w:count}
with the claimed diameters.
\end{proof}

\subsection{Derivative integrals in orbit tubes}\label{w:tubes}

For each nonempty class in Lemma~\ref{w:records} choose one
representative orbit $(z_i^*)$. At time $a$ take the tube
\[
       V=\{x\in M:d(F^{i-a}x,z_i^*)\le C\epsilon_*
                                  \text{ for all }a\le i\le k\},
\]
with $C$ large enough to contain the class at time $a$. We claim
\begin{equation}\label{w:tube}
           \int_V\|DF^{k-a}(x)\|_g\,d\Omega(x)
               \le \exp\bigl(O(Q^{0.98}(\log Q)^2)\bigr).
\end{equation}
We need an integral on the tube itself, whose intersection with a
coordinate line may have many components.

At each representative point fix a Darboux chart with a uniform
margin. Each one-step map in consecutive charts is holomorphic
on the ball of radius $L^{-1}$ about the representative point with
first derivative bounded by $L$. This follows by taking the charts
on inner boxes and using the common complex neighbourhoods. Divide
the $k-a$ steps into $J$ successive segments of length
\[
       \ell=\left\lfloor\frac{R_*}{100\log(2L)}\right\rfloor,
                 \qquad J\le1+Q/\ell ,
\]
shortening only the last segment if necessary. Use the same chart
at the common endpoint of adjacent segments. Thus their coordinate
maps $G_i$ compose exactly, and the coordinate changes cancel at
the intermediate points.

Each $G_i$ is uniformly bounded on a complex polydisc of radius
$\exp(-R_*/2)$ about its representative starting point. Indeed the
complex displacement from the representative through at most
$\ell$ steps is bounded by
$C(2L)^\ell\exp(-R_*/2)\ll L^{-1}$. On the concentric polydisc of
radius $\exp(-3R_*/4)$ the first and second derivatives are bounded
by $B_0=\exp(CR_*)$ by Cauchy's inequalities. Let $U_i$ be its Taylor
polynomial of degree $Q^2$ at the centre. The function and first
derivative remainders there are bounded by
\[
 C\exp(3R_*/4)\sum_{m>Q^2}(m+1)^2\exp(-mR_*/4)\le\exp(-Q^2).
\]
Here the number of monomials in degree $m$ is $m+1$, and a first
derivative contributes at most a further factor $m$ divided by the
smaller radius.

Compare the true and polynomial compositions from the same point
of $V$ in the initial chart. If $\varepsilon_i$ is the position
error after $i$ segments, then $\varepsilon_0=0$ and
\[
 \varepsilon_{i+1}\le B_0\varepsilon_i+\exp(-Q^2),\qquad
 \varepsilon_i\le \exp(-Q^2)(2B_0)^i .
\]
This induction stays in the smaller polydiscs since the actual
points lie within $C'\exp(-R_*)$ of their centres and
$JR_*=O(Q\log Q)$. The derivatives of corresponding segment maps
evaluated along the two sequences differ by at most
$\exp(-Q^2)(1+B_0(2B_0)^J)$ by the second derivative bound.
Telescoping the product of derivatives, with all factors bounded
by $2B_0$, gives for $\Pi=U_J\circ\cdots\circ U_1$
\begin{align}
 \|\Pi-G_J\circ\cdots\circ G_1\|_{C^1(V)}
 &\le \exp\bigl(-Q^2+O((1+J)R_*)\bigr)<1,\label{w:C1}\\
 \log\max\{2,\deg\Pi\}
 &\le 2J\log Q=O(Q^{0.98}(\log Q)^2).\label{w:degree}
\end{align}
Here $V$ is read in the initial coordinates. The derivative error
bound follows, for instance, by multiplying the single-factor
difference by $J(2B_0)^{J-1}$.

On $V$ we have $|\Pi|\le C'$ by \eqref{w:C1} and the bounded terminal
chart. Restrict any component of $\Pi$ to a line parallel to one
coordinate axis. If nonconstant, this polynomial has at most
$\max\{1,\deg\Pi\}$ intervals of monotonicity. On each interval
its total variation on the full inverse image of $[-C',C']$ is
at most $2C'$. The integral of the absolute derivative over the
slice of $V$ is bounded by this variation on each interval, regardless
of how many pieces of the slice occur there. Constant restrictions
have derivative zero. Integrate over the transverse coordinate in
the bounded initial chart, sum over the two components and the two
directions, and use \eqref{w:C1}. The initial chart carries precisely
$d\Omega$, and comparison with $g$ at the two ends costs a uniform
constant. We conclude that
\[
                 \int_V\|DF^{k-a}\|_g\,d\Omega
                        \le C(1+\deg\Pi).
\]
Together with \eqref{w:degree} this proves \eqref{w:tube}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:window}]
Every orbit in the class satisfies \eqref{w:stretch}. Area
invariance, Markov's inequality and \eqref{w:tube} bound the area
of its possible starting points by
\[
 \begin{aligned}
 &\left|F^{-a}\{x\in V:\|DF^{k-a}(x)\|_g\ge\exp(d_*/4)\}\right|\\
 &\qquad\le \exp\bigl(-Q^{0.99}/4+O(Q^{0.98}(\log Q)^2)\bigr).
 \end{aligned}
\]
Multiplication by the count \eqref{w:count} still gives
$O(\exp(-cQ^{0.99}))$ since $Q^{0.98}(\log Q)^2=o(Q^{0.99})$.
This covering is applied separately to each fixed map. The deep
loss event and the exceptions in Lemma~\ref{w:large-interval} are
measurable. The deterministic area bound requires no measurable
selection of arcs, deleted intervals or representatives across
different maps.

Adding the expected exceptional area of that lemma proves the bound
for the first term of \eqref{w:estimate}. Since
$D_Q\le2Q\log L$, the second term satisfies the same bound after
decreasing $c$. For a single law on all the indicated scales,
nonnegativity permits summation inside the expectation. The sum of
$\exp(-c\,2^{0.91j}T^{0.91})$ over $j\ge0$ is at most
$C\exp(-c'T^{0.91})$, giving \eqref{w:dyadic}.
\end{proof}

\begin{remark}[Length of the window]\label{w:rank-limit}
The finite sum used in \eqref{w:density} is chosen for
\eqref{w:length}. With $Q$ fixed and $2p>d_Q$, the rank of $G_Y$
is at most $d_Q$, even at distinct base points. This obstruction
occurs on actual orbits. On a flat analytic torus take a translation
$P_0$ without periodic points and the law \eqref{w:law}. For a
fixed $p>d_Q/2$ the first $p$ outputs of the zero field are distinct
and remain so on a sufficiently small concentric $C^2$ ball in
$\mathcal S$ inside $\mathcal A$. This ball has positive probability.
One can make the expected norm of a far tail arbitrarily small and
apply Markov's inequality, then restrict the remaining finitely many
independent coordinates to a small open box. For a fixed starting
point and a tail with a positive such section, the smooth map from
the $d_Q$ finite coordinates to $M^p$ has image of zero
$\Omega^p$-measure there by the dimension inequality. A density
with respect to full product area cannot hold in that range.
\end{remark}

\begin{remark}[Choice of background]\label{w:background}
The timing of the choice of $P_0$ matters already for
\eqref{w:return-bound}. On the flat unit torus set
\[
 P_*(x,y)=\bigl(x+\sin(2\pi y)/(4\pi),y\bigr).
\]
With $W_0=0$ and a fixed small amplitude as in \eqref{w:law}, a
choice $P_0=S_W^{-1}\circ P_*$ made after sampling would keep uniform
analytic bounds in both directions on the doubled ball and force
$F=P_*$. The levels with rational translation amount form a null set.
At a single output the first polynomial in \eqref{w:jets} bounds
$\mathcal J_{01}$ independently of the return radius. Yet the area
where $d(z_0,z_1)\le r$ is at least $cr$ for small $r$, as seen near
$y=0$. This contradicts the $O(r^2)$ conclusion of
\eqref{w:return-bound} under that change of hypotheses. The example
concerns the return estimate alone.
\end{remark}
\section{An entropy criterion for a finite return}\label{sec:island}

We construct a fixed plane map \(G\) and specify how well a return
must approximate it. The accuracy needed on an expanding region
depends on the return time. A fixed accuracy on a surrounding
annulus will suffice to keep the return inside its chart.

\subsection{The expanding region}\label{i:model}
We use the four-boundary construction of Berger and Turaev
\cite[Section~3]{BT19}. We give the construction in coordinates to identify
the singularity of the frame used below. On the flat torus of
area one consider the symmetric matrix
\[
 A=\begin{pmatrix}13&8\\8&5\end{pmatrix},\qquad
 \Lambda=9+4\sqrt5,\qquad \chi_A=\log\Lambda .
\]
Its eigenvalues are \(\Lambda,\Lambda^{-1}\). Since \(A\) is
the identity modulo two, it fixes the four points of order dividing
two. In a positive orthonormal eigenbasis, expanding direction
first, use local coordinates
\[
 (X,Y)=\sqrt{2t}(\cos\theta,\sin\theta),\qquad
 dX\wedge dY=dt\wedge d\theta
\]
about each of these points. Remove the points and adjoin four
boundary circles by using \(t\ge0\) as a smooth boundary coordinate.
The involution \(z\mapsto-z\) now acts freely, by translation
through \(\pi\) on the boundary circles. The quotient has an area
form \(\sigma\) of mass \(1/2\). In its collars \(\theta\) is taken
modulo \(\pi\). Since \(XY=t\sin2\theta\), the induced map
\(G_{\rm q}\) is, in a sufficiently small collar, the time
\(\chi_A\) map of
\begin{equation}\label{i:collar}
 \dot t=2t\cos2\theta,\qquad \dot\theta=-\sin2\theta .
\end{equation}
This follows by writing the linear flow in the eigenbasis.
For \(|s|\le\chi_A\) the radial coordinate stays between
\(e^{-2\chi_A}t(0)\) and \(e^{2\chi_A}t(0)\), so both the forward
and the backward passages fit in the original coordinates after
shrinking the collars.

Here is a direct planar realisation of the quotient. In the
original torus coordinates \(u,v\) set
\[
 P=\cos(2\pi u),\qquad Q=\cos(2\pi v),\qquad
 R=\sin(2\pi u)\sin(2\pi v).
\]
These functions separate the orbits of the involution. The first
two give the coordinates up to sign, and the third determines the
product of the signs whenever both matter. The image is
\(R^2=(1-P^2)(1-Q^2)\), \(|P|,|Q|\le1\). Away from the four
corners the rank is two, using \(R\) when just one sine vanishes.
Every ray from the origin meets this surface once, by monotonicity
of the two sides up to the edge of the square, with the vertical
axis handled directly. The radial derivative of the defining
function, divided by two, is
\(R^2+P^2(1-Q^2)+Q^2(1-P^2)>0\) away from the corners.
Radial projection thus identifies the interior with the sphere
minus four points.

Near the corner \((\epsilon_1,\epsilon_2,0)\), \(\epsilon_i=\pm1\),
use the two coordinates on the sphere given by
\begin{equation*}
 \frac{(\epsilon_1P-\epsilon_2 Q,\,\epsilon_1\epsilon_2 R)}
      {\epsilon_1P+\epsilon_2 Q}
 =2\pi^2t\,(-\cos2\vartheta,\sin2\vartheta)+O(t^2),
\end{equation*}
where \(\vartheta\) is the angle in the original axes. The two
angles differ by a constant. The expansion contains only even total
degrees in the Cartesian variables. Hence the left side is
\(tW(t,\vartheta)\) with \(W\) smooth across \(t=0\) and
\(|W(0,\vartheta)|=2\pi^2\). In the radial coordinate
\(\rho=t|W|\) and direction \(W/|W|\) the map is smooth and invertible
up to the boundary. The angular derivative \(-2\) gives degree
\(-1\) from the circle of period \(\pi\) to the circle of period
\(2\pi\). Replace \(\rho\) by \(\rho+\delta_0\zeta(\rho)\) in
four disjoint collars, with \(\zeta=1\) near zero, supported in the
collar, and \(\delta_0>0\) so small that
\(\delta_0\|\zeta'\|_\infty<1/2\). This removes four open discs.
Stereographic projection from one of them, followed by scaling
and if necessary a reflection, gives an orientation-preserving
diffeomorphism \(h_0\) onto a compact planar region \(\overline I\)
inside \(\{|z|<1/4\}\). The coordinates just constructed extend to
both sides of each boundary circle.

We adjust area while keeping the four boundary components. Set
\(\sigma_0=(h_0^{-1})^*\sigma\), \(\sigma_1=c\,dx\wedge dy\),
where \(c=(2|I|)^{-1}\) and \(|I|\) is Euclidean area.
To find a primitive of \(\sigma_1-\sigma_0\) with zero tangential
restriction, extend its density smoothly to a rectangle and take
\[
 \alpha_0=\left(\int_{x_*}^x f(s,y)\,ds\right)dy
\]
for the extended density \(f\). Choose a point \(a_i\) in each
bounded complementary component. The forms
\(d\arg(z-a_i)/(2\pi)\) have period matrix \(-{\rm Id}\) on the
three inner circles with boundary orientation. Subtract a linear
combination to kill these periods. The outer period then vanishes
by Stokes' theorem and equality of the masses. Extend the resulting
boundary primitives normally into collars with cutoffs and subtract
their differentials. The resulting form \(\alpha\) has the desired
restriction. For \(\sigma_s=(1-s)\sigma_0+s\sigma_1\), the field
\(\iota_{V_s}\sigma_s=-\alpha\) is tangent to the boundary.
Its flow \(\varphi_s\) satisfies
\[
 \frac d{ds}\varphi_s^*\sigma_s
 =\varphi_s^*(\sigma_1-\sigma_0-d\alpha)=0.
\]
The densities stay positive on a common two-sided collar, where
the field can be extended and then cut off farther out. Consequently
\(h=\varphi_1h_0\) extends across the boundary and
\(h^*(dx\wedge dy)=\sigma/c\). This correction may reparametrise
each boundary circle.

On \(\overline I\) use \(hG_{\rm q}h^{-1}\). Its Hamiltonian in
the inner collars is
\[
 H_{\rm pl}=c^{-1}(t\sin2\theta)\circ h^{-1}.
\]
Extend this function across the boundary and cut it off in slightly
wider collars still inside \(\{|z|<1/4\}\). The field is tangent
to the boundary, and its time \(\chi_A\) map agrees with the given
map on an inner collar by \eqref{i:collar}. Use this flow map on
the complement. The pieces give a smooth compactly supported
area-preserving diffeomorphism of the plane. Finally compose it
with \(z\mapsto R_{2\pi\omega(|z|^2/2)}z\), where \(R_\alpha\)
is rotation through \(\alpha\) radians. Choose \(\omega\) smooth,
supported in \(1/2<|z|<3/4\) in the radial variable, and equal to
\(\gamma+w\) on a fixed closed subannulus
\[
 \mathcal T=\{|w|\le4\delta\},\qquad
 w=|z|^2/2-I_*,\qquad \gamma=(\sqrt5-1)/2 .
\]
This defines \(G\). The set \(I\) is invariant and its two-sided
boundary layer of width \(a\) has area at most \(Ca\).

\subsection{The relative change of frame}\label{i:frame}
On \(I\), lift \(h^{-1}\) locally through the double cover to
the punctured torus. Write \(B(z)\) for the differential in the
flat torus coordinates. The two choices differ by an overall
sign. With \(d_I(z)=\operatorname{dist}(z,\partial I)\), we have
\begin{equation}\label{i:framebounds}
 \begin{aligned}
 B(Gz)DG(z)B(z)^{-1}&=\pm A,\\
 \|B(z)^{\pm1}\|&\le C d_I(z)^{-1/2},&
 \|(\partial B)B^{-1}\|&\le C d_I(z)^{-1}.
 \end{aligned}
\end{equation}
Here \(\partial\) denotes any unit directional derivative. The
first identity follows from the construction. In a collar write
\[
 B=U D_t C_z,\qquad U=O R_\theta,\quad
 D_t=\operatorname{diag}((2t)^{-1/2},(2t)^{1/2}),\quad
 C_z=D_z(t,\theta),
\]
where \(O\) is the orthogonal change from eigenbasis to torus
coordinates. We have \(t\asymp d_I\), with \(C_z,C_z^{-1}\) and
\(\partial C_z\) bounded. The identity
\[
 (\partial B)B^{-1}=(\partial U)U^{-1}
 +U\big[(\partial D_t)D_t^{-1}
        +D_t(\partial C_z)C_z^{-1}D_t^{-1}\big]U^{-1}
\]
costs at most \(C/t\). Away from the collars all bounds are
uniform. In particular, along a segment \([y,y']\subset I\)
at distance at least \(a'>0\) from the boundary, continuous
lifting and integration give
\begin{equation}\label{i:relative}
 \|B(y')B(y)^{-1}-{\rm Id}\|
 \le \exp(C|y'-y|/a')-1 .
\end{equation}
Indeed the derivative of \(B(y+s(y'-y))B(y)^{-1}\) is its left
product by \((D_{y'-y}B)B^{-1}\) at that point.

\begin{remark}\label{i:sharp}
The power of the distance in this relative estimate can be seen
by taking \(y=h(t,\theta)\), \(y'=h((1+\delta')t,\theta)\) with
\(0<\delta'\ll1\). In the same orthogonal basis \(U\) the first
diagonal entry of the relative matrix is
\((1+\delta')^{-1/2}(1+O(\delta't))\).
Thus the change is at least \(c'\delta'\) for small \(t\), although
\(|y'-y|\asymp\delta't\). Postcomposing \(G\) by this translation
gives the same derivative at \(G^{-1}y\) and changes the matrix in
\eqref{i:framebounds} by at least a constant times \(\delta'\).
This is a single-step estimate.
\end{remark}

\subsection{An invariant curve for the actual return}\label{i:twist}
Fix a closed disc \(D_+\) concentric with, and slightly larger than,
the closed unit disc. There exists \(\epsilon_{\rm tw}>0\) such
that an area-preserving embedding \(U\) defined on a neighbourhood
of \(D_+\), with
\(\|U-G\|_{C^4(\mathcal T)}\le\epsilon_{\rm tw}\), has an invariant
Jordan curve in \(1/2<|z|<3/4\) surrounding the inner disc.
Here is the verification of the hypotheses of Herman's invariant
curve theorem \cite{Her86} in the form of
\cite[preprint, Section~3.6, (3.53)--(3.55)]{LMS}.

In this paragraph measure angles in turns. Using the small real
lift of the angular difference, write
\[
 U(\theta,w)=(\theta+\gamma+w+u(\theta,w),\,w+v(\theta,w)),
 \qquad \|u\|_{C^4}+\|v\|_{C^4}\le C\epsilon_{\rm tw}.
\]
The second component of \(K(\theta,w)=(\theta,w+u)\) has
\(w\)-derivative greater than \(1/2\). The inverse on
\(|y|\le\delta\) has uniformly bounded \(C^4\) norm and takes
values in \(|w|\le2\delta\), which \(U\) maps into
\(|w|\le3\delta\). There
\[
 KUK^{-1}(\theta,y)=(\theta+\gamma+y,\,y+\varphi(\theta,y)),
 \qquad \varphi=(v+u\circ U-u)\circ K^{-1}.
\]
Thus \(\|\varphi\|_{C^4}\le C\epsilon_{\rm tw}\). The pullback of
an essential Jordan curve and its image under \(U\) both surround
the origin, by the homotopy to the pure twist in the annulus.
If disjoint they are strictly nested. Yet the bounded interiors
have equal areas, since \(U\) embeds the entire disc and takes
the interior onto the bounded component of the complement of
the image curve. This proves the intersection property, which
survives conjugacy by \(K\).

For \(\gamma'=(-1-\sqrt5)/2\) and integers \(p,q\), \(q\ge1\),
if \(|q\gamma-p|\le1/2\) then
\[
 1\le|p^2+pq-q^2|=|(q\gamma-p)(q\gamma'-p)|,\qquad
 |q\gamma'-p|\le q\sqrt5+1/2<3q .
\]
Consequently \(q|q\gamma-p|\ge1/3\) for all such integers,
including the complementary case. With \(\Gamma=1/3\) and
\(\delta\) fixed, take \(\epsilon_{\rm tw}\) small enough that
each derivative of orders one through four of \(\varphi\) is
bounded by \(c_1\Gamma^2\) in the cited theorem. Pulling the
resulting invariant graph back by \(K\) proves the assertion.

\subsection{The finite-return criterion}\label{i:criterion}
Assume that \(f_0\) belongs to a family of analytic
symplectomorphisms with the common complex margins and bounds of
Section~\ref{sec:window}, for the maps and their inverses.
For \(p\in\mathbb N\) and \(L\ge\max(2,p)\) put
\begin{equation}\label{i:scale}
 N_*=\max\{p^{99},\,L,\,L^{10/9}/p\}.
\end{equation}
Let \(\mathcal Q\) be a \(C^5\) embedding of a fixed enlargement
of \(D_+\) in \(M\). We impose the following geometric bounds.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.1em]
\item \(\mathcal Q^*\Omega=\pm J\,dx\wedge dy\), with \(J\)
constant and \(J\ge e^{-L}\).
\item The closed \(e^{-L}\)-neighbourhood of
\(f_0^p\mathcal Q(D_+)\) is in the domain of \(\mathcal Q^{-1}\).
The chart and its inverse have norms through order five at most
\(e^L\) on the indicated domains, including this neighbourhood
for the inverse. We use a fixed finite atlas with margins.
\end{enumerate}
The true return is \(G_0=\mathcal Q^{-1}f_0^p\mathcal Q\).
The time \(p\) need not be the first return time.

\begin{theorem}\label{thm:criterion}
Given \(C_*>0\), there exist \(c_*,c>0\) and \(L_0\) depending
only on \(C_*\), the fixed model, the geometry and the uniform
single-step bounds, with the following property. Suppose that
\textup{(a)} and \textup{(b)} hold, \(L\ge L_0\), and
\begin{equation}\label{i:accuracy}
 \|G_0-G\|_{C^1(\overline I)}\le c_*/N_*,
 \qquad
 \|G_0-G\|_{C^4(\mathcal T)}\le\epsilon_{\rm tw}/2 .
\end{equation}
Then there is a real analytic symplectomorphism \(F\) such that
on a fixed smaller complex neighbourhood
\begin{equation}\label{i:criterionresult}
 \|F-f_0\|+\|F^{-1}-f_0^{-1}\|\le e^{-C_*L},
 \qquad h_\mu(F)\ge cJ/p .
\end{equation}
\end{theorem}

We prove the theorem in the rest of this section. A bound
\(\|G_0-G\|_{C^6(D_+)}\le c_*/N_*\) implies
\eqref{i:accuracy} for large \(L\). In particular, for a sequence
satisfying the geometric assumptions with \(p\to\infty\) and
\(L=O(p^{90})\), an error \(o(p^{-99})\) suffices.

\subsection{One perturbation and one return}
Use the law \eqref{w:law} with
\(P_0=f_0\), \(W_0=0\), \(W=\Phi\circ e\) and
\[
 \gamma_k=e^{-b|k|_1},\qquad
 \lambda=e^{-C_1L},\qquad
 \mathcal A=\{\|\Phi\|_{C^2(\mathcal S)}\le C_\Phi\lambda\}.
\]
Choose \(b\) larger than the exponential growth rate on the fixed
strip \(\mathcal S\). As in Section~\ref{w:setting}, \(C_\Phi\) can be fixed
so the ball has probability at least \(1/2\) and contains the
image of the unit ball in the standard Gaussian coordinates.
Even on the doubled ball \(S_W^{\pm1}-{\rm id}=O(\lambda)\)
on a fixed smaller complex neighbourhood, by the two projections
of the diagonal chart and their near-identity inverses. Set
\(F=S_W f_0\). The single-step maps and inverses differ from
\(f_0^{\pm1}\) by \(O(\lambda)\) on a common inner domain, and
hence in real \(C^5\) by Cauchy estimates.

For these maps
\begin{equation}\label{i:iterate}
 \|F^p-f_0^p\|_{C^4}\le Ce^{Cp}\lambda .
\end{equation}
Indeed, derivatives of each fixed order through five on segments
of length \(l\) are bounded by \(C_de^{C_d l}\). In the chain
rule for order \(d\) the highest derivative enters linearly,
with products of lower derivatives as the inhomogeneous term.
This gives the bound by induction. Replace one factor at a time,
using the fifth derivative to compare fourth derivatives at
nearby arguments. In ambient coordinates one can extend each
map of a segment by precomposing it with a fixed smooth tubular
projection, since the two arguments at a replacement are
\(O(\lambda)\) apart. The factor \(p\) is absorbed in the exponential.

First use \eqref{i:iterate} in \(C^0\) to keep the two endpoints
within \(e^{-L}/2\). The short geodesic between them lies in the
domain in \textup{(b)}. Comparing the two chart compositions in
\(C^4\) now costs only a fixed power of \(e^L\), using the fifth
derivative of the inverse. For a constant \(C_2\) independent
of \(C_1\), the actual return \(G_F=\mathcal Q^{-1}F^p\mathcal Q\)
satisfies
\[
 \|G_F-G_0\|_{C^4(D_+)}\le e^{C_2L}\lambda\le e^{-2L}.
\]
Choose \(C_1\) large enough for the endpoint condition and larger
than both \(C_2+2\) and \(C_*+1\). The constant signed area ratio
cancels at the two ends, so \(G_F\) is an area-preserving
embedding. Since \(N_*\le L^{99}\), for all large \(L\)
\begin{equation}\label{i:perturbed}
 \|G_F-G\|_{C^1(\overline I)}\le 2c_*/N_*=:\eta,\qquad
 \|G_F-G\|_{C^4(\mathcal T)}\le\epsilon_{\rm tw}.
\end{equation}
These estimates hold for every accepted map.

\subsection{Expansion up to a finite time}
Let \(k=\lceil A_0 N_*\rceil\), \(T=pk\), where \(A_0\ge1\) is
a large constant. Section~\ref{i:twist} gives a curve for \(G_F\)
whose closed interior \(D_F\) is invariant under this embedding.
Put
\begin{equation}\label{i:base}
 E=\mathcal Q(D_F),\qquad F^p E=E,\qquad
 \pi J/4\le |E|\le\pi J .
\end{equation}
Here \(|E|=\int_E\Omega\). The initial island \(I\) lies in every
such \(D_F\), though it may move under \(G_F\).

Fix \(\eta_0>0\) small and put \(a=\eta_0/k\). Remove from \(I\)
those points for which some actual iterate \(G_F^j z\),
\(0\le j\le k\), lies within distance \(a\) of \(\partial I\)
on either side. The area removed is at most
\(C(k+1)a\le |I|/2\), by area preservation on \(D_F\).
All remaining iterates stay in \(I\). In fact, if \(z\in I\)
and \(d_I(z)\ge a\), the ideal image \(y=Gz\) has
\(d_I(y)\ge a/\operatorname{Lip}(G^{-1})\). By \eqref{i:perturbed}
the segment to \(y'=G_Fz\) stays in \(I\) at distance at least
\(c'a\) from the boundary once
\(\eta/a\le 1/(2\operatorname{Lip}(G^{-1}))\). The exclusion of
the boundary layer gives \(d_I(y')\ge a\) for the next step.

Along this segment choose a continuous lift. Equations
\eqref{i:framebounds} and \eqref{i:relative} give
\begin{equation}\label{i:step}
 \begin{aligned}
 B(y')DG_F(z)B(z)^{-1}
 &= B(y')B(y)^{-1}(\pm A)
   +B(y')(DG_F-DG)(z)B(z)^{-1}\\
 &=\pm A+O(\eta/a).
 \end{aligned}
\end{equation}
In the second term each endpoint costs at most \(Ca^{-1/2}\).
Since \(\eta/a\le2c_*(A_0+1)/\eta_0\), for fixed \(A_0\) we
may choose \(c_*\) so small that each matrix in \eqref{i:step},
up to its overall sign, has positive entries. Let \(v_+\) be
the positive unit eigenvector of \(A\) and set
\(\chi_0=\tfrac12\log\Lambda\). For the matrix \(M_z\) with
the sign removed and \(v\) in the positive quadrant,
\[
 \langle v_+,M_zv\rangle
 \ge(\Lambda-C\eta/a)\langle v_+,v\rangle
 \ge e^{\chi_0}\langle v_+,v\rangle .
\]
We used symmetry of \(A\) and \(\langle v_+,v\rangle\ge c'|v|\).
The frame at any intermediate point cancels up to sign. Returning
to the surface costs at most \(C e^{2L}/a\) at the two endpoints
together. Hence on a set of area at least \(J|I|/2\),
\[
 \log\|DF^T\|\ge k\chi_0-2L-\log(k/\eta_0)-C\ge k\chi_0/2 ,
\]
since \(k\ge A_0 L\). Elsewhere the logarithm is nonnegative.
Consequently, for every accepted map and every such choice of \(E\),
\begin{equation}\label{i:start}
 H_T(E)\ge c_0J/p,\qquad c_0=|I|\chi_0/4.
\end{equation}

\subsection{Choice of the map and passage to entropy}
Write \(Q_j=2^jT\) and, with the same draw for all \(j\), define
\begin{equation}\label{i:total}
 Z_M(F)=\sum_{j\ge0}\frac1{2Q_j}
  \int_M D_{Q_j}\,{\bf1}_{\{D_{Q_j}\ge Q_j^{0.99}\}}\,\Omega .
\end{equation}
This random variable is measurable without any choice of invariant
curves. Since \(T\ge A_0 L^{10/9}\), the amplitude satisfies
\(\log(1/\lambda)=C_1L\le C_1 Q_j^{0.90}\) for all \(j\).
The dyadic estimate \eqref{w:dyadic} and Markov's inequality give
\begin{equation}\label{i:choice}
 \mathbb E_{\mathcal A} Z_M\le Ce^{-cT^{0.91}},\qquad
 \Pr_{\mathcal A}\{Z_M>c_0J/(4p)\}
       \le Cp\exp(L-cT^{0.91})=o(1).
\end{equation}
Indeed \(J\ge e^{-L}\), \(p\le L\), and
\(T^{0.91}\ge A_0^{0.91}L^{91/90}\).

Choose a map satisfying \(Z_M\le c_0J/(4p)\), then choose its
disc \(E\). Since every \(Q_j\) is a multiple of \(p\),
\eqref{eq:balance} applies. The sum for \(D_{Q_j}\ge Q_j^{0.99}\)
is bounded by \(Z_M\). The complementary sum is bounded by
\begin{equation}\label{i:shallow}
 \frac{|E|T^{-0.01}}{2(1-2^{-0.01})}
       \le C A_0^{-0.01}J/p ,
\end{equation}
using \(T\ge A_0p^{100}\). Fix \(\eta_0,\chi_0,c_0\) and
\(C_1\) first. Choose \(A_0\) large enough both for
\eqref{i:start} and to make \eqref{i:shallow} at most \(c_0J/(4p)\).
Next choose \(c_*\) small enough for \eqref{i:step}, and finally
increase \(L_0\) as needed. Summation gives
\[
 \lim_{j\to\infty}H_{Q_j}(E)\ge c_0J/(2p).
\]

Apply the multiplicative ergodic theorem \cite{Ose} on \(M\).
As \(0\le X_Q/Q\le C\), bounded convergence on \(E\) identifies
the limit with \(\int_E\lambda_+(F,z)\,\Omega\), where
\(\lambda_+\) is the largest Lyapunov exponent per iterate.
The symplectomorphism \(F\) is smooth on a closed surface, hence
has H\"older continuous derivative, and \(\mu\) is an absolutely
continuous invariant probability. Its two Lyapunov exponents sum
to zero. Pesin's entropy formula \cite{Pes77,Mane81,Mane83} gives
\begin{equation}\label{i:entropy}
 h_\mu(F)=\frac1m\int_M\lambda_+(F,z)\,\Omega
       \ge \frac{c_0 J}{2mp}.
\end{equation}
This proves Theorem~\ref{thm:criterion}. The argument only used
\(F^p E=E\). If the \(p\) sets \(F^i E\), \(0\le i<p\), are
pairwise disjoint modulo area zero, invariance of \(\lambda_+\)
improves the lower bound in \eqref{i:entropy} by a factor of \(p\).
\section{Approximation by quadratic H\'enon maps}\label{sec:word}

In the construction of the return map we shall prescribe a polynomial
of degree at most two at each point of a finite cycle. We take the
length of the cycle odd to solve the equations for the changes of
scale. Here we construct the corresponding plane maps and control
all the intermediate images of the disc.

Put
\[
 R(x,y)=(y,-x),\qquad V_\psi(x,y)=(x,y+\psi(x)),\qquad
 H_\psi=V_\psi R .
\]
Thus \(H_\psi(x,y)=(y,-x+\psi(y))\) and
\(H_\psi^{-1}(x,y)=(\psi(x)-y,x)\). We read a word from right
to left and write
\[
 P_0=\mathrm{id},\qquad P_i=H_{\psi_i}\cdots H_{\psi_1}.
\]
For a real set \(A\subset\mathbb R^2\), let \(A[\rho]\) be its
open Euclidean \(\rho\)-neighbourhood in \(\mathbb C^2\).
Write \(B_{\mathrm c}\) and \(B_{\mathrm r}\) for the complex
and real Euclidean balls, respectively. Write
\(\|\psi\|_{\mathrm{coeff}}\) for the largest absolute value of a
coefficient in the monomial basis.

\begin{theorem}\label{thm:word}
Let \(G_1\) be a compactly supported \(C^\infty\) area-preserving
diffeomorphism of the plane and \(D\) a closed disc. Fix \(D_0>0\).
For every sufficiently large integer \(n\) one can choose an odd integer
\(1\le N\le n\) and real polynomials \(\psi_1,\ldots,\psi_N\) of
degree at most two such that
\begin{equation}\label{wq:accuracy}
 \begin{gathered}
 \|P_N-G_1\|_{C^8(D)}\le Cn^{-D_0},\qquad B_n=\exp(C(\log n)^2),\\
 \max_{1\le i\le N}\|\psi_i\|_{\mathrm{coeff}}
 +\max_{0\le i\le N}\sup_D |P_i|\le B_n .
 \end{gathered}
\end{equation}
For \(x\in D\) and \(0\le i,j\le N\), in either order, the
consecutive product \(P_jP_i^{-1}\) satisfies
\begin{equation}\label{wq:subword}
 \sup_{B_{\mathrm c}(P_i(x),\,\exp(-C_1(\log n)^2))}
       \|D^u(P_jP_i^{-1})\|
 \le \exp(\Gamma_u(\log n)^2)
 \qquad (u=0,1,\ldots).
\end{equation}

Let \(\widehat H_i\) be real \(C^6\) maps defined on the open
unit neighbourhoods \(\mathcal U_i\) of \(P_{i-1}(D)\) in
\(\mathbb R^2\). If
\[
 \max_{1\le i\le N}\|\widehat H_i-H_{\psi_i}\|_{C^6(\mathcal U_i)}
 \le\zeta\le \exp(-C_2(\log n)^2),
\]
then the products \(\widehat P_j=\widehat H_j\cdots\widehat H_1\)
are defined on \(D\) and
\begin{equation}\label{wq:stability}
 \max_{1\le j\le N}\|\widehat P_j-P_j\|_{C^6(D)}
       \le \exp(C_3(\log n)^2)\zeta .
\end{equation}
The constants and the lower bound on \(n\) depend only on
\(G_1,D,D_0\), with an additional dependence on \(u\) for \(\Gamma_u\).
\end{theorem}

We prove the theorem in the rest of this section. To approximate the
flow of a single trigonometric mode, we conjugate a translation by a
polynomial map whose first coordinate approximates a cosine. Its
second coordinate can be large, so we shall estimate the Hamiltonian
of the conjugated flow before expanding the conjugacy into letters.

\subsection{From a plane isotopy to a sequence of modes}

We reserve the last letter \(R=H_0\) and approximate
\(G^\flat=R^{-1}G_1\). For \(0<t\le1\) set
\[
 F_t(z)=\frac{G^\flat(tz)-G^\flat(0)}{t}+tG^\flat(0)
       =\int_0^1 DG^\flat(stz)z\,ds+tG^\flat(0).
\]
The integral gives a smooth extension to \(F_0(z)=DG^\flat(0)z\).
Each \(F_t\) is a global diffeomorphism and
\(DF_t(z)=DG^\flat(tz)\) has determinant one.
Its inverse depends smoothly on \(t\) by the inverse function
theorem with parameters. Write \(DG^\flat(0)=OS\) by polar
decomposition. The path \(O(v) S^v\), where \(O(v)\) rotates from
the identity to \(O\), joins the identity to \(F_0\) in
\(\mathrm{SL}(2,\mathbb R)\). Reparametrise the two paths so that
each is stationary near its endpoints and concatenate them to obtain
a smooth isotopy \(f_t\), \(0\le t\le1\), ending at \(G^\flat\).

The field \(X(t,z)=\partial_t f_t(f_t^{-1}z)\) has zero divergence.
A primitive of \(\alpha_t=\iota_{X(t,\cdot)}(dx\wedge dy)\) is
\[
 \mathcal H(t,z)=\int_0^1(\alpha_t)_{sz}(z)\,ds .
\]
In particular \(X=X_{\mathcal H}=(\mathcal H_y,-\mathcal H_x)\)
and \(\mathcal H\) vanishes near both time endpoints. Fix a slightly
larger closed disc \(D'\) containing \(D\) in its interior. Cut off
\(\mathcal H\) in space, leaving it unchanged on a neighbourhood of
the compact set \(\bigcup_{0\le t\le1} f_t(D')\). Extend the result
periodically from a square containing its support in the interior,
and by zero in time outside \([0,1]\). Its time-one map still agrees
with \(G^\flat\) on \(D'\).

We recall a flow estimate used below. Suppose a piecewise smooth
field \(Z_s\) has \(\int\|Z_s\|_{C^r}\,ds\le A\) on the domains in
use. The displacement and all derivatives of orders \(1\) through
\(r\) of each partial flow are bounded in terms of \(A,r\)
as long as the trajectories stay in these domains. The same holds
for the inverse by reversing time. Indeed the first variation
satisfies \(\dot U=DZ_s\,U\). For the \(q\)-th variation of the
flow \(\Phi_s\) the linear part is the same, and the other terms
have the form
\[
 D^l Z_s(\Phi_s)
 [D^{q_1}\Phi_s,\ldots,D^{q_l}\Phi_s],
 \qquad l\ge2,\quad q_i\ge1,\quad \sum_i q_i=q .
\]
Induction and Gronwall's inequality give the assertion. For two
fields with the same integral bound at order \(r+1\), subtracting
the integral equations and then the variational equations gives
\begin{equation}\label{wq:flow}
 \|\Phi_s-\widetilde\Phi_s\|_{C^r}
 \le C_{A,r}\int_0^s \|Z_v-\widetilde Z_v\|_{C^r}\,dv .
\end{equation}
At each order the extra derivative bounds the change of evaluation
point along the segment between the two trajectories. We apply this
estimate on convex domains, up to first exit when necessary.

Let \(\kappa\) be \(2\pi\) divided by the spatial period. Pairing
opposite frequencies, write the nonconstant spatial modes as
\[
 \mathcal H_\nu(t,z)=f_\nu(t)\cos(\xi_\nu\cdot z+\phi_\nu),
 \qquad \xi_\nu=\kappa k,\quad \phi_\nu\in\{0,-\pi/2\},
\]
where \(k\) runs over one representative of each pair of opposite
nonzero vectors in \(\mathbb Z^2\).
Keeping the two real coefficients separate gives smooth \(f_\nu\)
even at their zeros. In the variables \((t,z)\) let
\(Y_0=\partial_t\) and \(Y_\nu=(0,X_{\mathcal H_\nu})\) for the
spatial modes. The spatially constant term has zero field.
Integration by parts \(s\) times in a direction with maximal
\(|k_i|\) gives
\[
 \|Y_\nu\|_{C^u_{t,z}}\le C_{u,s}(1+|k|_1)^{u+1-s}.
\]
There are \(O(1+l)\) modes with \(|k|_1=l\). Hence for fixed
\(u,b\) the sum of the norms is bounded and its tail over
\(|k|_1>m\) is \(O_{u,b}(m^{-b})\), by taking \(s>b+u+3\).
In view of \eqref{wq:flow}, truncating at \(m\) changes the
time-one map of the extended field by \(O_b(m^{-b})\) in \(C^9\).

\subsection{A splitting estimate uniform in the cutoff}

Fix an even integer \(b>4(D_0+4)\). For now keep \(m\) fixed and
let the step size \(h\) vary independently. Number the retained
spatial fields from \(1\) to \(M\), where \(M=O(m^2)\).
Write \(E_\nu(v)\) for the time-\(v\) flow of \(Y_\nu\), and
\(\Phi_{m,h}\) for the time-\(h\) flow of \(\sum_{\nu=0}^M Y_\nu\).
Start with
\[
 S^{[2]}_{m,h}
 =E_0(h/2)E_1(h/2)\cdots E_M(h/2)
   E_M(h/2)\cdots E_1(h/2)E_0(h/2).
\]
For even \(l=2,\ldots,b-2\) use the symmetric composition
of Yoshida~\cite{Yos},
\begin{equation}\label{wq:yoshida}
 \begin{aligned}
 a_l&=(2-2^{1/(l+1)})^{-1},\\
 S^{[l+2]}_{m,h}
   &=S^{[l]}_{m,a_lh}\, S^{[l]}_{m,(1-2a_l)h}\, S^{[l]}_{m,a_lh}.
 \end{aligned}
\end{equation}
The time translations act on the clock \(t\), and each spatial
flow uses its value at that stage. The middle step in
\eqref{wq:yoshida} runs backwards, which is allowed by the smooth
extension in time. Each full step advances the clock by exactly \(h\).

The linear term of the initial step agrees with
that of the exact flow since each field has total signed coefficient
one. Every method in the recursion satisfies \(S_{m,-h}S_{m,h}
=\mathrm{id}\). If the first difference from \(\Phi_{m,h}\) is
\(h^j R_j\), the coefficient of order \(j\) in this identity gives
\((1+(-1)^j)R_j=0\), since the maps at \(h=0\) are the identity.
This gives order two for the initial step. Given order \(l\), the
exact flows in the triple product compose to \(\Phi_{m,h}\).
The possible error of order \(l+1\) has coefficient
\[
 \big(2a_l^{l+1}+(1-2a_l)^{l+1}\big) R_{l+1}=0 .
\]
Symmetry excludes a first error at order \(l+2\). This proves the
order assertion using only finite Taylor expansions.

In a step of order \(b\) the absolute values of the coefficients
of each individual field sum to at most
\[
 K_b=\prod_{\substack{2\le l<b\\ l\ \mathrm{even}}}
          (2|a_l|+|1-2a_l|).
\]
Adjoin \(h\) as a frozen coordinate. Run each substep of coefficient
\(a\) on a unit interval with field \((haY_\nu,0)\) in
\((t,z,h)\). On \(|h|\le1\) the integral of the \(C^{b+12}\) norm
over the successive intervals is at most
\[
 C_b\left(1+\sum_{\nu=1}^M\|Y_\nu\|_{C^{b+12}}\right)\le C'_b .
\]
The single field \((h\sum_{\nu=0}^M Y_\nu,0)\) for the exact step
satisfies the same bound. The variational estimates therefore
control \(b+1\) derivatives in \(h\) together with nine state
derivatives, uniformly in \(m\). Taylor's formula gives
\[
 \|S^{[b]}_{m,h}-\Phi_{m,h}\|_{C^9_{t,z}}\le C_b |h|^{b+1}.
\]

Now take \(m=\lceil n^{1/4}\rceil\), \(h=1/m\) and perform \(m\)
steps. With derivatives taken only in the state, the integrated
field bounds at each fixed order over all steps are \(O_b(mh)\).
This holds for every consecutive product and its inverse, also
when whole steps are replaced by exact ones. Replace the steps one
at a time, using the tenth derivative of the remaining product to
compare ninth derivatives at different points. The total error is
at most \(C_b m h^{b+1}=C_bm^{-b}\).

Starting at \(t=0\), the clock at every spatial substep is
independent of the initial point in the plane. We thus obtain
\(S\le 2\cdot 3^{b/2-1}m M\le C_bm^3\) spatial maps
\(\Theta_s\), each the time-one map of a Hamiltonian
\[
 \mathcal K_s(z)=c_s\cos(\omega_s\cdot z+\varphi_s),\qquad
 c_s=h a f_\nu(t_s),\qquad
 (\omega_s,\varphi_s)=(\xi_\nu,\phi_\nu)
\]
for the mode \(\nu\), coefficient \(a\) and clock value \(t_s\)
of the substep.
The truncation and splitting estimates yield
\begin{equation}\label{wq:modes}
 \|\Theta_S\cdots\Theta_1-G^\flat\|_{C^9(D')}\le C_bm^{-b}.
\end{equation}
Since \(mh=1\), the absolute coefficient bound and the decay of
the Fourier coefficients give, for every fixed \(u\),
\begin{equation}\label{wq:weights}
 \sum_{s=1}^S |c_s|(1+|\omega_s|)^u
 \le K_b\sum_{\nu=1}^M \|f_\nu\|_\infty (1+|\xi_\nu|)^u
 \le C_{b,u}.
\end{equation}

\subsection{An area-preserving double-angle recursion}

By \eqref{wq:weights} with \(u=1\), all the successive mode
trajectories from \(D'\), including the motion within each mode,
lie in a fixed closed ball \(\mathcal B\) centred at the origin,
with distance at least four from its boundary. For a given mode
choose \(O_s\in\mathrm{SO}(2)\) with first row
\(\omega_s^\top/|\omega_s|\). In the coordinates \((x,y)=O_s z\)
the Hamiltonian is \(c\cos(ax+\phi)\), where
\(a=|\omega_s|\le Cm\), \(\phi=\varphi_s\), \(c=c_s\).
We suppress \(s\) during the construction of this mode.

Choose
\[
 K=\lceil C_{\mathrm{len}}\log n\rceil,\qquad
 C_{\mathrm{len}}>\frac{D_0+39/4}{\log(16/5)} .
\]
Put \(\epsilon=32^{-K}\) and \(d_j=\epsilon^{j+1}\) for
\(0\le j\le K\). Define
\[
 \begin{aligned}
 p_0(X)&=1-\frac{(aX+\phi)^2}{2\cdot4^K},
 &p_j(X)&=2X^2-1\quad(1\le j\le K),\\
 A_j(X,Y)&=(p_j(X)-d_jY,X/d_j),
 &L&=A_K\cdots A_0=(L_1,L_2).
 \end{aligned}
\]
Each \(A_j\) has determinant one and polynomial inverse
\((u,v)\mapsto(d_jv,(p_j(d_jv)-u)/d_j)\). Write
\((X_j,Y_j)=A_j\cdots A_0(x,y)\) and \(X_{-1}=x\). Since
\(d_j/d_{j-1}=\epsilon\), we have
\begin{equation}\label{wq:recursion}
 \begin{gathered}
 X_0=p_0(x)-\epsilon y,\qquad Y_j=X_{j-1}/d_j\quad(0\le j\le K),\\
 X_j=2X_{j-1}^2-1-\epsilon X_{j-2}\quad(1\le j\le K).
 \end{gathered}
\end{equation}
The ratio of successive scales makes the dependence on the
preceding coordinate small while preserving area exactly.

Put \(\tau=c_0/(1+m)\), with \(c_0>0\) so small that
\(|\operatorname{Im}(ax+\phi)|\le1/10\) on \(\mathcal B[4\tau]\)
for every mode. There the functions
\[
 \mathcal C_j=\cos\big((ax+\phi)/2^{K-j}\big)
\]
satisfy \(|\mathcal C_j|\le\cosh(1/10)<1.01\). Let \(e_j\) be the
supremum of \(|X_j-\mathcal C_j|\) there. Since \(m/2^K\to0\),
Taylor's formula gives \(e_0\le C(m^4 16^{-K}+\epsilon)\).
As long as the preceding errors are at most \(1/10\), the exact
double-angle identity and \eqref{wq:recursion} give
\[
 e_j\le 5e_{j-1}+C\epsilon,\qquad
 e_j\le 5^j e_0+C\epsilon(5^j-1)/4 .
\]
Indeed \(2|X_{j-1}+\mathcal C_{j-1}|<5\), and \(X_{j-2}\) is bounded,
using the fixed ball for \(j=1\). The bound with \(j=K\) is at most
\[
 C\big(m^4(5/16)^K+(5/32)^K\big)=o(1),
\]
which closes the induction for every \(j\le K\).

Cauchy's estimates on \(\mathcal B[2\tau]\) cost at most a factor
\(C(1+m)^{11}\) through order eleven. Since
\(m\le 2 n^{1/4}\), the choice of \(C_{\mathrm{len}}\) gives
\(m^{15}(5/16)^K=o(n^{-D_0-6})\). It follows that
\begin{equation}\label{wq:cosine}
 \|L_1-\cos(ax+\phi)\|_{C^{11}(\mathcal B[2\tau])}
       \le n^{-D_0-6}.
\end{equation}
Here the norms on complex domains use complex derivatives.

Write \(V_\lambda\) for the vertical translation by a constant
\(\lambda\). The time-\(v\) map of the Hamiltonian \(cx\) is
\(V_{-vc}\). Since \(L\) preserves \(dx\wedge dy\), the flow of
\(cL_1\) is exactly \(L^{-1}V_{-vc}L\). In particular it exists
globally, and \eqref{wq:cosine} estimates its Hamiltonian directly.
Restoring the mode index, set
\begin{equation}\label{wq:modeword}
 \widehat\Theta_s=O_s^{-1}L_s^{-1}V_{-c_s}L_s O_s,\qquad
 \widehat{\mathcal K}_s(z)=c_s L_{s,1}(O_s z).
\end{equation}
Run \(Z_s=X_{\mathcal K_s}\) and
\(\widehat Z_s=X_{\widehat{\mathcal K}_s}\) successively on unit
intervals in the original coordinates. Rotations preserve the
complex neighbourhood of \(\mathcal B\). By \eqref{wq:weights}
and \eqref{wq:cosine}, on \(\mathcal B[2\tau]\) we have
\[
 \sum_{s=1}^S\|\widehat Z_s-Z_s\|_{C^{10}}\le C_b n^{-D_0-6},
 \qquad
 \sum_{s=1}^S\big(\|Z_s\|_{C^{10}}+\|\widehat Z_s\|_{C^{10}}\big)
 \le C_b .
\]
For the exact modes the second bound uses
\(|\operatorname{Im}(\omega_s\cdot z+\varphi_s)|\le1/10\).
By \eqref{wq:flow} the real trajectories from \(D'\) differ by
at most \(C_b n^{-D_0-6}\) up to first exit from \(\mathcal B\).
The reserved distance to the boundary rules out such an exit.
The same estimate in \(C^9\) holds for the difference of every
pair of corresponding products through a complete mode. Thus
\eqref{wq:modes} implies
\begin{equation}\label{wq:full}
 \|R\widehat\Theta_S\cdots\widehat\Theta_1-G_1\|_{C^8(D)}
 \le C_b(m^{-b}+n^{-D_0-6})\le C n^{-D_0}.
\end{equation}

We also need complex control at the two ends of each
\(\widehat\Theta_s\). Compare a real trajectory of the approximate
fields with a complex trajectory of the same fields. Since the sum
of their first derivative bounds is at most \(C_b\), an initial
distance less than \(2\tau'\), where
\(\tau'=e^{-C_b}\tau/4\), stays below \(\tau\) by Gronwall's
inequality up to a possible first time of equality. Thus equality
cannot occur. For inputs in \(D[2\tau']\), both ends of every
complete mode, in its rotated coordinates, lie in
\(\mathcal B[2\tau]\). This comparison only involves the polynomial
flows in \eqref{wq:modeword}.

\subsection{Length and bounds for all prefixes}

Use the linear maps \(U_a(x,y)=(x+ay,y)\),
\(V_b^{\mathrm{lin}}(x,y)=(x,y+bx)\) and
\(D_d=\operatorname{diag}(d,d^{-1})\). Direct multiplication gives
\[
 \begin{aligned}
 D_d &= U_{d-1} V_1^{\mathrm{lin}} U_{d^{-1}-1}V_{-d}^{\mathrm{lin}},
 & D_d^{-1}&= D_{1/d},\\
 A_j &=D_{d_j}R^{-1}V_{-p_j/d_j},
 & A_j^{-1}&=V_{p_j/d_j}R D_{1/d_j}.
 \end{aligned}
\]
Use \(V_\psi=H_\psi R^3\), \(U_a=R^{-1}V_{-a}^{\mathrm{lin}}R\)
and write \(R^{-1}=R^3\) throughout. A vertical shear takes four
letters and a horizontal shear eight. Thus \(D_d\) takes \(24\)
letters, \(A_j\) takes \(31\) and \(A_j^{-1}\) takes \(29\).
A counterclockwise rotation by \(\theta\) with
\(|\theta|\le\pi/2\) is
\[
 U_{-\tan(\theta/2)}V_{\sin\theta}^{\mathrm{lin}}
 U_{-\tan(\theta/2)}.
\]
Splitting each rotation into two such rotations accounts for at
most \(80\) letters for \(O_s\) and \(O_s^{-1}\) together, an
even number. Consequently each complete mode takes an even number
of letters, at most \(60(K+1)+84\). With the final \(R\), the
product in \eqref{wq:full} is a word \(P_N\) of odd length
\[
 1\le N\le 1+C_bm^3\big(60(K+1)+84\big)\le n
\]
for sufficiently large \(n\). The last inequality uses
\(m^3 K=O(n^{3/4}\log n)\) after the order \(b\) has been fixed.

Consider an initial point of \(D[2\tau']\). At the end of each
forward \(A_j\) in a mode, the bounds for \eqref{wq:recursion}
give \(|X_j|\le C\) and \(|Y_j|\le C/d_j\). To control the inverse
blocks, let \(w\) be the rotated input of the mode and put
\(w'=L^{-1}V_{-c}Lw\). We just proved that \(w'\) also belongs to
\(\mathcal B[2\tau]\). Since \(V_{-c}Lw=Lw'\), after undoing
the last \(K-j\) factors of \(L\) we are exactly at
\(A_j\cdots A_0 w'\). Hence the same bounds hold at every block
boundary on the way back. The use of the actual output \(w'\)
is essential for this identity.

Now \(\max_j d_j^{-1}=32^{K(K+1)}\). The individual coefficients
in the decomposition of \(A_j^{\pm1}\) are bounded by a fixed
power of \(1+m+d_j^{-1}\) times a constant. Starting at either
block boundary, at most \(31\) substitutions of degree at most
two occur before the next boundary, where we have the preceding
coordinate bounds again. The rotation factors have bounded
coefficients. This proves
\begin{equation}\label{wq:tube}
 \max_{0\le i\le N}\sup_{D[2\tau']}|P_i|
 +\max_{1\le i\le N}\|\psi_i\|_{\mathrm{coeff}}
 \le \exp(C(\log n)^2)
\end{equation}
for all prefixes, including those ending inside an individual
block. Together with \eqref{wq:full} this proves \eqref{wq:accuracy}.

\subsection{Consecutive products in both directions}

By \eqref{wq:tube} and Cauchy's estimates we may choose
\(M_*=\exp(C_*(\log n)^2)\) so that
\[
 M_*\ge \max\{4,N,(\tau')^{-1}\},\qquad
 \max_{0\le i\le N}\|P_i\|_{C^2(D[\tau'])}\le M_* .
\]
Fix \(x\in D\) and write \(z_i=P_i(x)\). The two singular values
of \(DP_i(x)\) have product one, so in the Euclidean operator norm
\[
 \|(DP_i(x))^{-1}\|=\|DP_i(x)\|\le M_* .
\]
The same norm bound holds after complexification. Set
\[
 r_*=(4M_*^2)^{-1},\qquad s_*=\frac{r_*}{2M_*}.
\]
For \(w\in B_{\mathrm c}(z_i,s_*)\) the map
\[
 z\longmapsto z+(DP_i(x))^{-1}\big(w-P_i(z)\big)
\]
has derivative of norm at most \(M_*^2r_*=1/4\) on the closed
complex ball of radius \(r_*\) about \(x\), and moves its centre
by at most \(r_*/2\). Its fixed point is \(P_i^{-1}(w)\), since
the polynomial inverse is global. Therefore
\(|P_jP_i^{-1}(w)|\le M_*\) for every \(j\). On the ball of half
the radius, Cauchy's estimates give
\begin{equation}\label{wq:derivatives}
 \|D^u(P_jP_i^{-1})\|\le C_u M_* s_*^{-u}
 \le C'_u M_*^{1+3u}.
\end{equation}
This proves \eqref{wq:subword}, including \(i=0\) and \(j=0\).

\subsection{Perturbing the letters on real neighbourhoods}

We pull back each error to a common real ball about the initial
point \(x\). Put \(\rho_*=s_* /(8M_*)=1/(64M_*^4)\).
For \(z\in B_{\mathrm r}(x,\rho_*)\) we have
\(|P_i(z)-z_i|\le s_*/8\) for every \(i\). Thus on this ball we
can define
\[
 \mathcal E_i=(\widehat H_i-H_{\psi_i})\circ P_{i-1},\qquad
 T_i=P_i^{-1}\circ\widehat H_i\circ P_{i-1}.
\]
For \(\zeta\le s_*/8\) the segment \(P_i(z)+t\mathcal E_i(z)\),
\(0\le t\le1\), lies in \(B_{\mathrm r}(z_i,s_*/2)\). Hence
\begin{equation}\label{wq:pullback}
 T_i-\mathrm{id}
   =\int_0^1 DP_i^{-1}(P_i+t\mathcal E_i)\mathcal E_i\,dt .
\end{equation}
By \eqref{wq:derivatives}, the derivatives of \(P_{i-1}\) and
\(P_i\) of order \(1\le q\le6\) on the initial ball are bounded
by \(C M_*^{4q}\). The chain rule then gives
\[
 \|D^q\mathcal E_i\|\le C M_*^{4q}\zeta\qquad(0\le q\le6),
\]
since the inner derivative orders in each term sum to \(q\).
The derivatives of \(P_i+t\mathcal E_i\) of order \(1\le q\le6\)
satisfy the same bound without the factor \(\zeta\).
Differentiating \eqref{wq:pullback} through order six uses
derivatives of \(P_i^{-1}\) through order seven. By
\eqref{wq:derivatives} these are bounded by \(C M_*^{22}\).
All other factors together cost at most \(C M_*^{24}\zeta\),
since the final \(\mathcal E_i\) or one of its derivatives occurs
in every term. We obtain
\[
 \|T_i-\mathrm{id}\|_{C^6(B_{\mathrm r}(x,\rho_*))}
 \le \delta,\qquad \delta=C M_*^{46}\zeta .
\]
In particular all derivatives of order seven used here are taken
on the known polynomial maps.

Choose \(C_2\) so that the hypothesis on \(\zeta\) implies
\(\zeta\le c M_*^{-51}\) with \(c>0\) sufficiently small. Then
\(N\delta\le\rho_*/4\), and all products \(W_j=T_j\cdots T_1\)
starting on \(B_{\mathrm r}(x,\rho_*/2)\) remain in the original
ball. On this smaller ball,
\[
 \|W_j-\mathrm{id}\|_{C^6}\le C j\delta .
\]
Indeed the displacement is at most \(j\delta\) and
\(\|DW_j-I\|\le(1+\delta)^j-1\). At each higher order \(q\)
the previous derivative of order \(q\) is multiplied by
\(DT_j(W_{j-1})\) of norm at most \(1+\delta\). Every other term
contains a derivative of \(T_j\) of order at least two, bounded
by \(\delta\), applied to lower derivatives already bounded by
induction. Summing the resulting geometric bound proves the claim.

The cancellations in \(\widehat P_j=P_j\circ W_j\) are now
legitimate on this ball. Applying \eqref{wq:derivatives} with
\(i=0\) through order seven, and comparing \(P_j\circ W_j\) with
\(P_j\) in \(C^6\), gives
\[
 \|\widehat P_j-P_j\|_{C^6(B_{\mathrm r}(x,\rho_*/2))}
 \le C M_*^{22}N\delta\le C' M_*^{69}\zeta .
\]
The bound is uniform in \(x\in D\). This proves \eqref{wq:stability}
and completes the proof of Theorem~\ref{thm:word}.
\space
\section{Simultaneous quadratic homoclinic tangencies}\label{sec:q2}

We now construct the geometric input for the quantitative returns.
The starting point is one analytic map \(f\) with a prescribed
local picture for \(f^r\), where \(r\) is fixed. We first obtain
this picture near \(F_*\), then construct many homoclinic contacts
of a single saddle by perturbing \(f\) itself. The distinction
between iterations of \(f\) and of \(f^r\) will be important when
computing the response to a perturbation.

\subsection{The elliptic orbit and the first approximation}\label{q2:gt}

Assume for now that \(M\) is connected. We first explain how to
adjust the rotation angle and the first twist separately, even
when \(F_*\) is a rigid rotation.

\begin{remark}[Vanishing initial twist]\label{q2:twist}
The following preparation is optional. The genericity assertion
of Gelfreich and Turaev \cite{GT10} concerns the nearby maps.

Let \(z_i=F_*^iz_0\), \(0\le i<d\), be the distinct points of the
orbit. In an oriented area frame at \(z_0\) write
\(DF_*^d(z_0)=R_\nu\), allowing either sign of the angle.
Such a frame is obtained from the real and imaginary parts of an
eigenvector, with a choice of orientation and a common scaling.
Let \(e\) be the embedding of Section~\ref{w:diagonal}. Choose
two linear combinations \(x,y\) of the components of \(e-e(z_0)\)
whose differentials are dual to this frame. Put
\begin{equation}\label{q2:jets}
 \begin{gathered}
 P_j(z)=\prod_{i=1}^{d-1}
      \frac{|e(z)-e(z_i)|^j}{|e(z_0)-e(z_i)|^j},\qquad j=4,6,\\
 H_2=-\tfrac12(x^2+y^2)P_4,\qquad
 H_4=-\tfrac14(x^2+y^2)^2P_6 .
 \end{gathered}
\end{equation}
An empty product is one. The squared norms are real sums of
squares, extended bilinearly. Both flows fix the orbit pointwise.
For \(F_t=\phi_{H_2}^t F_*\) only the postcomposition upon return
to \(z_0\) changes the derivative. Hence \(DF_t^d(z_0)=R_{\nu+t}\).
Choose \(t\) arbitrarily small so that
\(e^{ij(\nu+t)}\ne1\) for \(1\le j\le4\).

Use Darboux coordinates \(w=u+iv\) with this linear frame.
At \(z_0\) we have
\[
 H_4=-\tfrac14|w|^4+O(|w|^5),\qquad
 \phi_{H_4}^s(w)=w+is|w|^2w+O(|w|^4).
\]
At each other orbit point \(H_4\) vanishes to order at least six,
so the flow has the identity four-jet there.
For \(F_{t,s}=\phi_{H_4}^s F_t\) only the final postcomposition
therefore contributes to the cubic jet of the return.
In the convention \(w\mapsto e^{i(\nu+t+\beta_1|w|^2)}w+O(|w|^4)\)
for the Birkhoff form one gets
\begin{equation}\label{q2:twistshift}
 DF_{t,s}^d(z_0)=R_{\nu+t},\qquad
 \beta_1(F_{t,s}^d)=\beta_1(F_t^d)+s .
\end{equation}
Indeed, after factoring out the rotation, the first nonlinear
homogeneous term of a symplectic germ is divergence free, hence
Hamiltonian. At degrees two and three the corresponding generating
polynomials have degrees three and four. Conjugation by their
Hamiltonian flows changes these polynomials by a rotation
difference. On a mode \(w^j\bar w^k\) the divisor is
\(e^{i(j-k)(\nu+t)}-1\), up to a unit factor. Removing degree two
first and then the nonradial part of degree three leaves only the
quartic radial Hamiltonian. The added cubic vector is unchanged
to this order by the same tangent-to-identity change of coordinates
and is rotation equivariant. This proves \eqref{q2:twistshift}.
For an angle coefficient multiplying the action \(|w|^2/2\) the
increment would be \(2s\).

It suffices to avoid one value of \(s\). The maps and inverses of
these small flows are arbitrarily close to the identity on fixed
inner complex domains. The higher resonant coefficient \(A(0)\)
in \cite[p.~161]{GT10} is handled by the perturbations in the
proof of that theorem. The radial adjustment here concerns just
the first twist.
\end{remark}

By \cite[Theorem~1 and the analytic topology on pp.~159--160]{GT10},
given an analytic symplectomorphism with an elliptic periodic point,
one can choose arbitrarily close analytic symplectomorphisms
having a renormalised iterate arbitrarily close to a prescribed
analytic symplectic embedding of the unit disc into the plane.
We apply this result to \(F_*\) or to \(F_{t,s}\) above. Take the
real compact set to be \(M\) and use the uniform topology on the
closure of a complex neighbourhood with an extra margin of
analyticity. The renormalisation uses an embedding \(\psi\) of a
neighbourhood of the disc, with constant ratio of areas, and reads
\(\psi^{-1} f^r\psi\) for some integer \(r\ge1\). We need only one
target and a fixed real \(C^4\) accuracy on compact subsets of
the open disc.

\subsection{The three branches}\label{q2:model}
Put \(a=0.49999\), \(d_0=0\), \(d_1=1-a\), and \(g_*=1-2a\).
On the two strips \([d_i,d_i+a]\times[0,1]\) of the unit square
and the central strip \(|x-1/2|\le\gamma,\ 0\le y\le1\), prescribe
\begin{equation}\label{q2:branches}
 L_i(x,y)=((x-d_i)/a,d_i+ay),\quad i=0,1,\qquad
 L_*(x,y)=(y+(x-1/2)^2,1-x).
\end{equation}
Choose \(0<\gamma<g_*/100\), then \(0<\eta<\gamma/100\).
Enlarge the outer strips by \(2\eta\) on each side and use
\(|x-1/2|\le2\gamma,\ -2\eta\le y\le1+2\eta\) at the centre.
The three rectangles are disjoint and their images lie in
disjoint horizontal strips. All three maps preserve area and
orientation.

A finite composition of compactly supported smooth Hamiltonian
flows realises the prescriptions on the enlarged rectangles.
Move the two outer strips horizontally outwards to distant disjoint
boxes. Rotate the central one clockwise about \((1/2,1/2)\) by a
quarter turn and apply the shear
\((X,Y)\mapsto(X+(Y-1/2)^2,Y)\).
In the distant boxes apply the diagonal stretches
\(\operatorname{diag}(1/a,a)\) about the centres of the rectangles.
Bring the lower image in from below and the upper one from above.
For each, a vertical translation far beyond the other rectangles,
then a horizontal translation to the desired abscissa and a final
vertical translation suffice. The disjoint horizontal image strips
give clearance on the last legs. These translations, stretches,
rotation and shear have polynomial Hamiltonians. At each step cut
off the Hamiltonian outside a neighbourhood of the moving rectangle
disjoint from all parked rectangles, keeping it unchanged on the
whole swept set.

Periodise the finitely many Hamiltonians in a still larger box,
approximate them separately in \(C^5\) by Fourier sums and compose
the resulting time-one maps in the same order. The finite-time
variational equations give any desired \(C^4\) accuracy on the
rectangles. Each polynomial in Fourier modes gives a bounded
periodic real field with analytic flow on a neighbourhood of
any real compact set. The resulting plane map is an analytic
symplectic diffeomorphism. A single similarity \(S\) places the
rectangles and their images, with margins, inside the unit disc.
Conjugating the plane map by \(S\) gives the target for
Section~\ref{q2:gt}. The analytic approximation there gives the
required \(C^4\) accuracy by Cauchy estimates on the interior.
Taking \(\chi=\psi S\), we obtain
\[
 g=\chi^{-1} f^r\chi,\qquad
 \chi^*\Omega=J_\chi\,dx\wedge dy,\qquad J_\chi\ne0 .
\]
The source rectangles and their images use one connected chart,
so the constant area ratio gives a constant signed Jacobian.
The map \(g\) has determinant one. Let \(\epsilon\) bound its
\(C^4\) error from \eqref{q2:branches} on these rectangles.
We take \(\epsilon\) sufficiently small after \(a,\gamma,\eta\)
have been fixed. This completes the single use of universality.

\subsection{The quantitative assertion}\label{q2:setup}
Fix any such \(f,r,\chi\). In this section and the next two,
\[
 E_b=\exp(C n^b)
\]
in an upper bound, and \(E_b^{-1}=\exp(-C n^b)\) in a lower
bound. The positive constant may increase at each occurrence.
It may depend on the fixed background, charts and finite derivative
orders. It is uniform in the indices and in \(1\le N\le n\).
Fixed powers of \(E_b\) can be absorbed into \(E_b\), whereas
\(E_b^n\) costs \(E_{b+1}\). On sequences and parameter boxes use
the maximum norm with its induced operator norm. All estimates on
long iterates are real. Uniform analytic estimates refer to
the physical single-step map and its inverse.

\begin{proposition}\label{prop:q2}
For every sufficiently large \(n\) and \(1\le N\le n\), there is
a \(2N\)-parameter real analytic family of analytic
symplectomorphisms \(f_\beta\) with the following properties.
The map \(f_\beta^r\) has a continued fixed saddle with stable
multiplier \(\lambda(\beta)\) in a fixed compact subinterval of
\((0,1)\). In one area chart at this saddle there are \(2N\)
excursions \(T_i=(U_i,V_i)\), each a restriction of
\(f_\beta^{r\nu_i}\) with the same \(\nu_i\le Cn^{40}\).
There are points \(y_i=y_i(\beta)\), \(x_i=U_i(0,y_i)\) such that
\begin{equation}\label{q2:heights}
 \begin{gathered}
 V_i(0,y_i)=\beta_i,\qquad (V_i)_y(0,y_i)=0,\\
 b_i=(U_i)_y(0,y_i),\qquad d_i=\tfrac12(V_i)_{yy}(0,y_i),
 \qquad |b_i|,|d_i|\ge E_{40}^{-1}.
 \end{gathered}
\end{equation}
At \(\beta=0\) these give distinct quadratic homoclinic orbits of
the same saddle. Each of the two lists \((x_i)\), \((y_i)\) has
separation at least \(E_{40}^{-1}\) within the list and from zero.

The endpoints lie in a fixed inner saddle box. The parameter box
about zero and the real domains of the excursions and their inverses
at the respective endpoints have radii at least \(E_{40}^{-1}\).
Their derivatives, those of the charts and the parameter changes in
both directions, including mixed derivatives, have bounds \(E_{40}\)
through order thirty. Any prescribed fixed finite order can be used.
On this box the single-step maps and their inverses have uniform
distance at most \(e^{-cn^{40}}\) from \(f^{\pm1}\) on fixed
inner complex neighbourhoods.
\end{proposition}

We prove the proposition in the following subsections. First we
locate separated tangencies between leaves of the horseshoe. We
then replace both tails by the fixed saddle code and correct all
the resulting small gaps by a single analytic perturbation. Finally
we transport the critical heights to the saddle chart.

\subsection{Coded leaves and variations along long words}\label{q2:leaves}
Use \(I_0=[-\eta,1+\eta]\) in both coordinates. A past code on
the two outer strips gives a horizontal unstable graph \(y=h(x)\),
and a future code gives a vertical stable graph \(x=k(y)\).
For the former, the graph transform \(\mathcal T_i h\) at abscissa
\(X\) is \(g_2(x,h(x))\), where \(g_1(x,h(x))=X\) is solved
in strip \(i\). Slopes and second derivatives of the limiting
graphs are \(O(\epsilon)\). Indeed their linear contraction factors
in the affine case are \(a^2,a^3\), and a ball of radius
\(C\epsilon\) for these two bounds is preserved for \(C\) large.
For vertical graphs apply the same argument to the inverse with
the coordinates interchanged.

We give a simultaneous construction to control the dependence on
the length of a common code. Solve \(g_1(x_j,y_j)=x_{j+1}\) on
strip \(i_j\) and then set \(y_{j+1}=g_2(x_j,y_j)\), writing
\[
 (x_j,y_{j+1})=\mathcal B_{i_j}(x_{j+1},y_j).
\]
The affine right side is \((d_i+a x_{j+1},d_i+a y_j)\).
Its image of \(I_0^2\) has margin at least \((1-a)\eta\)
and the enlarged strips suffice for the inversion. The perturbed
map still takes values in the interior and each absolute row sum
of its derivative is less than \(0.51\). With \(x_0\) fixed, use
all \(j<0\) to update \((x_j)_{j<0},(y_j)_{j\le0}\) in the
supremum norm. Every unknown is updated once. This contraction
gives the past graph. For \(y_0\) fixed use \(j\ge0\) to obtain
the future graph. On the full sequence space the same equations
give a unique orbit for every two-sided code. The current points
form an invariant compact set \(K\) for \(g\). Compactness follows
from the common-code estimate below. The horizontal cone of slopes
at most one in absolute value is strictly invariant and expanded
on the two outer strips, as is the vertical cone under the inverse.
These inequalities follow first for the affine maps and persist
under the fixed perturbation. They give hyperbolicity of \(K\).

Each row uses two inputs with uniform margins. Hence the sequence
operator is differentiable to any fixed order available for the
map. At every order the highest variation is multiplied by the
same linear operator of norm at most \(0.51\). This gives uniform
bounds for the derivatives of the fixed point and the iterates
from a common constant initial sequence. If \(e_j(t)\) is the
supremum error of the \(j\)-th derivatives after \(t\) iterations,
then, using one extra derivative for the variations of coefficients,
\[
 e_0(t)\le C(0.51)^t,\qquad
 e_j(t+1)\le0.51e_j(t)+C_j\sum_{l<j}e_l(t).
\]
Induction bounds \(e_j(t)\) by \(C_j(1+t)^j(0.51)^{t-j}\).
When two codes agree in the nearest \(b\) places, the current
endpoints computed after \(b-O(1)\) iterations use only these
common places. Comparing with the two fixed points gives an
\(O_j(\rho^b)\) difference at the endpoints, for fixed
\(0.51<\rho<1\). This also holds for endpoint derivatives and
variations in the same map directions, with the product of the
direction norms included. The entire half-orbits need not be
close in the supremum norm. For different maps the fixed point
equations and their successive variations instead give a bound by
a constant times the difference of the maps in the required norm.
In particular the linear response in \(C^j\) to a \(C^{j+2}\)
single-step direction is bounded independently of the codes,
since \(r\) is fixed. Higher derivative bounds here may depend
on the analytic background. Only \(C^4\) closeness to the model
was used to impose the geometry.

\subsection{Distortion of the two Cantor sets}\label{q2:distortion}
Label the horizontal graphs by \(h(1/2)\), the vertical ones by
\(k(1/2)\). In either family the convex hulls of labels with a
fixed initial word form a binary tree of intervals. We claim that
the ratios of either child length to the parent length lie in
\([0.48,0.52]\), with middle gap at most \(10^{-4}\) of the
parent length, at every depth.

In the horizontal family two leaves with different first symbols
are separated by at least \(g_*/2\) throughout \(I_0\). Indeed their
affine values lie in \([0,a]\) and \([1-a,1]\) and the perturbation
bound is uniform in the code. For their positive difference
\(\Delta h\) this gives
\(\|\partial_x\log\Delta h\|_\infty\le C\epsilon/g_*\).
Interpolate linearly between them, and apply common graph transforms
to this family \(h_t\). At each application differentiation at
fixed \(X\), using \(\det Dg=1\), gives
\begin{equation}\label{q2:graph}
 \partial_t(\mathcal T_i h_t)(X)
 =\frac{\partial_t h_t(x)}
        {g_{1x}(x,h_t(x))+g_{1y}(x,h_t(x))h_t'(x)} .
\end{equation}
The denominator is positive. Its logarithmic derivative in \(X\)
is \(O(\epsilon)\), using the invariant slope and curvature bounds,
and \(|dx/dX|\le0.51\). Integrating in \(t\) gives a positive
weighted average for the logarithmic derivative of the difference.
Thus a bound \(D\) on the latter changes to at most
\(0.51D+C\epsilon\). Removing the longest common prefix and applying
it back proves the ordering and the bound \(C\epsilon/g_*\) for
any two different leaves.

For completeness we compare contraction ratios for two arbitrary
pairs of tails under the same prefix of length \(m'\). Write
\(h_{j,t}\) for an initial interpolation after \(j\) transforms
and denote the denominator in \eqref{q2:graph} by \(D_{j,t}\).
Following the inverse abscissae \(x_j(t)\) back from
\(x_{m'}=1/2\), the ratio for either pair is
\begin{equation}\label{q2:ratio}
 \frac{\Delta h_{m'}(1/2)}{\Delta h_0(1/2)}
  =\int_0^1\frac{\Delta h_0(x_0(t))}{\Delta h_0(1/2)}
       \prod_{j=0}^{m'-1} D_{j,t}(x_j(t))^{-1}\,dt .
\end{equation}
We have kept the initial interpolation throughout. Comparing
the two evolving families at the same \(t\), the heights and
slopes differ by \(O(0.6^j)\). For heights use \eqref{q2:graph}.
For slopes the derivative of
\((g_{2x}+g_{2y}h')/(g_{1x}+g_{1y}h')\) with respect to the slope
has modulus at most \(0.27\), and the change of base point is
controlled by the second derivative bound. The differences of
abscissae obey
\[
 |\Delta x_j|\le0.51|\Delta x_{j+1}|+C\epsilon\,0.6^j,\qquad
 \Delta x_{m'}=0,
\]
so \(|\Delta x_j|\le C\epsilon\,0.6^j\). Since \(g_1\) differs
from an affine function by \(O_{C^2}(\epsilon)\), the two
logarithmic denominators at stage \(j\) differ by at most
\(C\epsilon\,0.6^j\). The first factor in the integrand has log
bounded by \(C\epsilon/g_*\). The two ratios in \eqref{q2:ratio}
therefore differ by a factor in \(\exp(\pm C\epsilon/g_*)\),
uniformly in \(m'\). Apply this to the endpoints of the whole
initial interval, its children and its gap. The first-generation
ratios tend to \(a,a,g_*\) as \(\epsilon\to0\), proving the claim
with strict margins. The argument for the future labels uses
the inverse map as before.

\subsection{Many separated contacts}\label{q2:contacts}
Let \(C^u,C^s\) denote these two Cantor sets. The endpoints of
their convex hulls are \(0+O(\epsilon),1+O(\epsilon)\). In each
gap interpolate the two endpoint graphs linearly in the label.
For the stable graphs extend the labels an additional \(\eta/4\)
at each end by translating the extreme graphs. Choose \(\epsilon\)
small enough to stay in the buffered coordinates. For two true
graphs the ratio of the distance at any common argument to the
label difference belongs to \(\exp(\pm C\epsilon/g_*)\) by
Section~\ref{q2:distortion}. The same bounds hold for the
interpolated graphs. For labels in different gaps split the
difference at the intervening true endpoints, and add the bounds
on the three pieces. This argument uses no transverse
differentiability of the families.

Write the graphs as \(h_u,k_v\). On the output interval
\(|y-1/2|\le\gamma/2\) solve \(g_2(x,h_u(x))=y\) and denote
the output abscissa by \(J_u(y)\). Uniformly in \(u\),
\[
 J_u(y)=u+(y-1/2)^2+O_{C^2}(\epsilon).
\]
For a linear interpolation of two input graphs the horizontal
variation at fixed output \(y\) is
\(-\partial_t h_t/(g_{2x}+g_{2y}h'_t)\). This uses the determinant
one identity again, with the denominator now near \(-1\).
Consequently the difference quotients of \(J_u\) in \(u\) and
\(k_v\) in \(v\) are uniformly close to one. Set
\[
 A(u,v)=\min_{|y-1/2|\le\gamma/2}\bigl(J_u(y)-k_v(y)\bigr).
\]
The second derivative in \(y\) is at least one and the endpoint
derivatives have opposite signs, so the minimum occurs at a unique
interior point \(1/2+O(\epsilon)\). Pointwise upper and lower
bounds on differences survive minimisation. Thus \(A(u,v)\)
has difference quotients close to \(1,-1\), respectively, and is
\(u-v+O(\epsilon)\). The extended endpoints for \(v\) bracket
zero. The equation \(A(u,v)=0\) defines an increasing
bi-Lipschitz function \(v=B(u)\) close to the identity, with
both Lipschitz bounds as close to one as desired.

A common point of \(B(C^u)\) and \(C^s\) gives a quadratic contact
of true leaves. The strict margins above give the same child and
gap estimates for both of these sets. The minimising ordinate
varies continuously along the graph of \(B\), in fact with modulus
\(C|u-u'|^{1/2}\) by uniform convexity and the sup norm difference
of the two functions being minimised.

We give the count, since a single intersection would not suffice.
Suppose two parent intervals have in their intersection a closed
interval \(W\) of length \(L\) at least one tenth of the larger
parent length. This holds at the root. In each tree subdivide
until each descendant first has length at most \(h=L/32\).
The terminal lengths lie in \([0.48h,h]\), and ten generations
suffice since \(10(0.52)^9<1/32\). The two trees together remove
at most \(2\cdot10\cdot10^{-4}\cdot10L=0.02L\) in gaps.
In each of the left and right thirds of \(W\) the common remainder
therefore has length greater than \(0.31L\). At most
\(L/(3\cdot0.48h)+2\) terminal intervals per tree meet each third.
The number of overlap pieces is bounded by the sum of the two
counts, less than fifty. Each third thus contains a common
subinterval of length \(h/10=L/320\) satisfying the same parent
condition. The two new intervals are separated by at least \(L/3\).
Iteration gives a binary tree of intersections. Taking a limiting
point in each of the subtrees at depth \(\lceil\log_2(2n)\rceil\)
gives at least \(2n\) labels separated by \(c n^{-9}\), since
\(\log_2 320<9\). The separation of vertical leaves at the same
ordinate and their small slopes give the same bound for the
contact points, also after applying \(\chi\) on this compact set.

\subsection{A region visited once in physical time}\label{q2:visit}
Let \(\mathcal K=\bigcup_{l=0}^{r-1}f^l\chi(K)\) and take the fold
output as physical time zero. At sampled time \(s\ge0\) after
the fold output, or \(s\) samples before its input, the appropriate
half-orbit is within \(C\rho^s\) of \(\chi(K)\). To see this,
complete the code on the other side arbitrarily and use the
common-code estimate. Between samples use the fixed Lipschitz
bounds of \(f^l\), \(0\le l<r\). This gives uniform exponential
approach to \(\mathcal K\) on both tails, separately.

The common nonzero tangent at a contact contracts exponentially
under both positive and negative iterates of \(f^r\). For the
backward direction one first applies the bounded inverse fold.
Every \(f^l\chi(K)\) is hyperbolic for \(f^r\). A nonzero vector
at a point of such a set cannot contract both ways. Thus the
contact lies outside \(\mathcal K\), and it is nonperiodic since
its tails approach this closed set.

Choose a limit contact \(w_*\) and let \(d_*=\operatorname{dist}
(w_*,\mathcal K)>0\). Fix \(T_0\) so that all tails at physical
times \(|l|>T_0\) are within \(d_*/4\) of \(\mathcal K\).
For \(0<|l|\le T_0\), \(f^l w_*\ne w_*\). By continuity take
a small open set \(W_{\rm ph}\) about \(w_*\) of radius less than
\(d_*/4\) and a smaller inner set whose images at these finitely
many times stay a positive distance from \(\overline{W_{\rm ph}}\).
The continuity of the minimisers allows us to keep a fixed subtree
all of whose contacts are in the inner set. The preceding count
in this subtree still yields separation \(c n^{-9}\), with a new
constant. In particular the exclusion holds also at the \(r-1\)
intermediate times of each sample.

\subsection{Truncating the codes and correcting the gaps}\label{q2:gaps}
Choose \(2N\) of these contacts. Keep the nearest
\(b=\lceil n^{40}\rceil\) hyperbolic symbols on each side of the
fold and continue with zeros. By Section~\ref{q2:leaves} the
changes in the graphs through three derivatives, and in the
minimising point and value, are \(O(e^{-cb})\). Write \(J_i,k_i\)
for the new output graphs, \(Y_i\) for the minimiser of their
difference and \(X_i=J_i(Y_i)\). We must distinguish the two points
\[
 w_i^-(Y)=\chi(J_i(Y),Y),\qquad
 w_i^+(Y)=\chi(k_i(Y),Y).
\]
At \(Y_i\) they are \(O(e^{-cb})\) apart. The first one follows
the prescribed past after one inverse fold. The second follows
the prescribed future. Their respective tails approach the same
all-zero saddle. The separate tail estimates of
Section~\ref{q2:visit} handle all sufficiently distant times,
and finite-time continuity handles the remaining ones. For some
fixed \(c_0>0\), on \(|Y-Y_i|\le c_0 n^{-10}\) we have, with a
uniform positive margin,
\begin{equation}\label{q2:avoid}
 f^l w_i^-(Y)\notin\overline{W_{\rm ph}}\quad(l<0),\qquad
 f^l w_i^+(Y)\notin\overline{W_{\rm ph}}\quad(l>0).
\end{equation}
This uses no long-time propagation of the error between the two
points. The points \(w_i^-(Y_i)\) remain separated by \(c'n^{-9}\).

For a nearby single-step map \(F\), use \(F^r\) and the same
two codes to define \(D_i(F)\) as the minimum horizontal gap at
the fold, with output ordinate as variable. In this section
\(D_i\) refers to these gaps. The implicit function theorem at
a strictly convex minimum and the uniform variation bounds in
Section~\ref{q2:leaves} give
\begin{equation}\label{q2:response}
 |D_i(f)|\le Ce^{-cb},\qquad
 |D_i'(f)[V]|\le C\|V\|_{C^4}.
\end{equation}
The constants are independent of \(b\). Higher variations of
fixed order have analogous bounds using sufficiently many
derivatives of the single-step family.

\subsubsection{Exact translations for a smooth family}
Put \(\delta_n=n^{-10}\). In the \(\chi\) chart multiply
\(J_\chi(y-Y_j)\) by a smooth cutoff in the ball of radius
\(\delta_n\) about \((X_j,Y_j)\), equal to one on the concentric
half-ball. Extend by zero to get \(K_j\). The supports are
disjoint and contained in \(W_{\rm ph}\). Consider
\[
 F^\sharp_{\mathsf t}=\phi_{\sum_j t_j K_j}^{\,1} f,
 \qquad \|\mathsf t\|_\infty\le e^{-n^{35}} .
\]
Fixed-order real derivatives of the generators cost at most
fixed powers of \(n\). The maps therefore retain the strict
geometric inequalities. Reduce \(c_0\) so that \(w_i^-(Y)\)
in \eqref{q2:avoid} has chart coordinates in the inner quarter-ball.
The flow at that point stays in the half-ball and translates its
coordinates by \((t_i,0)\), including when \(J_\chi<0\).

The input to the fold occurs at time \(-r\). All postcompositions
in the past ending at this input act at times \(l\le-r\), hence
leave the corresponding sequence unchanged by \eqref{q2:avoid}.
That sequence solves the same coded problem for the same boundary
abscissa, so uniqueness of the contraction gives the same input
point. The other intermediate postcompositions at times
\(-r+1,\ldots,-1\) also act trivially. Only that at zero moves
the output. For \(w_i^+(Y)\) the first future postcomposition
is at time one. Even when the initial point is in a support,
the whole future sequence still solves the same coded problem
for the prescribed boundary ordinate. Uniqueness of the inverse
at the fold gives, throughout the indicated interval,
\[
 J_i^\sharp(Y)=J_i(Y)+t_i,\qquad k_i^\sharp(Y)=k_i(Y).
\]
The critical ordinate is unchanged and strict convexity on
the full fold interval makes it the unique minimum. Thus
\begin{equation}\label{q2:smooth}
 D_i(F^\sharp_{\mathsf t})=D_i(f)+t_i,\qquad
 \left.\frac d{dt}D_i(\phi_{K_j}^t f)\right|_{t=0}
 ={\bf1}_{\{i=j\}} .
\end{equation}

\subsubsection{A single analytic parameter family}
Extend the \(K_j\) by a smooth tubular projection in the ambient
space of \(e\), cut off in a fixed large box and periodise.
The \(l\)-th norm is bounded by \(C_l n^{10l}\).
Truncate the ambient Fourier series at \(|k|_1\le n^{30}\)
and restrict to \(M\), obtaining \(\widehat K_j\). In ambient
dimension \(D\), for every prescribed finite \(u\) and sufficiently
large \(l\),
\begin{equation}\label{q2:tail}
 \|\widehat K_j-K_j\|_{C^u}
 \le C_l n^{10l+30(D+u-l)}\le n^{-12}.
\end{equation}
Indeed integrate \(l\) times in a largest frequency component
and sum over shells, choosing \(20l>30(D+u)+12\). Take \(u\)
large enough for all the subsequent derivatives. Each analytic
field and its derivatives of any fixed order have bound \(E_{30}\)
on a fixed complex neighbourhood. The global embedding and
symplectic form determine this neighbourhood before the local
chart \(\chi\) is chosen.

Set
\begin{equation}\label{q2:analytic}
 F_{\mathsf t}=\phi_{\sum_j t_j\widehat K_j}^{\,1}f,\qquad
 \mathbf D(\mathsf t)=(D_i(F_{\mathsf t}))_{1\le i\le2N}.
\end{equation}
The field is bounded by \(2N E_{30}\|\mathsf t\|_\infty\).
On a complex parameter box of radius \(\exp(-C_0 n^{30})\)
with \(C_0\) large, the flows of times \(1,-1\) exist on fixed
inner domains, with uniform single-step bounds. On the much smaller
real box of radius \(e^{-n^{35}}\) the forward and inverse distances
to \(f^{\pm1}\) are at most \(CnE_{30}\|\mathsf t\|_\infty\).
Cauchy estimates from the larger parameter box cost \(E_{30}\)
for any fixed number of derivatives, including mixed state
derivatives on smaller fixed domains. The local composition of
\(r\) steps may use its own complex margins.

By \eqref{q2:response}--\eqref{q2:tail}, using five derivatives
of the generator for four of the map direction, the entries of
\(\mathbf D'(0)-{\rm Id}\) are \(O(n^{-12})\). The second
variations of the coded graphs and of the minima give
\(\|\mathbf D''\|\le E_{30}\), which absorbs the sums over
\(O(n^2)\) entries. Consequently
\[
 \sup_{\|\mathsf t\|_\infty\le e^{-n^{35}}}
 \|\mathbf D'(\mathsf t)-{\rm Id}\|_\infty
 \le C n^{-11}+ E_{30}e^{-n^{35}}<1/3 .
\]
Since \(\|\mathbf D(0)\|_\infty\le Ce^{-cn^{40}}\), the map
\(\mathsf t\mapsto\mathsf t-\mathbf D(\mathsf t)\) contracts
the closed real box into itself. Its fixed point satisfies
\begin{equation}\label{q2:centre}
 \mathbf D(\mathsf t^0)=0,\qquad
 \|\mathsf t^0\|_\infty\le 2C e^{-cn^{40}} .
\end{equation}
The two halves of each orbit now join at a quadratic tangency.
Separation persists by the uniform dependence on the map. The
exclusion of all other visits to \(W_{\rm ph}\) persists by
the same tail and finite-time arguments, applied to the continued
hyperbolic set. Thus no two of these contacts belong to the same
physical orbit.

\subsection{The local saddle map and long passages}\label{q2:passage}
The all-zero fixed point of \(F_{\mathsf t}^r\) has multipliers
\(\lambda,\lambda^{-1}\) with \(\lambda\) close to \(a\).
We need area coordinates linearising the two restrictions to the
axes. In a local Darboux chart, after translation and linear
normalisation, write the map as \(Dz+R(z)\),
\(D=\operatorname{diag}(\lambda,\lambda^{-1})\), \(R=O(|z|^2)\).
A stable parametrisation \(p(t)=e_1t+u(t)\), \(u=O(t^2)\), solves
\[
 u(\lambda t)-Du(t)=R(e_1t+u(t)).
\]
On powers of degree \(l\ge2\) the left hand operator has uniformly
invertible blocks \(\lambda^l{\rm Id}-D\). In the norm given by
the sum of absolute coefficients weighted by the radius to their
degrees, the right hand side on a ball of size \(O(\text{radius}^2)\)
has Lipschitz constant \(O(\text{radius})\). Taking the ball
constant large and then the radius small gives a contraction
after applying the inverse blocks. The inverse map gives the
unstable parametrisation \(q(t)\) in the same way. These arguments
hold also on a smaller complex parameter box. Indeed, continuing
the fixed point and normalised eigenvectors there, we have
\(0<c\le|\lambda|\le q_*<1\). The two divisors have lower bounds
\(|\lambda|(1-q_*)\) and \(|\lambda|^{-1}(1-q_*^3)\).
The analytic limits therefore have a fixed state radius, uniform
state bounds and parameter derivative bounds \(E_{30}\).

The chart \(p(x)+q(y)\) has area density \(j\), \(j(0,0)=1\).
Put
\[
 U(x,y)=\int_0^x(j(v,y)-j(v,0))\,dv,\qquad
 V(x,y)=y(j(x,0)-1).
\]
Both vanish on both axes and \(\partial_xU+\partial_yV=j-1\).
Precompose the chart with the time-one flow of
\(-(U,V)/(1+t(j-1))\), \(0\le t\le1\). It fixes the two axes
pointwise and changes the density to one, by differentiation
of the pullback as in Section~\ref{i:model}. The determinant
condition makes the derivative of the first component in \(x\)
equal to \(\lambda\) along \(x=0\), and that of the second in
\(y\) equal to \(\lambda^{-1}\) along \(y=0\).
Using the exactly linear restrictions to both axes and factoring
the remaining zeros gives
\begin{equation}\label{q2:saddle}
 (x,y)\longmapsto
 (\lambda x+x^2y A(x,y),\ \lambda^{-1}y+xy^2 B(x,y)).
\end{equation}
Here \(A,B\) are local analytic functions.

For \(k\) successive iterates specify \(x_0=x,\ y_k=Y\) in a
smaller fixed box. Set \(\ell=\lambda^k\) and write
\(x_l=\lambda^l\xi_l,\ y_l=\lambda^{k-l}\zeta_l\). Then
\[
 \begin{aligned}
 \xi_{l+1}-\xi_l&=\ell\lambda^{-1}\xi_l^2\zeta_l A(x_l,y_l),\\
 \zeta_{l+1}-\zeta_l&=\ell\lambda\xi_l\zeta_l^2 B(x_l,y_l).
 \end{aligned}
\]
Sum the first equation from the left and the second with a minus
sign from the right, with \(\xi_0=x,\ \zeta_k=Y\). On a fixed
sequence box the nonlinear part and its derivative have norm at
most \(Ck\ell\), so this is a self-map and a contraction for large
\(k\). The solution differs from the constant sequences by
\(O(k\ell)\). At the two ends it gives
\begin{equation}\label{q2:cross}
 x_k=K_k(x,Y)=\ell x+O(k\ell^2),\qquad
 y_0=L_k(x,Y)=\ell Y+O(k\ell^2).
\end{equation}
These estimates hold with the same order for any fixed number of
endpoint derivatives. The inverse of identity minus the sequence
derivative has norm at most two, and the differentiated difference
from the constant sequences still contains the explicit \(\ell\)
from the sum. More generally, if coordinates and parameter
derivatives have bounds \(E_b\), the mixed derivatives of either
remainder are bounded by \(k^C E_b\ell^2\).
Indeed \(|\partial^\alpha\lambda^l|\le
 C_\alpha(1+k)^{|\alpha|} E_b\lambda^l\) for \(0\le l\le k\).
Successive differentiation of the contraction and multiplication
by the endpoint factor \(\ell\) thus retain both powers of \(\ell\).

\subsection{Critical heights in the saddle chart}\label{q2:transport}
We record the elementary inverse estimate used here and in the
next two sections. The norms may be maximum norms on spaces of
growing dimension.

\begin{lemma}\label{q2:inverse}
Let \(P\) be a \(C^2\) map between spaces of the same finite
dimension, on a neighbourhood of a closed ball about \(x_0\).
Assume \(\|DP(x_0)^{-1}\|,\sup\|D^2P\|\le M_0\), \(M_0\ge2\).
For any radius \(R\) in this ball with \(R\le1/(4M_0^2)\),
the image of the radius \(R\) ball contains the closed ball of
radius \(R/(2M_0)\) about \(P(x_0)\), with a unique preimage in
the former ball for each such value. The inverse derivative has
norm at most \(2\|DP(x_0)^{-1}\|\). Each higher fixed derivative
of the inverse, when defined, is bounded by a polynomial in
\(M_0\) and the corresponding derivative bounds of \(P\) through
that order, with dimension-independent coefficients.
\end{lemma}
\begin{proof}
For a proposed value \(y\) iterate
\(x\mapsto x-DP(x_0)^{-1}(P(x)-y)\).
This moves the centre by at most \(R/2\) and has derivative of
norm at most \(1/4\). The inverse bounds follow from the Neumann
series and successive differentiation of the inverse identity.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:q2}]
Take \(b_0\) additional zero symbols at each end. Once the
all-zero tail has run for \(b_0\) steps, the corresponding half-orbit
remains in a fixed inner saddle box, by the common-code estimate
with \(b_0\) sufficiently large independently of \(n\).
In \eqref{q2:saddle} shrink the box so that the modulus of the
second coordinate increases by a fixed factor greater than one
when nonzero, with the analogous property for the first coordinate
under the inverse. Thus the future endpoint lies on the stable
axis and the past endpoint on the unstable axis. Put
\[
 m_-=b+b_0+1,\qquad m_+=b+b_0,\qquad \nu_i=m_-+m_+ .
\]
The first part includes the fold and the second begins at its
output. These are counts of samples. Take \(T_i\) to be the
restriction of this iterate between the two saddle boxes.

The real state derivatives of the single-step maps and their
inverses are uniformly bounded to each fixed order. Induction in
the chain rule bounds the state derivatives of the iterates by
\(\exp(C_j r\nu_i)\) at order \(j\). In a mixed derivative with
\(s\) parameter differentiations there are at most \(s\) factors
with positive parameter order. Equivalently one may differentiate
the finite-time recurrence first in the state, then in the
parameters, using the first derivative as the linear coefficient
at each highest order. The extra cost is bounded by
\(C_s(r\nu_i)^{C_s} E_{30}^{C_s}\). This gives \(E_{40}\)
bounds for both directions, including the charts. Fixed margins
along the buffered rectangles and at the endpoints therefore
leave simultaneous real domains and parameter radii at least
\(E_{40}^{-1}\) about the solution, inside the box of radius
\(e^{-n^{35}}\).

At \(\mathsf t^0\) the contacts stay a fixed distance from the
saddle and are mutually separated by \(c'n^{-9}\).
Push all initial points forward by the same \(m_-\) samples,
or all final points back by \(m_+\). The Lipschitz bounds just
proved give separation at least \(E_{40}^{-1}\) within each list
of axis coordinates and from zero.

Write the two continued output graphs for one contact as
\(x=J(y)\), \(x=k(y)\). Denote the last \(m_+\) samples from
the fold to the saddle chart by \(A=(A_1,A_2)\).
In a neighbourhood of the contact,
\(A_2(k(y),y)=0\) for all nearby parameters, since the continued
future graph enters the local stable axis after these steps.
Similarly the first \(m_-\) samples send \((0,v)\) to
\((J(Y(\mathsf t,v)),Y(\mathsf t,v))\). In fact the finite
itinerary remains in the buffered strips on a sufficiently small
box of radius \(E_{40}^{-1}\). The backward itinerary of the
initial axis has only zeros, so uniqueness of the coded solution
gives the asserted past graph. These identities hold on whole
neighbourhoods under parameter variation.

Suppress parameter dependence in the notation for a moment.
Writing \(H=J-k\), we have
\begin{equation}\label{q2:transfer}
 \begin{aligned}
 V_i(0,v;\mathsf t)&=c_{\mathsf t}(Y(\mathsf t,v))
                         H_{\mathsf t}(Y(\mathsf t,v)),\\
 c_{\mathsf t}(y)&=\int_0^1\partial_x A_2(k(y)+tH(y),y)\,dt .
 \end{aligned}
\end{equation}
At contact the second row of \(DA\) is \(c_i(1,-k')\), where
\(c_i=c_{\mathsf t^0}(Y)\). Its norm is at least
\(\|(DA)^{-1}\|^{-1}\), so \(|c_i|\ge E_{40}^{-1}\).
The derivative of the first part along the input axis is
\(Y_v(J',1)\), giving \(|Y_v|\ge E_{40}^{-1}\) by the same
argument. At \(\mathsf t^0\) we have \(H=H_Y=0,\ H_{YY}\ge1\).
Equation~\eqref{q2:transfer} yields
\[
 (V_i)_y=0,\qquad (V_i)_{yy}=c_i H_{YY}Y_v^2 .
\]
Thus \(|(V_i)_{yy}|\ge E_{40}^{-1}\), and the inverse bound
for \(DT_i\) gives \(|(U_i)_y|\ge E_{40}^{-1}\).

Solve \((V_i)_y(0,y_i(\mathsf t);\mathsf t)=0\) by applying
Lemma~\ref{q2:inverse} to the map keeping \(\mathsf t\) and
appending the list of derivatives in the individual axis
variables. Its derivative is block triangular with invertible
diagonal block in the axis variables. Define
\(\mathcal H_i(\mathsf t)=V_i(0,y_i(\mathsf t);\mathsf t)\).
At \(\mathsf t^0\) both the variation of this critical position
and the variation of the minimiser of the fold gap drop out
of the height derivative. By \eqref{q2:transfer},
\[
 \mathcal H'(\mathsf t^0)
    =\operatorname{diag}(c_i)\mathbf D'(\mathsf t^0),\qquad
 \|(\mathcal H'(\mathsf t^0))^{-1}\|_\infty
    \le\tfrac32\max_i|c_i|^{-1}\le E_{40}.
\]
This estimate uses the maximum of the reciprocal transverse
factors. Apply Lemma~\ref{q2:inverse} a second time to
\(\beta=\mathcal H(\mathsf t)\). At each application the bounds
are \(E_{40}\), and taking the smaller of half the available
radius and \(1/(4M_0^2)\) still leaves \(E_{40}^{-1}\) as an
image radius with a changed constant.

Put \(f_\beta=F_{\mathsf t(\beta)}\). The inverse satisfies
\(\|D_\beta\mathsf t\|\le E_{40}\), \(\mathsf t(0)=\mathsf t^0\).
Shrink the \(\beta\)-box by increasing the constant in
\(\exp(-C n^{40})\) so that all separations persist and
\(\|\mathsf t(\beta)-\mathsf t^0\|_\infty\le e^{-c n^{40}}\).
Equations~\eqref{q2:analytic} and \eqref{q2:centre} and the
single-step flow bound then give the asserted convergence.
Analyticity of this final parameter change follows from the finite
iterates, the analytic axis charts and the analytic inverse
function theorem. The differentiability estimates for infinite
coded tails were used only to obtain and estimate the perturbation
at the fold.
\end{proof}
\section{Simultaneous cubic homoclinic tangencies}\label{sec:q3}

A passage near the saddle between two quadratic excursions produces
a quartic polynomial in the rescaled unstable coordinate.  Two
parameters place a triple zero of this polynomial.  We use the
order-raising construction of Gonchenko, Turaev and Shilnikov
\cite[Lemma~5 and (3.25)--(3.36)]{GTS07}, with the order here counted
by the first nonzero derivative.  We need estimates uniform in the
number of pairs and control of the parameter change at fixed
coordinates on the unstable axis.

Keep the background \(f,r,\chi\) of Section~\ref{sec:q2} fixed.
Write \(g_\beta=f_\beta^r\), using saddle coordinates at the two
ends of an iterate.  Denote the quadratic excursions of
Proposition~\ref{prop:q2} by
\(T_i=g_\beta^{\nu_i}=(U_i,V_i)\), with \(\nu_i\le Cn^{40}\).
Partition the \(2N\) indices into ordered pairs \((i,j)\), using each
index exactly once.  For each pair put
\begin{equation}\label{q3:pair}
 k_1=\lceil n^{44}\rceil,\qquad
 \widetilde T=T_j\circ g_\beta^{k_1}\circ T_i
       =(\widetilde U,\widetilde V).
\end{equation}
We suppress the pair index when working with one such composition.

\begin{proposition}\label{prop:q3}
For all sufficiently large \(n\) and every \(1\le N\le n\), there is
one parameter \(\beta^*\) at which all the maps \eqref{q3:pair}
have cubic homoclinic tangencies to the same saddle.  At the point
\((0,y^0)\) of each pair,
\begin{equation}\label{q3:cubic}
 \begin{gathered}
 \widetilde T(0,y^0)=(x^0,0),\qquad
 \widetilde V_y=\widetilde V_{yy}=0,\\
 |\widetilde V_{yyy}|,\ |\widetilde U_y|\ge E_{44}^{-1}.
 \end{gathered}
\end{equation}
The two lists of coordinates \(y^0\) and \(x^0\) each have separation
at least \(E_{40}^{-1}\) within the list and from zero.  The tangencies
belong to distinct orbits of the sampled map.

Keep each numerical value \(y^0\) fixed in the continued saddle chart.
The map
\begin{equation}\label{q3:gamma}
 \alpha=\Gamma(\beta)
 =\bigl(\widetilde V(0,y^0),\widetilde V_y(0,y^0)\bigr)_{(i,j)}
\end{equation}
gives analytic coordinates centred at \(\beta^*\).  On a common
parameter box of radius at least \(E_{44}^{-1}\) in \(\alpha\),
\begin{equation}\label{q3:first}
 \|D_\alpha\beta\|\le E_{40}.
\end{equation}
Each excursion has length \(\nu_i+k_1+\nu_j\le Cn^{44}\) in sampled
steps.  Its forward and inverse maps have real two-dimensional
domains of radius at least \(E_{44}^{-1}\) about the respective
endpoints.  These maps, the charts and the two directions of the
parameter change have bounds \(E_{44}\) through order ten, including
mixed derivatives.  The stable multiplier remains in a fixed compact
subinterval of \((0,1)\).  On the fixed inner complex domains of
Proposition~\ref{prop:q2} the single-step maps and their inverses
remain within \(\exp(-cn^{40})\) of \(f\) and \(f^{-1}\), respectively.
\end{proposition}

\subsection{Locating the two critical levels}

Write \(k=k_1\) in this section, and set
\[
 s=\lambda(0)^k,\qquad \ell=\lambda(\beta)^k,\qquad
 e^{-Cn^{44}}\le s\le e^{-cn^{44}}.
\]
The scale \(s\) is fixed throughout the parameter changes below.
For any fixed \(C_0\), on \(\|\beta\|_\infty\le e^{C_0n^{40}}s\),
\[
 \log(\ell/s)=k\bigl(\log\lambda(\beta)-\log\lambda(0)\bigr)
             =O(E_{40}s),\qquad \ell/s=1+O(E_{40}s).
\]
Positive-order derivatives of \(\ell/s\) with respect to \(\beta\)
have bound \(E_{40}\).  By \eqref{q2:cross} the passage with prescribed
initial abscissa \(x\) and final ordinate \(Y\) has final abscissa
\(K_k\) and initial ordinate \(L_k\) given by
\begin{equation}\label{q3:cross}
 \begin{aligned}
 K_k(x,Y)&=\ell x+\mathcal R_K(x,Y),\\
 L_k(x,Y)&=\ell Y+\mathcal R_L(x,Y),\\
 \bigl\|D^h_{x,Y,\beta}\mathcal R_K\bigr\|
   +\bigl\|D^h_{x,Y,\beta}\mathcal R_L\bigr\|&\le E_{40}\ell^2 .
 \end{aligned}
\end{equation}
Here and below \(h\) ranges over the fixed orders used in the
estimates.  Fixed powers of \(k\) are absorbed into \(E_{40}\).

For the first excursion put \(y_i=y_i(\beta)\) and
\(x_i=U_i(0,y_i)\), so that \(V_i(0,y_i)=\beta_i\) by
\eqref{q2:heights}.  For the second, continue its critical point in
the horizontal direction by solving
\[
 (V_j)_y(X,y_j(X))=0,\qquad
 \mathsf m_j(X)=V_j(X,y_j(X)).
\]
We suppress the dependence of both functions on all of \(\beta\).
The lower bound for \(|(V_j)_{yy}|\) and
Lemma~\ref{q2:inverse} give domains of radii at least \(E_{40}^{-1}\)
in \(X,\beta\) and derivative bounds \(E_{40}\).  Put
\(b_j(\beta)=(U_j)_y(0,y_j(0))\) and
\(d_j(X,\beta)=\tfrac12(V_j)_{yy}(X,y_j(X))\).
The determinant at the critical point is
\(-b_j(\beta)(V_j)_x(0,y_j(0))=1\).  Hence
\begin{equation}\label{q3:level}
 \begin{aligned}
 \mathsf m_j(0)&=\beta_j,\qquad
 \mathsf m_j'(0)=-1/b_j(\beta),\\
 V_j(X,Y)&=\mathsf m_j(X)+d_j(X,\beta)\eta^2
              +\eta^3 W_j(X,Y,\beta),\qquad \eta=Y-y_j(X).
 \end{aligned}
\end{equation}
Taylor's integral formula gives bounds \(E_{40}\) for \(W_j\) and
the derivatives we use.  All these estimates fit within the thirty
orders reserved in Proposition~\ref{prop:q2}.

Choose \(H=\exp(C_H n^{40})\ge4\) once to bound the critical data,
the reciprocals of their nonzero coefficients, the derivatives just
specified and the constants multiplying \(\ell^2\) in
\eqref{q3:cross}.  Take \(H^{-1}\) smaller than the available real
margins.  Fixed powers of this \(H\) will be denoted by \(E_{40}\).
Introduce two real numbers \(B,C\) for each pair.  Throughout the
construction let
\[
 |B|,\ |C|,\ |z|\le H^8
\]
at each pair, where \(z\) will be the rescaled unstable coordinate.

First fix \(\|\beta\|_\infty\le H^6s\) and solve, for each pair,
\begin{equation}\label{q3:middle}
 X_0=K_k(x_i,Y_0),\qquad Y_0=y_j(X_0)+sB .
\end{equation}
On \(|Y_0-y_j(0)|\le H^{10}s\), both \(K_k\) and \(L_k\) at
\((x_i,Y_0)\) have modulus at most \(3Hs\).  This is smaller than
the horizontal margin \(H^{-1}\).  After substitution the second
right hand side differs from \(y_j(0)\) by at most
\(3H^2s+H^8s<H^{10}s\), and its derivative in \(Y_0\) is
\(O(E_{40}s^2)\) since \((K_k)_Y=(\mathcal R_K)_Y\).
Write the unique interior solution as \(Y_0=\mathscr Y(\beta,\tau)\)
with \(\tau=sB\).  The denominator in implicit differentiation is
\(1-y_j'(X_0)(K_k)_Y=1+O(E_{40}s^2)\).  Thus \(\mathscr Y\) has
the required mixed derivative bounds \(E_{40}\).

We determine the original \(2N\) parameters simultaneously by
\begin{equation}\label{q3:levels}
 \beta_i=L_k(x_i,Y_0),\qquad
 \beta_j=-\bigl(\mathsf m_j(X_0)-\mathsf m_j(0)\bigr)+s^2 C.
\end{equation}
To see the size of the coupling, denote the vector of right hand
sides by \(\mathcal R\).  Its two components for this pair are
\[
 \begin{aligned}
 \mathcal R_i&=s A_i(\beta,\tau),&
 A_i&=L_k(x_i,\mathscr Y)/s,\\
 \mathcal R_j&=s A_j(\beta,\tau)+s^2 C,&
 A_j&=-\frac{X_0}{s}\int_0^1\mathsf m_j'(tX_0)\,dt .
 \end{aligned}
\]
The derivative bounds \(E_{40}\) for \(K_k/s,L_k/s,\mathscr Y\)
carry over to \(A_i,A_j\).  The vector has norm at most
\(3Hs+3H^2s+H^8s^2<H^6s\).  Its positive-order pure \(\beta\)
derivatives are \(O(E_{40}s)\), and a direct mixed derivative
involving any of the \(B,C\) is \(O(E_{40}s^2)\).  In particular
\(\|D_\beta\mathcal R\|<1/2\) even after taking the full row sums.
The contraction gives a simultaneous solution, with the exact
identity \(\mathsf m_j(X_0)=s^2 C\).

For the leading derivative at fixed \(\beta\), \eqref{q3:middle}
gives
\[
 \partial_B Y_0=s+O(E_{40}s^3),\qquad
 \partial_B X_0=O(E_{40}s^3),\qquad
 (L_k)_Y=\ell+O(E_{40}s^2).
\]
Order the old coordinates as \((i,j)\) and the auxiliary coordinates
as \((B,C)\) in each pair.  The direct derivative of \(\mathcal R\)
in the auxiliary coordinates is \(s^2(I+O(E_{40}s))\).  Multiplying
on the left by \((I-D_\beta\mathcal R)^{-1}=I+O(E_{40}s)\) yields
\begin{equation}\label{q3:Daux}
 D_{(B,C)}\beta=s^2\bigl(I+O(E_{40}s)\bigr)
\end{equation}
for the full solution.  At order \(h\ge2\), move
\((I-D_\beta\mathcal R)D^h\beta\) to the left.  Each term on the
right contains a direct derivative in an auxiliary coordinate or
a lower positive-order derivative of \(\beta\).  Induction gives
\(D^h\beta=O(E_{40}s^2)\) at every required order.  In the new
variables we therefore have \(\ell/s-1=O_{C^h}(E_{40}s)\).

\subsection{The quartic from two quadratic excursions}

In the remainder of this section coefficients without arguments
are evaluated at \(\beta=0\) and at the corresponding critical
points on \(x=0\).  Thus \(b_i=(U_i)_y\),
\(d_i=\tfrac12(V_i)_{yy}\), and \(c_j=-1/b_j\).  By the parameter
bounds above, replacement of the corresponding coefficients at the
solution of \eqref{q3:levels} by these values costs
\(O_{C^6}(E_{40}s)\).  Here the \(C^6\) norm includes the auxiliary
coordinates of \emph{all} pairs, the variable \(z\) of the given pair
and, before implicit solution, the extra variable \(u\) below.

Put \((x(z),v(z))=T_i(0,y_i(\beta)+s z)\).  Taylor expansion at
the moving critical point gives
\begin{equation}\label{q3:firstflight}
 \begin{aligned}
 x(z)-x_i&=s b_i z+O_{C^6}(E_{40}s^2),\\
 v(z)-\beta_i&=s^2 d_i z^2+O_{C^6}(E_{40}s^3).
 \end{aligned}
\end{equation}
The passage to the next excursion is determined by
\[
 L_k(x(z),Y)=v(z),\qquad X=K_k(x(z),Y),\qquad Y=Y_0+s w .
\]
Since the second line of \eqref{q3:firstflight} has scale \(s^2\),
we must compare the two values of \(L_k\) before dividing by this
scale.  Set \(w=d_i z^2+u\) with \(|u|\le1\), so
\(|w|\le 2H^{17}\).  Write \(P=(x_i,Y_0)\) and
\(\delta P=(x(z)-x_i,s w)\).  For \(\bullet=K,L\), at the same
\(\beta\) on both sides of the difference,
\begin{equation}\label{q3:diff}
 \begin{aligned}
 &\mathcal R_\bullet(P+\delta P,\beta)-\mathcal R_\bullet(P,\beta)\\
 &\qquad=\int_0^1
 D_{x,Y}\mathcal R_\bullet(P+t\delta P,\beta)\,\delta P\,dt
       =O_{C^6}(E_{40}s^3).
 \end{aligned}
\end{equation}
Indeed \(\delta P\) and all its derivatives through order six carry
one factor \(s\).  The endpoint derivative in the integrand and its
next six derivatives carry two factors by \eqref{q3:cross}.  The
whole line segment stays within the endpoint margins since
\(H^{17}s=o(H^{-1})\).

Subtract the first equation of \eqref{q3:levels} from the equation
for \(L_k\).  By \eqref{q3:diff},
\[
 \frac{L_k(x(z),Y_0+s w)-L_k(x_i,Y_0)}{s^2}
       =\frac{\ell}{s}w+O_{C^6}(E_{40}s).
\]
After subtracting \((v(z)-\beta_i)/s^2\), the equation becomes
\(u+R(u,z,B,C)=0\), with \(\|R\|_{C^6}\le E_{40}s\).
Its left hand side has opposite signs at the ends of \([-1,1]\)
and derivative \(1+R_u\ge1/2\).  At every positive order of implicit
differentiation, the highest derivative of \(u\) has coefficient
\(1+R_u\) and every other term contains a derivative of \(R\).
Consequently \(u=O_{C^6}(E_{40}s)\).  This solution gives the real
orbit of \eqref{q2:cross}.  Applying \eqref{q3:diff} to \(K_k\) as
well, we obtain
\begin{equation}\label{q3:endpoints}
 w=d_i z^2+O_{C^6}(E_{40}s),\qquad
 X-X_0=s^2 b_i z+O_{C^6}(E_{40}s^3).
\end{equation}

We now use the second critical level.  Since
\(X_0=O_{C^6}(E_{40}s)\), equations
\eqref{q3:middle}, \eqref{q3:levels} and \eqref{q3:endpoints} give
\[
 \begin{aligned}
 \mathsf m_j(X)
    &=s^2 C+c_j(X-X_0)+O_{C^6}(E_{40}s^3),\\
 d_j(X,\beta)&=d_j+O_{C^6}(E_{40}s),\\
 Y-y_j(X)&=s(B+d_i z^2)+O_{C^6}(E_{40}s^2).
 \end{aligned}
\]
Substitution in \eqref{q3:level} gives the rescaled height
\begin{equation}\label{q3:quartic}
 \begin{aligned}
 \mathcal H(z)&=s^{-2}\widetilde V(0,y_i(\beta)+s z)\\
              &= C+c_j b_i z+d_j(B+d_i z^2)^2+O_{C^6}(E_{40}s).
 \end{aligned}
\end{equation}
The polynomial involves just this pair.  The error estimate allows
dependence on the full parameter vector.
For the first component, \(X_z=s^2b_i+O(E_{40}s^3)\),
\(Y_z=2s d_i z+O(E_{40}s^2)\), and
\((U_j)_y(X,Y)=b_j+O(E_{40}s)\).  The chain rule and
\(\partial_y=s^{-1}\partial_z\) therefore yield
\begin{equation}\label{q3:horizontal}
 \widetilde U_y(0,y_i(\beta)+s z)=2b_j d_i z+O(E_{40}s).
\end{equation}

\subsection{Solving for all the triple zeros}

Put \(A=c_j b_i\) and \(P=C+A z+d_j(B+d_i z^2)^2\).  Then
\[
 P_z=A+4d_i d_j z(B+d_i z^2),\qquad
 P_{zz}=4d_i d_j(B+3d_i z^2).
\]
The real solution of \(P=P_z=P_{zz}=0\) is given by
\begin{equation}\label{q3:root}
 z_*^3=\frac{A}{8d_i^2d_j},\qquad
 B_*=-3d_i z_*^2,\qquad C_*=-\tfrac32 A z_* .
\end{equation}
Both signs of each quadratic coefficient are allowed.  We have
\(|z_*|\le H^2,\ |B_*|\le3H^5,\ |C_*|\le2H^4\), well inside
the box of radius \(H^8\).  In the order \(C,B,z\), the Jacobian of
the three equations there is
\begin{equation}\label{q3:block}
 \begin{pmatrix}
  1&-4d_i d_j z_*^2&0\\
  0&4d_i d_j z_*&0\\
  0&4d_i d_j&24d_i^2 d_j z_*
 \end{pmatrix}.
\end{equation}
In particular \(P_{zzz}=24d_i^2d_j z_*\) and
\((P_z)_B=4d_i d_j z_*\) have moduli at least \(E_{40}^{-1}\).

Let \(\mathcal P\) be the direct sum of the polynomial systems,
\(w_*\) the vector of their solutions, and \(\mathcal F\) the joint
system with entries \((\mathcal H,\mathcal H_z,\mathcal H_{zz})\)
at all pairs.  The inverse of each block in \eqref{q3:block}
uses a fixed number of products and quotients.  In the maximum
norm the inverse of the direct sum has norm equal to the largest
of the individual inverse norms.  Choose \(M=E_{40}\) to bound
\(\|D\mathcal P(w_*)^{-1}\|\), the second derivatives of
\(\mathcal P\) on the unit box about \(w_*\), the error coefficient
in \eqref{q3:quartic} and the reciprocals of the nonzero leading
terms in \eqref{q3:horizontal} and \eqref{q3:block} at \(w_*\).
On the box of radius \(r_*=(4M^2)^{-1}\) we have
\[
 \begin{aligned}
 \|I-D\mathcal P(w_*)^{-1}D\mathcal F\|
    &\le \tfrac14+M^2s<\tfrac12,\\
 \|D\mathcal P(w_*)^{-1}\mathcal F(w_*)\|
    &\le M^2s<r_*/2 .
 \end{aligned}
\]
Thus \(w\mapsto w-D\mathcal P(w_*)^{-1}\mathcal F(w)\) is a
contraction of this box into itself.  The solution
\((C^*,B^*,z^*)_{(i,j)}\) lies within \(2M^2s\) of \(w_*\).
Write \(\beta^*\) for its parameter vector in \eqref{q3:levels}.

At this solution \(\widetilde V=s^2\mathcal H\),
\(\widetilde V_y=s\mathcal H_z\) and
\(\widetilde V_{yy}=\mathcal H_{zz}\) all vanish.  The displacement
bound and \eqref{q3:quartic}--\eqref{q3:horizontal} imply
\[
 |\widetilde V_{yyy}|=s^{-1}|\mathcal H_{zzz}|
       \ge (2Ms)^{-1},\qquad
 |\widetilde U_y|\ge (2M)^{-1}.
\]
Set \(y^0=y_i(\beta^*)+s z^*\) and
\(x^0=\widetilde U(0,y^0)\).  The unstable ordinate \(y^0\)
differs from \(y_i(0)\) by at most \(E_{40}s\).
The input to the second excursion differs from its original
critical point by at most \(E_{40}s\), so \(x^0\) differs from the
original stable abscissa of \(T_j\) by at most \(E_{40}s\) as well.
The two separation estimates of Section~\ref{sec:q2} survive these
displacements.  Both ends lie in the interiors of the corresponding
local axes away from the saddle.  With \(\widetilde U\) as local
coordinate, the third derivative of the separation from the stable
axis is \(\widetilde V_{yyy}/\widetilde U_y^3\ne0\).

\subsection{The derivative at a fixed ordinate}

We next hold the numerical values \(y^0\) fixed as in
\eqref{q3:gamma}.  Put \(q=(C,B)_{(i,j)}\), and let \(\Pi\) swap
the two entries of each pair.  In this order \eqref{q3:Daux} reads
\[
 D_q\beta=s^2\bigl(\Pi+O(E_{40}s)\bigr).
\]
For the fixed ordinate of a pair the rescaled coordinate is now
\(z(q)=(y^0-y_i(\beta(q)))/s\).  At the solution its derivative
contributes to the two rows of \eqref{q3:gamma} with factors
\(s^2\mathcal H_z\) and \(s\mathcal H_{zz}\), both zero.  Thus,
with the derivative in \(M_1\) taken at fixed \(z\), set
\[
 S=\bigoplus_{(i,j)}\operatorname{diag}(s^2,s),\qquad
 M_1=\left.\partial_q(\mathcal H,\mathcal H_z)_{(i,j)}
           \right|_{q=q^*,\,z=z^*}.
\]
We have at the solution
\begin{equation}\label{q3:fixed}
 D_\beta\Gamma\,D_q\beta=S M_1,\qquad
 (D_\beta\Gamma)^{-1}=D_q\beta\,M_1^{-1}S^{-1}.
\end{equation}
Indeed \(M_1\) differs from the direct sum of the upper left
\(2\times2\) blocks of \eqref{q3:block} by \(O(E_{40}s)\),
using the derivative bound in \eqref{q3:quartic} and the displacement
of the solution.  The Neumann series gives \(\|M_1^{-1}\|\le E_{40}\).
In \eqref{q3:fixed}, \(\|D_q\beta\|\le2s^2\) cancels the factor
\(\|S^{-1}\|=s^{-2}\).  This proves
\begin{equation}\label{q3:centerinverse}
 \|(D_\beta\Gamma(\beta^*))^{-1}\|\le E_{40}.
\end{equation}

Full rank also distinguishes the sampled homoclinic orbits.
The construction of Section~\ref{sec:q2} takes all \(\nu_i\) equal,
so the paired excursions have a common sampled length \(m\).
If two starting points \(p_a=(0,y_a^0)\), \(p_b=(0,y_b^0)\)
belonged to the same sampled orbit, we could order them so that
\(p_b=g_{\beta^*}^t p_a\) with \(t\ge0\).  The backward orbit of
\(p_b\) is on the local unstable axis, and the forward orbit of
\(g_{\beta^*}^m p_a\) is on the local stable axis.  Axis linearity
in \eqref{q2:saddle} gives the identity, for nearby parameters,
\[
 g_\beta^m(0,\lambda(\beta)^t y_b^0)
      =g_\beta^{-t}\bigl(g_\beta^m(0,y_b^0)\bigr).
\]
At \(\beta^*\) the derivative of the second component on the left
is \(d\Gamma_{a,0}\), the height row of pair \(a\), since the
derivative in the moving ordinate vanishes.  The second component
of \(g_\beta^{-t}\) vanishes identically along the stable axis on
this segment.  Its normal derivative there is \(\lambda^t\), by
axis linearity and area preservation.  The identity would give
\(d\Gamma_{a,0}=\lambda^t d\Gamma_{b,0}\), contradicting
\eqref{q3:centerinverse}.

\subsection{Real domains and the parameter box}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:q3}]
We bound the full two-dimensional maps independently of the
one-dimensional expansion \eqref{q3:quartic}.  Choose \(M_0=E_{40}\)
to bound the derivatives through order eleven of \(f_\beta^{\pm1}\),
including parameters, in a fixed finite atlas on the surface.
Set \(b=M_0(\beta-\beta^*)\).  The extended single-step maps
\[
 (p,b)\longmapsto
     \bigl(f_{\beta^*+b/M_0}^{\,\pm1}(p),b\bigr)
\]
have uniformly bounded derivatives through order eleven.  Pure
state derivatives are bounded by the fixed complex margin, and
each derivative involving parameters gains at least one factor
\(M_0^{-1}\).  For a composition of length \(h\) the first derivative
is bounded by \(C^h\).  At order \(u\) the highest derivative of the
previous composition is multiplied by one bounded first derivative.
The remaining terms are products of a bounded number of lower
derivatives.  Induction on \(u\) and summation over the steps give
\(e^{C_u h}\).  Returning to \(\beta\) costs at most \(M_0^{11}\)
once, and the saddle charts and their inverses cost only a fixed
power of \(E_{40}\).  Since \(h\le Crn^{44}\), the resulting bound
is \(E_{44}\).

Along the central orbit take atlas charts with a uniform interior
margin, using the smaller saddle box at the two ends.  The first
derivative estimate for all partial compositions gives a common
radius \(R_0=e^{-Cn^{44}}\) for variations of the initial point
and of \(\beta\).  Indeed, along the segment from the centre to
a varied input the estimate up to the first exit bounds the
displacement by \(E_{44}R_0\), smaller than every chart margin for
\(C\) large enough.  Applying the same argument backwards from the
final point gives the inverse domain.  The two maps are local
inverses on the corresponding images.

The eleven derivatives just estimated give ten derivatives of
\(\Gamma\).  Let \(M'=E_{44}\) bound these and the inverse in
\eqref{q3:centerinverse}, and put
\[
 R=\min\{R_0/2,\ s,\ (4(M')^2)^{-1}\}.
\]
For \(\|\beta-\beta^*\|_\infty\le R\), the matrix
\((D_\beta\Gamma(\beta^*))^{-1}D_\beta\Gamma(\beta)\) differs from
the identity by at most \(1/4\).  By Lemma~\ref{q2:inverse}, every
\(\|\alpha\|_\infty\le R/(2M')\) has a unique preimage in the box,
depending analytically on \(\alpha\).  In particular
\[
 \|D_\alpha\beta\|
       \le 2\|(D_\beta\Gamma(\beta^*))^{-1}\|\le E_{40}
\]
throughout the new box.  Differentiating
\(\Gamma(\beta(\alpha))=\alpha\) gives bounds \(E_{44}\) up to
order ten.  The compositions with the excursion maps and charts
obey the same bounds, with real radii still at least \(E_{44}^{-1}\)
after shrinking as needed.

Finally, in the flow parameters of Section~\ref{sec:q2},
\[
 \|\mathsf t(\beta(\alpha))-\mathsf t(0)\|_\infty
       \le E_{40}\bigl(s+\|\alpha\|_\infty\bigr),
\]
where \(\mathsf t(0)\) corresponds to the quadratic centre.
This follows from \(\|\beta^*\|_\infty\le H^6s\),
\eqref{q3:first} and the bound for \(D_\beta\mathsf t\).
The whole box lies in the range of the single-step estimates of
Proposition~\ref{prop:q2}, including the bound on the multiplier.
\end{proof}
\section{Quantitative returns by cyclic rescaling}\label{sec:scaling}

The height and slope at each cubic tangency supply two of the
three coefficients of a quadratic polynomial.  Moving the input
ordinate supplies the third.  To compose these local maps, the
horizontal and vertical scales must also agree around the entire
cycle.  This is where we use the odd length in
Theorem~\ref{thm:word}.

\begin{theorem}\label{thm:return}
Fix an analytic symplectic diffeomorphism \(f\) with the horseshoe
and central fold of Section~\ref{sec:q2}, including the fixed
sampling time \(r\), chart \(\chi\) and margins of the approximation.
Let \(G_1\) be a smooth compactly supported area-preserving
diffeomorphism of the plane, \(D\) a fixed closed disc, and
\(A_0>0\).  Choose
\[
 R>\max\bigl\{\sup_{z\in D}|z|,\ \sup_{z\in D}|G_1(z)|\bigr\}+2.
\]
For every sufficiently large integer \(n\) there exist an analytic
symplectic diffeomorphism \(f_n\) of \(M\), an integer \(p_n\), and
an analytic embedding \(\mathcal Q_n\) of a neighbourhood of
\(\overline{B_R}\) into \(M\), with
\(\mathcal Q_n^*\Omega=J_n\,dU\wedge dV\) for a nonzero signed
constant \(J_n\), such that
\begin{equation}\label{u:theorem}
 \begin{gathered}
 n^{50}\le p_n\le C n^{51},\qquad
 \operatorname{dist}_{\mathrm{an}}^{\pm}(f_n,f)\le e^{-cn^{40}},\\
 \bigl\|\mathcal Q_n^{-1} f_n^{p_n}\mathcal Q_n-G_1
                \bigr\|_{C^6(D)}\le C p_n^{-A_0},\\
 |J_n|\ge e^{-Cp_n},\qquad
 \|\mathcal Q_n\|_{C^7(\overline{B_R})}
 +\|\mathcal Q_n^{-1}\|_{C^7(\mathcal Q_n(\overline{B_R}))}
          \le e^{Cp_n}.
 \end{gathered}
\end{equation}
The closed \(e^{-Cp_n}\)-neighbourhood of
\(f_n^{p_n}\mathcal Q_n(D)\) lies in \(\mathcal Q_n(B_R)\).
The distance in the first line measures uniform errors for the
single-step maps and their inverses on fixed inner complex domains.
All chart and return estimates are real.  The constants may depend
on the fixed background, target, discs and accuracy exponent.
\end{theorem}

We construct a single map for all the factors at each \(n\).
It may change with \(n\).  More precisely, for any fixed
\(D_0>51A_0\) the construction gives the error \(O(n^{-D_0})\)
in the second line of \eqref{u:theorem}.  Apply
Theorem~\ref{thm:word} on a fixed slightly larger disc
\(D'\supset D\) with \(D\) in its interior, chosen so that
\(D'\cup G_1(D')\subset B_{R-1}\).  Write
\[
 P_j=H_{\psi_j}\cdots H_{\psi_1},\qquad P_0=\mathrm{id},\qquad
 H_{\psi_j}(U,V)=(V,-U+\psi_j(V)).
\]
The word has odd length \(1\le N\le n\), with
\(\deg\psi_j\le2\) and \(\|P_N-G_1\|_{C^8(D')}\le C n^{-D_0}\).
Take \(B_n=\exp(C(\log n)^2)\ge2\) to bound all the coefficients
and the values of all prefixes on \(D'\).

Apply Propositions~\ref{prop:q2} and \ref{prop:q3} with this \(N\).
Write \(f_\alpha\) for the resulting family and \(g_\alpha=f_\alpha^r\).
Relabel the \emph{paired} excursions as
\[
 T_j=g_\alpha^{m_j}=(U_j,V_j),\qquad m_j\le Cn^{44}.
\]
We continue to use the same area coordinates at the saddle at the
two ends of each iterate.  At \(\alpha=0\) and \((0,y_j^0)\),
\begin{equation}\label{u:cubicdata}
 \begin{gathered}
 T_j(0,y_j^0)=(x_j^0,0),\qquad (V_j)_y=(V_j)_{yy}=0,\\
 b_j=(U_j)_y\ne0,\qquad d_j=(V_j)_{yyy}\ne0,\qquad
 (V_j)_x=-1/b_j.
 \end{gathered}
\end{equation}
Here \(d_j\) is the third derivative itself.  The last identity
follows from the determinant.  The numbers \(b_j,d_j\) and their
reciprocals have bounds \(E_{44}\).  By \eqref{q3:gamma},
\(\alpha\) consists exactly of the values of \(V_j,(V_j)_y\)
at the fixed coordinates \((0,y_j^0)\).  From now on the station
indices are cyclic, with \(0=N\) and \(N+1=1\).  At station \(j\)
we first make a new passage near the saddle and then follow \(T_j\).

\subsection{Signed scales on the cycle}

Freeze the \(b_j\) at the values in \eqref{u:cubicdata}.  Set
\(\Delta=\prod_{j=1}^N\operatorname{sgn} b_j\) and seek real
nonzero scales satisfying
\begin{equation}\label{u:scales}
 b_j R_{j-1}R_j=\Delta,\qquad
 a_j=b_j R_{j-1}=\Delta/R_j .
\end{equation}
Writing \(l_j=-\log|b_j|\), the equations for the moduli are
\(\log|R_j|+\log|R_{j-1}|=l_j\).  Alternating summation around
the odd cycle gives
\[
 2\log|R_j|=\sum_{v=0}^{N-1}(-1)^v l_{j-v},\qquad
 |\log|R_j||\le C N n^{44}.
\]
The sign recursion
\(\operatorname{sgn} R_j=\Delta\operatorname{sgn} b_j
\operatorname{sgn} R_{j-1}\)
closes since \(\Delta^N\prod_j\operatorname{sgn}b_j=1\).
This includes \(N=1\) with \(b_1<0\).  Already for \(N=2\),
\(b_1=1,\ b_2=2\) would give incompatible equations for the
same product.  The scales and their reciprocals are bounded by
\(E_{45}\), allowing for \(N\le n\) factors.  Since
\(a_{j-1}=\Delta/R_{j-1}=b_j R_j\), we obtain
\begin{equation}\label{u:linear}
 \frac{b_j R_{j-1}}{a_j}=1,\qquad
 \frac{-a_{j-1}}{b_j R_j}=-1 .
\end{equation}
Both signs of \(\Delta\) are permitted.  The charts will all have
the same orientation.

The new passage length and scales are
\begin{equation}\label{u:small}
 k=k_2=\lceil n^{50}\rceil,\qquad
 \ell=\lambda(\alpha)^k,\qquad \varrho=\ell^{3/4},\qquad
 \ell_0=\lambda(0)^k .
\end{equation}
The centre here is the cubic centre.  Uniform bounds on the stable
multiplier give \(e^{-Cn^{50}}\le\ell_0\le e^{-cn^{50}}\).
Initially consider \(\|\alpha\|_\infty\le\rho=e^{-C_0 n^{45}}\).
By Proposition~\ref{prop:q3},
\[
 |\log(\ell/\ell_0)|\le k E_{44}\rho=o(1).
\]
For each of \(\ell,\ell\varrho,\varrho,\ell/\varrho\) the parameter derivatives
of the required fixed orders are bounded by the quantity itself
times \(E_{45}\).  Indeed derivatives of \(\log\lambda\) have
bounds \(E_{44}\), and only fixed powers of \(k\) occur.  All
constants can first be chosen using \(1/2\le\ell/\ell_0\le2\)
and then \(C_0\) increased.

\subsection{Matching the centres and the quadratic terms}

We solve for \(\alpha\) together with the \(2N\) centres \(x_j,y_j\).
In the equations below every component and partial derivative of
\(T_j\) is evaluated at the point \((\ell x_{j-1},y_j)\) and the
same parameter \(\alpha\).  We require
\begin{equation}\label{u:match}
 \begin{aligned}
 U_j&=x_j,\\
 V_j&=\ell y_{j+1}+\ell\varrho R_j\psi_j(0),\\
 (V_j)_y&=\ell (R_j/R_{j-1})\psi_j'(0),\\
 (V_j)_{yy}&=(\ell/\varrho)(R_j/R_{j-1}^2)\psi_j''(0).
 \end{aligned}
\end{equation}
The shift in the evaluation point matters even for a vertical
component of the form \(-x/b_j\) plus a polynomial in \(y\).
Matching on the axis would leave a term
\(-x_{j-1}/(b_j\varrho R_j)\) after division by \(\ell\varrho R_j\).

Bring all terms to the left.  Let \(\mathcal G\) consist of the
second and third rows interleaved by station, followed by the
fourth rows and then the first rows.  Define \(\mathcal G_0\)
by setting the explicit factors \(\ell,\ell\varrho,\ell/\varrho\) equal
to zero, including the factor in the first coordinate of the
evaluation point.  The parameter dependence of \(T_j\) is retained.
In the variables \(w=(\alpha,y,x)\), at \(w_0=(0,y^0,x^0)\)
we have \(\mathcal G_0(w_0)=0\) and
\begin{equation}\label{u:jac}
 J_0=D\mathcal G_0(w_0)=
 \begin{pmatrix}
 I_{2N}&0&0\\
 A&\operatorname{diag}(d_j)&0\\
 B&\operatorname{diag}(b_j)&-I_N
 \end{pmatrix}.
\end{equation}
The identity comes from the fixed-coordinate parameters
\eqref{q3:gamma}.  Both derivatives of the first block row in
the \(y\) variables vanish by \eqref{u:cubicdata}.  The matrices
\(A,B\) may be dense.  Solving successively for the variations
in \(\alpha,y,x\) gives \(\|J_0^{-1}\|\le E_{44}\), since the
row sums contribute only fixed powers of \(N\).  The second
derivatives of \(\mathcal G_0\) satisfy the same bound.

On \(\|w-w_0\|_\infty\le\rho\) the evaluation points lie inside
the domains of Proposition~\ref{prop:q3}.  The horizontal shift
contributes a factor \(\ell\), and the largest of the three explicit
small factors in \eqref{u:match} is \(\ell^{1/4}\).  Using
\eqref{u:small}, the bounds for the scales and \(B_n\), we may take
\(M=E_{45}\) bounding \(J_0^{-1}\) and \(D^2\mathcal G_0\) such that
\[
 \|\mathcal G-\mathcal G_0\|_{C^1}\le M\ell_0^{1/4}.
\]
Choosing \(C_0\) large enough and then \(n\) sufficiently large gives
\[
 \begin{aligned}
 \|I-J_0^{-1}D\mathcal G\|&\le M^2(\rho+\ell_0^{1/4})<1/2,\\
 \|J_0^{-1}\mathcal G(w_0)\|&\le M^2\ell_0^{1/4}<\rho/2.
 \end{aligned}
\]
Thus \(w\mapsto w-J_0^{-1}\mathcal G(w)\) contracts the box into
itself.  Its fixed point lies within \(2M^2\ell_0^{1/4}\) of \(w_0\).
In particular
\begin{equation}\label{u:centres}
 \max_j\bigl(|x_j-x_j^0|+|y_j-y_j^0|\bigr)+\|\alpha\|_\infty
 \le E_{45}\ell_0^{1/4},\qquad
 \ell/\ell_0=1+O(E_{45}\ell_0^{1/4}).
\end{equation}
We now fix \(f_n=f_\alpha\), \(g=g_\alpha\) and these centres and
scales.  None of them varies under differentiation in \(U,V\).

\subsection{A real passage and a single excursion}

In the saddle coordinates define affine charts by
\begin{equation}\label{u:affine}
 \begin{aligned}
 Q_i(U,V)&=\bigl(x_i+\varrho a_i U,\ \ell(y_{i+1}+\varrho R_i V)\bigr),\\
 \widetilde Q_j(U,V)
    &=\bigl(\ell(x_{j-1}+\varrho a_{j-1}U),\ y_j+\varrho R_{j-1}V\bigr).
 \end{aligned}
\end{equation}
Their signed determinants all equal \(\Delta\varrho^2\ell\) by
\eqref{u:scales}.  Use the input ball of radius \(4B_n+10\) and
allow radius \(4B_n+11\) when estimating the excursion alone.
The centres remain in the smaller saddle box by \eqref{u:centres}.
Together with the displacement of the centres, the variation of
the input to each \(T_j\) from \((0,y_j^0)\) is bounded by
\(E_{45}\bigl(\ell_0^{1/4}+(1+B_n)(\varrho+\ell)\bigr)\), smaller
than the real margins \(E_{44}^{-1}\) for large \(n\).
Affine inverses are read on
the saddle chart, so the output need not lie in the input ball.

\paragraph{The passage near the saddle.}
Given
\[
 x=x_{j-1}+\varrho a_{j-1}U,\qquad Y_*=y_j+\varrho R_{j-1}V ,
\]
solve \(L_k(x,Y)=\ell Y_*\) for the actual final ordinate \(Y\).
By \eqref{q2:cross} the equation for \(v=Y-Y_*\) is
\[
 v+\mathcal E(x,Y_*+v)=0,\qquad
 \mathcal E(x,Y)=\ell^{-1}L_k(x,Y)-Y,\qquad
 \|\mathcal E\|_{C^9}\le M\ell,\quad M=E_{45}.
\]
On \(|v|\le 2M\ell\) the left hand side is strictly increasing
and has opposite signs at the endpoints.  Upon differentiating
in \(x,Y_*\), the coefficient of the highest derivative of \(v\)
is \(1+\partial_Y\mathcal E\ge1/2\).  All remaining terms contain
a derivative of \(\mathcal E\), so induction and \eqref{q2:cross}
give
\[
 Y=Y_*+O_{C^8}(E_{45}\ell),\qquad
 K_k(x,Y)=\ell x+O_{C^8}(E_{45}\ell^2).
\]
These endpoints are joined by the actual \(k\)-step orbit of
\eqref{q2:cross}.  Substitution of the affine expressions for
\(x,Y_*\) costs only fixed powers of \(E_{45}\) in \(C^8\).
Divide the horizontal error by \(\ell\varrho a_{j-1}\) and the
vertical error by \(\varrho R_{j-1}\).  We obtain
\begin{equation}\label{u:passage}
 \widetilde Q_j^{-1}g^k Q_{j-1}
       =\mathrm{id}+O_{C^8}(E_{45}\ell/\varrho).
\end{equation}
Since \(\ell/\varrho=\ell^{1/4}\), the image lies in the larger ball
reserved for the excursion.

\paragraph{The horizontal component of the excursion.}
Set
\[
 h=\ell\varrho a_{j-1},\qquad t=\varrho R_{j-1},\qquad X=hU,\qquad Y=tV .
\]
Write \(P=(\ell x_{j-1},y_j)\) and \(P'=P+(X,Y)\).
An argument omitted from \(U_j,V_j\) or their derivatives denotes
evaluation at \(P\).  From \eqref{u:cubicdata} and \eqref{u:centres},
\[
 (U_j)_y=b_j+O(E_{45}\ell_0^{1/4}),\qquad
 (V_j)_x=-1/b_j+O(E_{45}\ell_0^{1/4}).
\]
In \((U_j(P')-x_j)/(\varrho a_j)\) the constant cancels by
\eqref{u:match}.  The term \((U_j)_y Y\) after division gives
\(V+O_{C^8}(E_{45}\ell_0^{1/4})\) by \eqref{u:linear}, and
\((U_j)_x X\) gives \(O_{C^8}(E_{45}\ell)\).  The remainder after
division is \(O_{C^8}(E_{45}\varrho)\).  Indeed the value and first
derivative follow from a second derivative bound.  Derivatives
of orders two through eight act directly on the affine composition
and contain at least two factors \(\varrho\) before division.  Fixed
powers of \(1+B_n\) are absorbed in \(E_{45}\).

\paragraph{The vertical component of the excursion.}
Write
\begin{equation}\label{u:taylor}
 V_j(P')-\ell y_{j+1}
 =V_j-\ell y_{j+1}+(V_j)_yY
       +\tfrac12(V_j)_{yy}Y^2+(V_j)_x X+\mathcal R .
\end{equation}
After division by \(\ell\varrho R_j\) the constant and the two pure
vertical terms give exactly \(\psi_j(V)\) by \eqref{u:match}.
The horizontal term gives
\(-U+O_{C^8}(E_{45}\ell_0^{1/4})\) by \eqref{u:linear}.

We record the derivatives of the remainder to keep track of the
regularity needed here.  Taylor estimates through order three give
\[
 \begin{aligned}
 |\mathcal R|&\le E_{44}\bigl(|X|^2+|XY|+|Y|^3\bigr),\\
 |\mathcal R_U|&\le E_{44}|h|(|X|+|Y|),\\
 |\mathcal R_V|&\le E_{44}|t|(|X|+|Y|^2),\\
 |\mathcal R_{VV}|&\le E_{44}|t|^2(|X|+|Y|).
 \end{aligned}
\]
For example, in \(\mathcal R_V/t\) first take the horizontal
difference of \((V_j)_y\) at height \(y_j+Y\), then subtract the
linear Taylor polynomial in \(Y\) at the original abscissa.
For \(2\le u+v\le8\) other than \((u,v)=(0,2)\), the retained
polynomial in \eqref{u:taylor} disappears under differentiation.
Hence
\[
 \partial_U^u\partial_V^v\mathcal R
     =h^u t^v(\partial_x^u\partial_y^v V_j)(P').
\]
The pure \(V\) derivatives in this formula are bounded by
\(E_{45}\varrho^3\), the mixed derivatives by \(E_{45}\ell\varrho^2\),
and the pure \(U\) derivatives by \(E_{45}\ell^2\varrho^2\).
Combining both sets of bounds gives
\[
 \left\|\frac{\mathcal R}{\ell\varrho R_j}\right\|_{C^8}
       \le E_{45}\bigl(\ell\varrho+\varrho+\varrho^2/\ell\bigr),
 \qquad \varrho^2/\ell=\ell^{1/2}.
\]
This computation uses derivatives of \(V_j\) only through order
eight.

The two components give the estimate for
\(Q_j^{-1}T_j\widetilde Q_j\).  Precompose with \eqref{u:passage}.
Its derivatives of orders one to eight are uniformly bounded,
so the error of the normalised excursion retains its order.
Expanding the quadratic polynomial under this precomposition adds
at most a fixed power of \(1+B_n\) to the coefficient of the passage
error.  It follows on the ball of radius \(4B_n+10\) that
\begin{equation}\label{u:factor}
 A_j:=Q_j^{-1}g^{m_j+k}Q_{j-1}
       =H_{\psi_j}+O_{C^8}(E_{45}\ell_0^{1/4}).
\end{equation}
The normalised output has size at most \(C(1+B_n)^3\), which in
the coordinates of \(Q_j\) still lies inside the saddle chart.
Each affine width has been divided out at the corresponding
passage or excursion, before composing the normalised maps.

\subsection{The physical iterate and its inverse domain}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:return}]
Set \(Q_0=Q_N\), and let \(\mathcal Q_n\) be \(Q_N\) followed by
the map from the saddle coordinates to \(M\).  The physical time is
\begin{equation}\label{u:time}
 p_n=r\sum_{j=1}^N(k+m_j),\qquad n^{50}\le p_n\le C n^{51}.
\end{equation}
Each \(m_j\) counts two quadratic excursions and one passage of
length \(k_1\).  Each station adds one passage of length \(k_2=k\),
and each sampled step takes \(r\) iterates of \(f_n\).

To cancel consecutive charts in the product of \eqref{u:factor}
we must control every intermediate input.  The unit neighbourhood
of \(P_{j-1}(D')\) lies in the ball of radius \(B_n+1\).  On all
these neighbourhoods we have the common error bound
\(\zeta=E_{45}\ell_0^{1/4}\) in \(C^6\) by \eqref{u:factor}.
For large \(n\), \(\zeta\le e^{-C_2(\log n)^2}\) with \(C_2\)
as in Theorem~\ref{thm:word}.  Its perturbation estimate gives
\begin{equation}\label{u:prefix}
 \max_{1\le j\le N}
 \|A_j\cdots A_1-P_j\|_{C^6(D')}
       \le e^{C_3(\log n)^2}\zeta\le e^{-cn^{50}} .
\end{equation}
In particular every prefix is defined and stays within one unit
of the prescribed prefix.  All successive changes of coordinates
cancel on \(D'\), giving
\[
 A_N\cdots A_1=\mathcal Q_n^{-1} f_n^{p_n}\mathcal Q_n .
\]
The word estimate and \eqref{u:prefix} now imply
\begin{equation}\label{u:disc}
 \|\mathcal Q_n^{-1}f_n^{p_n}\mathcal Q_n-G_1\|_{C^6(D)}
          \le C n^{-D_0}.
\end{equation}
This proves the required power of \(p_n\), since
\(p_n^{A_0}n^{-D_0}\le C^{A_0}n^{51A_0-D_0}=o(1)\).

We next check the single-step estimate in the original flow
parameters.  The initial centre in Section~\ref{sec:q2} satisfies
\(\|\mathsf t(0)\|_\infty\le C e^{-cn^{40}}\), where the argument
is the quadratic height vector \(\beta=0\).
The cubic centre has \(\|\beta^*\|_\infty\le E_{40}e^{-cn^{44}}\).
The further displacement \eqref{u:centres} costs at most
\(E_{45}e^{-cn^{50}}\) in \(\mathsf t\), using \eqref{q3:first}
and \(\|D_\beta\mathsf t\|\le E_{40}\).  The total parameter size
is below \(e^{-n^{35}}\).  On the fixed inner complex domains
the forward and inverse flow bounds of Section~\ref{sec:q2} yield
\[
 \operatorname{dist}_{\mathrm{an}}^{\pm}(f_n,f)
 \le Cn E_{30}
 \bigl(e^{-cn^{40}}+E_{40}e^{-cn^{44}}+E_{45}e^{-cn^{50}}\bigr)
 \le e^{-c'n^{40}} .
\]

Finally, by \eqref{u:affine} and area normalisation of the saddle
chart,
\begin{equation}\label{u:area}
 \mathcal Q_n^*\Omega=\Delta J\,dU\wedge dV,\qquad
 J_n=\Delta J,\qquad J=\varrho^2\ell=\ell^{5/2}.
\end{equation}
The affine chart followed by the saddle chart is an embedding
on a slightly larger ball than \(\overline{B_R}\) for large \(n\).
By \eqref{u:disc} the normalised final points from \(D\) are at
least one unit from the complement of \(B_R\).  The smaller singular
value of the linear part of \(Q_N\) is at least \(\ell\varrho/E_{45}\).
The saddle chart is uniformly bi-Lipschitz on a fixed inner box.
Thus a physical ball of radius \(c\ell\varrho/E_{45}\) about any final
point pulls back first into this box and then, under the affine
inverse, into \(B_R\).  Here \(c\) is chosen small enough to
include the closed ball.  The affine inverse has derivative norm
at most \(E_{45}/(\ell\varrho)\), and derivatives of the inverse
composition through order seven cost only fixed powers of this
bound and of the saddle chart bounds.  The chart and inverse
therefore have \(C^7\) bounds \(E_{50}\).  Both the physical radius
and \(J\) are at least \(e^{-Cn^{50}}\) by \eqref{u:small} and
\eqref{u:centres}.  Since \(p_n\ge n^{50}\), these are the chart,
area and domain estimates of \eqref{u:theorem}.
\end{proof}

\paragraph{The accuracy used below.}
For the fixed plane model \(G\), take \(G_1=G\) and \(D_0=6000\)
in the construction.  On the prescribed disc, including its fixed
margin, \eqref{u:disc} gives an error \(O_f(n^{-6000})\).
Write \(p=p_n\) and take \(L=C'_f p\) with \(C'_f\ge1\) large
enough for the chart bounds, the inverse domain and \(J\ge e^{-L}\).
Then, for sufficiently large \(n\),
\begin{equation}\label{u:budget}
 \begin{gathered}
 N_*=\max\{p^{99},L,L^{10/9}/p\}=p^{99},\\
 p^{99} n^{-6000}\le C_f n^{51\cdot99-6000}
                   = C_f n^{-951}\longrightarrow0 .
 \end{gathered}
\end{equation}
Indeed \(L^{10/9}/p=(C'_f)^{10/9}p^{1/9}\).  Thus the model
error is at most \(c_*/N_*\) for any fixed \(c_*>0\) once \(n\)
is large enough.
\section{Proof of the approximation theorem}\label{sec:finish}

We combine the two uses of perturbations. First we realise a
finite return by a deterministic analytic map on the surface.
We then perturb that map on the same surface and apply the loss
estimate to its actual single-step iterates.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose first that \(M\) is connected. Fix a finite nested family
of complex neighbourhoods of \(M\), with margins for \(F_*^{\pm1}\),
the global analytic embedding and the diagonal construction of
Section~\ref{sec:window}. Each of the finitely many inclusions
between source and target domains needed for a single-step
composition can be secured in advance by compactness, since the
real maps preserve \(M\). We do not require the long iterates to
extend to these neighbourhoods.

Apply Sections~\ref{q2:gt} and \ref{q2:model} with the same
accuracy on the three rectangles and successively smaller
neighbourhoods of \(F_*\) in the uniform norm on one fixed
complex closure. This gives \(f_j\to F_*\), with sampled charts
\(r_j,\chi_j\). If the preparation of Remark~\ref{q2:twist} is
used, take its errors tending to zero on the same domains.
For clarity, common control of inverses follows from the forward
approximation. On an inner domain put \(h_j=f_jF_*^{-1}\).
This tends uniformly to the identity and hence in \(C^1\) after
one further restriction. Use finitely many nested complex coordinate
balls with inner balls covering \(M\). For \(w\) in an inner ball,
solve \(h_j(z)=w\) by the contraction
\[
 z\longmapsto w-(h_j(z)-z)
\]
on a ball of fixed small radius about \(w\) in the intermediate
chart. The solution is \(o(1)\) from \(w\) uniformly. On overlaps
both solutions belong to the same uniqueness ball for large \(j\),
by uniform comparability of coordinates on the compact inner
domains. They therefore agree on the complex overlaps. This gives
\(f_j^{-1}=F_*^{-1} h_j^{-1}\to F_*^{-1}\) on a common inner
neighbourhood.

Fix \(j\). The local charts, the time \(r_j\), all constants
in the construction of the tangencies and the lower bound on
\(n\) may depend on \(j\). Apply Theorem~\ref{thm:return} to
\(f=f_j\) and to the fixed map \(G\) of Section~\ref{i:model}
on a disc containing \(D_+\) in its interior. Take, for example,
\(A_0=100\) and \(D_0=6000\). Denote the resulting single-step
map by \(f_{j,n}\), the time by \(p\) and the absolute area ratio
by \(J\). By \eqref{u:theorem} the geometric assumptions of
Section~\ref{i:criterion} hold with \(L=C'_j p\) for some fixed
\(C'_j\ge1\). The closed inverse domain there is supplied by
the physical neighbourhood of the final images in
Theorem~\ref{thm:return}. By \eqref{u:budget} the model error
multiplied by \(N_*\) tends to zero. Thus \eqref{i:accuracy}
holds for all sufficiently large \(n\).

The single-step distances of \(f_{j,n}^{\pm1}\) to \(f_j^{\pm1}\)
tend to zero on fixed global inner domains. In particular the
analytic norms and margins required of the backgrounds in
Theorem~\ref{thm:window} hold uniformly for all sufficiently
large \(n\). To see why these domains can also be fixed before
\(j\) varies, recall that the analytic perturbations in
\eqref{q2:analytic} use ambient Fourier polynomials restricted
by the same \(e\). The radii of the local saddle charts can affect
the constants in the real estimates, but do not restrict the
domain of those polynomials. The final perturbation in
Theorem~\ref{thm:criterion} uses the fixed diagonal chart, with
the amplitude chosen after \(L\) is fixed.

Choose \(n=n_j\) large enough for the preceding conditions,
for the first analytic error to be at most \(1/j\), and for
\(e^{-L}\le1/j\). Apply Theorem~\ref{thm:criterion} with \(C_*=1\)
to \(f_{j,n_j}\). This gives \(F_j\) satisfying
\[
 h_\mu(F_j)\ge cJ/p>0,\qquad
 \|F_j-f_j\|_U+\|F_j^{-1}-f_j^{-1}\|_U\le 2/j
\]
on one common neighbourhood \(U\), reducing it a fixed number
of times as above. This proves \eqref{eq:main} for connected \(M\).

Finally let \(C\) be the component containing the elliptic point,
and let \(d_C\) be its period under the permutation of the finitely
many components. Then \(d_C\mid d\) and
\(P=F_*^{d_C}|_C\) has the same elliptic multipliers at its return
of period \(d/d_C\). Apply the connected case on \(C\), obtaining
\(P_j\to P\) with positive entropy for normalised area on \(C\).
On the component mapped into \(C\) replace \(F_*\) by
\((P_jP^{-1})F_*\), keeping it unchanged on all other components.
This defines a symplectomorphism \(F_j\), and \(F_j^{d_C}|_C=P_j\).
The components are open and closed, so both convergences hold on
a common complex neighbourhood after one fixed restriction.
The entropy of \(F_j^{d_C}\) is at least \(\mu(C)\) times the
entropy of \(P_j\) for the normalised restriction of \(\mu\) to
\(C\), by the invariant partition into \(C\) and its complement.
Dividing by \(d_C\) proves the result.
\end{proof}

\end{document}